\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[dvipsnames]{xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{darkblue}{rgb}{0,0,0.7}
\definecolor{darkred}{rgb}{0.68,0,0}
\definecolor{darkgreen}{rgb}{0,0.38,0}
\usepackage[colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue,
hypertexnames=false,pdfencoding=auto,bookmarksnumbered=true,
pdftitle={A formal verification of the 1/3--2/3 Conjecture and the Brightwell--Sah Conjecture},
pdfauthor={Max Aires, Minhao Bai, Swee Hong Chan and Steven Heilman}]{hyperref}
\newcommand{\defnb}[1]{\emph{\color{darkblue}#1}}
\newcommand{\defna}[1]{\emph{\color{darkred}#1}}

\makeatletter
\def\th@plain{\thm@notefont{}\itshape}
\def\th@definition{\thm@notefont{}\normalfont}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{conj}[thm]{Conjecture}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{proposition}[thm]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\Pb}{{\text{\bf P}}}
\newcommand{\cE}{\mathcal E}

\newcommand{\inc}{\parallel}

\newcommand{\ind}{\mathbf{1}}

\newcommand{\ve}{\varepsilon}

\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}
\newcommand{\E}{\mathbf{E}}
\newcommand{\PP}{\mathbf{P}}
\newcommand{\eps}{\varepsilon}
\newcommand{\para}[1]{\par\smallskip\noindent{\itshape #1.}\enspace\ignorespaces}
\newcommand{\code}[1]{\texttt{\small #1}}

\newcommand{\dd}{\mathrm d}

\allowdisplaybreaks[2]
\title[A formal verification of the $1/3$--$2/3$ Conjecture and the Brightwell--Sah Conjecture]
{A formal verification of the $\frac{1}{3}$--$\frac{2}{3}$ Conjecture\\[3pt]
	and the Brightwell--Sah Conjecture}

\begin{document}
	
	\author[Max Aires]{Max Aires}
	\address[Max Aires]{Department of Mathematics, USC, Los Angeles, CA 90089.}
	\email{\texttt{aires@usc.edu}}
	
	\author[Minhao Bai]{Minhao Bai}
	\address[Minhao Bai]{Department of Mathematics, Rutgers University, Piscataway, NJ 08854.}
	\email{\texttt{mhbai@math.rutgers.edu}}
	
	\author[Swee Hong Chan]{Swee Hong Chan}
	\address[Swee Hong Chan]{Department of Mathematics, Rutgers University, Piscataway, NJ 08854.}
	\email{\texttt{sweehong.chan@math.rutgers.edu}}
	
	\author[Steven Heilman]{Steven Heilman}
	\address[Steven Heilman]{Department of Mathematics, USC, Los Angeles, CA 90089.}
	\email{\texttt{stevenmheilman@gmail.com}}
	
	\date{\today}
	
	\subjclass[2020]{Primary 06A07; Secondary 05A20, 60C05}
	
	\keywords{Partially ordered sets, linear extensions,
		$1/3$--$2/3$ conjecture, balance constants,
		correlation inequalities}

	\begin{abstract}
		An AI-generated proof of the celebrated
		$\frac{1}{3}$--$\frac{2}{3}$ Conjecture recently appeared
		in \href{https://hexagonmath.org/2612.02085v2}{\texttt{hexagon:2612.02085v2}}.
		The primary purpose of the present paper is to make available
		to the mathematical community a formal verification of the
		conjecture in Lean~4.
		
		In fact, the result formalized here is a quantitative version of
		the stronger Brightwell--Sah Conjecture.
		Recall that the \emph{balance constant} $\delta(P)$ of a finite poset
		$P$ is the largest fraction of its linear extensions that we can
		guarantee to eliminate with a single comparison.
		The main result asserts that
		\[
		\delta(P) \ > \ \frac{1}{3}+\frac{11}{30,000}
		\]
		for every finite poset $P$ that is not an ordinal sum of singletons
		and copies of $C_1+C_2$, the disjoint union of a singleton and a
		two-element chain.
		In particular, $\delta(P)\geq 1/3$ for every finite poset $P$
		that is not a chain.
		
		The sole external mathematical assumption in the formal verification
		is the classical Kahn--Saks log-concavity theorem (1984).
		Lean verifies all $11,102$ certificates using \texttt{native\_decide}.
		The proof is due entirely to ChatGPT, and the authors claim no credit
		for its discovery.
		
		The present version of this paper was written with the aid of AI.
		A fully human-digested exposition of this paper, incorporating the
		contents of both
		\href{https://hexagonmath.org/2612.01981v3}{\texttt{hexagon:2612.01981v3}}
		and \href{https://hexagonmath.org/2612.02085v2}{\texttt{hexagon:2612.02085v2}},
		is currently in preparation and will appear on
		arXiv as a single paper.
	\end{abstract}

	\maketitle
	
	\section{Introduction}\label{s:proof-crit-simp}
	
	\smallskip
	
	\subsection{Background}\label{ss:intro-back}
	Let \. $P:=(X,\prec)$ \. be a finite poset, where $X$ is a finite set of size $n:=|P|:=|X|$, and
	\. $\prec$ \. is a partial order on~$X$. We write $[n]:=\{1,\ldots,n\}$.
	A \defnb{linear extension} of $P$ is a bijection $f:X \to [n]$ that is order preserving:
	\. $x \prec y$ \. in $P$ implies $f(x)<f(y)$ for all $x,y \in X$.
	Let $\cE(P)$ denote the set of linear extensions of~$P$.
	
	\smallskip
	
	\begin{conj}[{\rm \defnb{$\frac{1}{3}$--$\frac{2}{3}$ \. Conjecture}}{}] \label{conj:1323}
		Let \. $P:=(X,\prec)$ \. be a finite poset that is not a chain. Then there exist
		elements \ts $x,y\in X$ such that
		\begin{equation}\label{eq:conj-1323}
			\frac{1}{3} \ \leq \ \Pb[ f(x) \. < \. f(y)] \ \leq \ \frac{2}{3}\,,
		\end{equation}
		where $f$ is chosen uniformly at random from $\cE(P)$.
	\end{conj}
	
	\smallskip

	The  \defnb{balance constant} of a pair of elements $x,y\in X$  is 
	\[ \delta(P;x,y) \ := \ \min \big \{ \. \Pb[f(x) < f(y)], \, \Pb[f(y) < f(x)] \. \big \}, \]
	and that of the poset itself is
	\[\delta(P) \ := \ \max_{{x,y\in X,\ x\neq y}} \. \delta(P;x,y).
	\]
	In this notation, the $\frac{1}{3}$--$\frac{2}{3}$ Conjecture asserts
	that $\delta(P)\geq 1/3$ for every finite poset $P$ that is not a chain.
	
For decades, the conjecture was a central open problem
in order theory.
	It was independently proposed by
	Kislitsyn~\cite{Kis68} and Fredman~\cite{Fre75}
	in connection with sorting with partial information (see also~\cite{Lin84}).
	The conjecture owes part  of its popularity to the
	\defna{simplicity and elegance} of its statement, and it has been described as ``one of the most intriguing
	problems in the combinatorial theory of posets''~\cite{BFT95}.

	An AI-generated proof of the $\frac{1}{3}$--$\frac{2}{3}$
	Conjecture first appeared in~\cite{Hei26}.
	The present paper is a direct sequel to that work.
	Its primary purpose is to make available to the mathematical
	community a formal verification of the conjecture in Lean~4.
	More precisely, we have formalized the proof of the
	main result of this paper (Theorem~\ref{thm:main}), which in particular
	implies the $\frac{1}{3}$--$\frac{2}{3}$ Conjecture.
	The sole external mathematical assumption is the classical
	log-concavity theorem of Kahn and Saks~\cite{KS84}.
	
	The formalization establishes that any counterexample to
	Theorem~\ref{thm:main} would give rise to one of
	$11,102$ cases and that a valid certificate rules out
	the corresponding case.
	Using the \texttt{native\_decide} tactic, Lean verifies
	each certificate and checks that the certificates cover
	exactly the cases required by the reduction.
	These checks rely on Lean's compiler and runtime.
	The finite calculations are also verified independently
	in Python using exact arithmetic.

	\subsection{Main result}
	Let $B_1$ be the one-element poset, and let $B_3$ be the
	three-element poset on $\{x,y,z\}$ whose only strict order
	relation is $x\prec y$.
	We call a poset $P$ a \defnb{pagoda} if it is an ordinal
	sum of copies of $B_1$ and $B_3$, i.e.  $P$ is obtained by stacking copies of
	$B_1$ and $B_3$ on top of one another, 
	so that every element of a lower block is smaller than
	every element of a higher block.
	It is easy to see that $\delta(P)=1/3$ for every pagoda $P$
	that is not a chain.

	\smallskip
	
	\begin{thm}[\defna{Main theorem}]\label{thm:main}
		For every finite poset $P$ that is not a pagoda, we have
		\begin{equation}\label{eq:Sah}
			\delta(P) \ > \ \frac{1}{3} \. + \. \frac{11}{30,000} \ = \ 0.3337.
		\end{equation}
	\end{thm}
	
	\smallskip
	
	Theorem~\ref{thm:main} answers a question of
	Brightwell~\cite[\S4.4, p.~49]{Bri99} by establishing
	a gap immediately above $1/3$ in the set of balance
	constants of finite posets.
	Theorem~\ref{thm:main} also proves a conjecture of Sah~\cite[Conj.~5.2]{Sah21},
	who conjectured the same bound with $11/30,000$ replaced by
	some absolute constant $\varepsilon>0$.
	The proof of Theorem~\ref{thm:main} is, in essence, an
	\defna{extensive case analysis}. 
	The following sketch takes considerable liberties with
	the actual argument, but we hope it conveys some of
	its flavor.

Suppose that $P$ is a counterexample of smallest
possible size.
Since the balance constant of an ordinal sum is the
maximum of the balance constants of its summands,
$P$ cannot be a nontrivial ordinal sum.
	We label the elements of $P$ in \defnb{height order},
	that is, in order of increasing expected rank in a
	uniformly random linear extension of~$P$.

	We then perform a branching procedure, successively revealing
	the sets of predecessors of the elements labeled $1,2,\ldots$.
	At each step, we branch according to all possible choices
	of the next predecessor set.
	Needless to say, the number of cases grows extremely rapidly.
	In fact, there is no
	\emph{a priori} reason to expect this procedure to terminate
	after a bounded number of steps, independently of the size
	of~$P$.
	
	Now, each node of the branching tree records the predecessor sets
	of the elements revealed so far, together with some additional
	information about the remaining elements, such as whether
	any of them is minimal in~$P$.
	Under the assumption that $P$ is a counterexample, this
	information gives rise to a wealth of inequalities involving
	the heights and comparison probabilities of the elements
	already revealed.
	This is very much in the spirit of the breakthrough work
	of Kahn and Saks~\cite{KS84}, who obtained the first
	nontrivial uniform lower bound $\delta(P)\geq 3/11$.
	By taking suitable nonnegative linear combinations of these
	inequalities and employing a dynamic programming argument,
	we can often rule out an entire branch of the tree,
	regardless of how many elements of $P$ remain to be revealed
	or how they are ordered.
	
Rather surprisingly, every branch terminates after
at most \defna{eleven} elements have been revealed.
The resulting tree has a mere $11,102$ leaves,
each of which is ruled out by a computer-generated
certificate.
Less surprising, perhaps, is the central role played
by the \defnb{maximal absolute displacement}, a quantity
introduced in~\cite[\S1.3]{ACPP26}.
Indeed, without some way of exploiting the
\defna{finiteness} of~$P$, one might expect the same
argument to apply to infinite posets, for which the
conjecture is known to be false~\cite[\S7]{BFT95}.

	\medskip
	
	\subsection{Related work}\label{ss:related}
	
	Numerous special cases of the $\frac{1}{3}$--$\frac{2}{3}$
	Conjecture have been established over the years.
	Linial~\cite{Lin84} proved the conjecture for posets of
	width two.
	For this class, Aigner~\cite{Aig85} showed that equality
	holds precisely for pagodas, and Sah~\cite{Sah21} went
	further by establishing a uniform gap above $1/3$ for
	all other posets of width two.
	The conjecture was also proved for posets with a nontrivial
	automorphism~\cite{GHP87}, semiorders~\cite{Bri89},
	posets of height two~\cite{TGF92}, and posets of width three~\cite{Lon26}.
	For suitable absolute constants $c,C>0$, Friedman~\cite{Fri93}
	proved the conjecture for $n$-element posets of height at most
	$c\log\log n$ or with more than $C\sqrt n$ minimal elements.
	Brightwell and Wright~\cite{BW92} proved the conjecture for
	$5$-thin posets, a result subsequently extended to $6$-thin
	posets by Peczarski~\cite{Pec08}.
	Zaguia proved the conjecture for $N$-free posets, including
	series-parallel posets~\cite{Zag12}, and for posets whose
	cover graph is a forest~\cite{Zag19}.
	Olson and Sagan~\cite{OS18} proved it for skew Young diagram
	posets (see also~\cite[\S3]{CPP21a}).
	More recently, Gupta~\cite{Gup26} verified the conjecture
	by exhaustive computation for all posets on at most $14$
	elements.
	We refer to the survey of Chan and Pak~\cite[\S13]{CP-LE}
	for further results and references.
	
Progress on the conjecture for \defna{general posets}
was considerably slower.
	The first major breakthrough came in 1984, when Kahn and
	Saks~\cite{KS84} established the first nontrivial uniform
	lower bound $\delta(P)\geq 3/11\approx 0.2727$.
	Subsequently, Karzanov--Khachiyan (see~\cite{Kha89})
	and  Kahn--Linial~\cite{KL91} gave
	simpler geometric proofs based on the Brunn--Minkowski
	inequality, yielding the weaker bounds
	$\delta(P)>1/e^2\approx 0.135335$ and $\delta(P)>1/(2e)\approx 0.183940$, respectively.
	In 1995, Brightwell, Felsner and Trotter~\cite{BFT95}
	improved the Kahn--Saks bound to
	\[
	\delta(P) \ \geq \ \frac{5-\sqrt{5}}{10}
	\ \approx \ 0.2764.
	\]
	Remarkably, they also showed that this bound is sharp
	for the infinite Fibonacci poset~\cite[\S7]{BFT95}.
	Thus, any further improvement would have to exploit the
	\defna{finiteness} of~$P$.
	It took more than thirty years before  Aires, Chan, Pak and
	Panova~\cite{ACPP26}  finally broke this
	\defna{infinite barrier}, by proving that there exists
	an absolute constant $\varepsilon>0$ such that
	\[
	\delta(P) \ \geq \ \frac{5-\sqrt{5}}{10}
	\. + \. \varepsilon
	\]
	for every finite poset $P$ that is not a chain.
	
	\medskip
	
	\subsection{Concluding remarks}
	
	As mentioned earlier, the primary goal of this paper is
	to provide a formal verification of the celebrated
	$\frac{1}{3}$--$\frac{2}{3}$ Conjecture.
	For this purpose, an \emph{inelegant} proof serves just
	as well as an elegant one.
	Yet the question of \defna{why} a conjecture is true is
	often just as interesting as the question of
	\defna{whether} it is true.
	This is particularly so for the $\frac{1}{3}$--$\frac{2}{3}$
	Conjecture, whose charm lies in part in the \emph{simplicity and
		elegance} of its statement.
		
		As an answer to the question of \defna{why}, the proof
		presented here is perhaps the \emph{worst} one could give,  as 
	the approach is \defna{extremely unnatural}.
	Indeed, no sane human being would ever dream of undertaking
	such a gigantic case analysis, given how formidable a task
	it is to settle even a single case, let alone $11,102$ of them.
	Only an AI system would have had the audacity to try.

It is instructive in this regard to revisit the finite
reduction approach of Bai and Chan~\cite{BC26}.
	For a poset $Q$,  let $w(Q)$ denote the width of $Q$, i.e., the
	maximum size of an antichain in~$Q$.
	
	\smallskip
	
	\begin{thm}[{\defna{Finite reduction approach to the $\frac{1}{3}$--$\frac{2}{3}$ Conjecture}~\cite[Thm.~1.2]{BC26}}]
		\label{thm:finite-reduction}
		Let $\ve \in (0,\tfrac{1}{100}]$.
		There exists an integer $N(\ve)$ such that if
		\begin{equation}\label{eq:epsilon-Hyp}\tag{$\ve$-Hyp}
			\delta(Q) \ \geq \ \frac{1}{3}+\ve \quad \text{for every finite poset $Q$ with $w(Q)\geq 3$ and $|Q| \leq N(\ve)$},
		\end{equation}
		then
		\begin{equation*}
			\delta(P) \ \geq \ \frac{1}{3}\quad \text{for every finite poset $P$ that is not a chain}.
		\end{equation*}
	\end{thm}
	
	\smallskip
	
Thus, Theorem~\ref{thm:finite-reduction} reduces the
$\frac{1}{3}$--$\frac{2}{3}$ Conjecture to verifying
\eqref{eq:epsilon-Hyp} for finitely many posets.
Since every pagoda has width at most two,
Theorem~\ref{thm:main} implies that \eqref{eq:epsilon-Hyp}
holds for $\varepsilon=11/30,000$.
Thus, \emph{in theory}, we could have settled the
conjecture by brute force, sparing ourselves the rather
unnatural proof presented in this paper.
The difficulty is that, for this choice of $\ve$,
the explicit bound $N(\ve)$ in the proof of Bai and Chan
exceeds $10^{37,915}$.
To put this bound in perspective, the estimated number
of atoms in the observable universe is of the order
of $10^{78}$~\cite[p.~10]{Sil05}.

	However, even if humanity were one day to acquire the
	computational power to  make short work of  this astronomical number of cases, we suspect
	that few would regard the resulting ``proof'' as an elegant
	solution befitting the $\frac{1}{3}$--$\frac{2}{3}$ Conjecture.
	It is therefore our firm belief that finding a conceptually
	simple and elegant proof of the $\frac{1}{3}$--$\frac{2}{3}$
	Conjecture remains an  \defna{interesting and central open problem in order theory}.
	We hope that the present paper will pave the way for a more
	elegant proof.
	As Dennis Sullivan once remarked~\cite[p.~24]{DS22}:
	\begin{center}
		\emph{``But if it's true, it's easier to
			prove. Because you know it's true.''}
	\end{center}

	\medskip
	\subsection{Use of AI}	
	The final stages of this project unfolded over just
	four days, from December~13 to December~16, 2026.
	We give below a brief account of the events leading
	to this paper and the two companion papers~\cite{BC26,Hei26}.
	
On November~25, 2026, in response to a prompt from
Chan, ChatGPT~6.2 Astra produced a proof of the
$\frac{1}{3}$--$\frac{2}{3}$ Conjecture for posets
of width three.
This proof and the AI-generated proof in~\cite{Lon26}
were obtained independently despite some similarity
in their underlying ideas.

	On December~13, 2026, in response to a prompt from
	Chan, ChatGPT~6.3 Astra produced a proof of the
	conjecture for posets of width at least $30$.
	The following day, building on the November~25 draft
	and at the prompting of Bai, the same model produced
	a proof of the conjecture for posets of width at most
	five.
Hoping to encourage further progress on the remaining
cases, namely, posets of width $6$ through $29$,
Bai and Chan decided to post these proofs on
Hexagon~\cite{BC26} and shared their research materials
with Aires and Heilman on December~14, 2026.

Later that same day, at Heilman's prompting,
ChatGPT~6.3 Astra produced a proof of the
$\frac{1}{3}$--$\frac{2}{3}$ Conjecture in full generality.
This proof subsequently appeared in~\cite{Hei26}.
On December~15, 2026, drawing on the research materials
shared by Heilman, Aires obtained from ChatGPT~6.3 Astra
a proof of the Brightwell--Sah conjecture (Theorem~\ref{thm:main}).
It was then suggested that the proof be formalized in Lean.
Chan subsequently asked ChatGPT~6.3 Astra to carry out
the formalization, which was completed on
December~16, 2026.

	We emphasize that the discovery of the proof presented
in this paper is due \emph{entirely} to ChatGPT.
The authors claim no credit for its discovery.

	Bai has independently checked that the formal
	statement of the main theorem in Lean faithfully
	represents its mathematical formulation.
	Chan has also independently reviewed the overall
	strategy of the proof.
	
	\subsection{Acknowledgements}

	Aires is deeply grateful to Jeff Kahn for his many insights and fruitful collaboration.
Chan  is deeply grateful to  Igor Pak and Greta Panova for  their many collaborations and countless words of  encouragement.
He is additionally grateful to Igor Pak  for introducing him to the conjecture, which has since become a rather unhealthy obsession of his.
	We are  also grateful to Zach Chase for suggesting formal verifications, to  Henry Cohn for sharing his Lean knowledge, and to the   Combinatorics Only Community Discord server for facilitating the discussion.

	Chan and Heilman were partially supported by the National Science Foundation.
	We are grateful to OpenAI for granting us access to the ChatGPT for Academic Researchers program.
	\subsection{Paper structure}\label{ss:structure}
	In Section~\ref{intro}, we reduce Theorem~\ref{thm:main} to the case
	of a poset with connected incomparability graph.
	In Section~\ref{ranks}, we give the probabilistic preliminaries and
	state the estimates on the heights of the elements.
	The key to the case analysis is the following observation.
	Once we know the order on the first few elements, we can often rule
	out \emph{all} ways of completing it, irrespective of the size of
	the poset. We explain how to do this in Section~\ref{cert} and
	describe the branching procedure in Section~\ref{tree}.
	Sections~\ref{one}--\ref{delay} are devoted to the cases requiring
	additional inequalities. We complete the proof of
	Theorem~\ref{thm:main} in Section~\ref{finish}.
	
	The proof of the height estimates occupies Appendices~\ref{pairs}--\ref{rec}.
	In Appendix~\ref{local}, we prove two comparison inequalities for arbitrary
	finite posets. Finally, Appendix~\ref{reproduce} describes the formal
	verification in Lean and the independent verification of the finite
	calculations in Python. The accompanying files are available at
	\begin{center}
		\url{https://github.com/sheilman77/one_third_two_thirds_formal}.
	\end{center}
	
	\renewcommand{\arraystretch}{1.10}
	
	\section{Reduction to a single component}\label{intro}
	
	\subsection{Ordinal sums}
	Let $P=(X,\prec)$ be a finite poset. Throughout the proof, we identify
	a subset of $X$ with the subposet it induces, and write $e(P):=|\cE(P)|$.
	As usual, $e(\varnothing)=1$, and we set $\delta(P)=0$ for $|P|\leq 1$.
	We write $x\inc y$ if $x$ and $y$ are incomparable.
	
	Let us first explain the role of the two building blocks of a pagoda.
	The three linear extensions of $B_3$ are $xyz$, $xzy$ and $zxy$.
	Thus each of the two incomparable pairs occurs in one order twice and
	in the other order once. More generally, if $P=P_1\oplus\cdots\oplus P_k$
	is an ordinal sum, then
	\begin{equation}\label{eq:ordinal}
		e(P)=\prod_{i=1}^k e(P_i),\qquad
		\delta(P)=\max_{1\leq i\leq k}\delta(P_i).
	\end{equation}
	Indeed, a uniform linear extension of $P$ is obtained by concatenating
	independent uniform linear extensions of the summands. Pairs in
	distinct summands have a prescribed relative order. This proves, in
	particular, the assertion preceding Theorem~\ref{thm:main}.
	
	The \defnb{incomparability graph} of $P$ has vertex set $X$ and
	edges $\{x,y\}$ for all $x\inc y$. Its connected components give an
	ordinal sum decomposition of $P$. To see this, let $z$ lie outside a
	component $C$. If $x,y\in C$ are joined by an edge, $z$ is comparable
	with both $x$ and $y$, and lies on the same side of both by transitivity.
	Following a path in $C$, we conclude that $z$ is either above every
	element of $C$ or below every element of $C$. Applying the same argument
	to the component of $z$ proves the claim.
	
	Put
	\begin{equation}\label{eq:q}
		q:=\frac{3337}{10\,000}=\frac13+\frac{11}{30,000},
		\qquad \eps:=q-\frac13.
	\end{equation}
	All terminating decimals appearing in the proof denote exact rational
	numbers. 
	To prove Theorem~\ref{thm:main}, it suffices to establish
	the following proposition.
	
	\begin{prop}\label{prop:component}
		Let $C$ be a finite poset with connected incomparability graph.
		If $|C|\geq 4$, then $\delta(C)>q$.
	\end{prop}
	
	\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:component}]
		A component on two elements is an antichain. A component on three
		elements is either an antichain or a copy of $B_3$. Every antichain
		of size at least two has balance constant $1/2$. Thus if $P$ is not
		a pagoda, one of its components has balance constant strictly greater
		than $q$, by Proposition~\ref{prop:component} and the preceding
		observations. Now apply~\eqref{eq:ordinal}.
	\end{proof}
	
	Together with the calculation for $B_3$, this also shows that the
	nonchain pagodas are precisely the finite posets with $\delta(P)=1/3$.
	In particular, every antichain in a pagoda lies in a single block
	and has at most two elements. Hence the bound in
	Theorem~\ref{thm:main} applies to every poset of width at least three.
	
	\subsection{Height order}
	Suppose, to the contrary, that $C$ is a counterexample to
	Proposition~\ref{prop:component}. In particular, $C$ has at least two
	minimal elements, since a unique minimum would be an isolated vertex
	of the incomparability graph. For convenience, we adjoin a chain of
	forty elements above $C$ and denote the resulting poset by $P$.
	This ensures that all labels used in the proof exist. The ranks of the
	elements of $C$ are unchanged, and $\delta(P)=\delta(C)\leq q$.
	Whenever we appeal to connectedness below, it is the connectedness of
	the incomparability graph of $C$ that we use.
	
	Let $f$ be a uniform random linear extension of $P$, and let $\PP$ and
	$\E$ denote the corresponding probability and expectation.
	Following~\cite{KS84,ACPP26}, we label the elements in order of
	increasing height $h_i:=\E f(i)$. As we will see in
	Proposition~\ref{rankprop}, under our assumption on $\delta(P)$ there
	are no ties. We write $i\triangleleft j$ for the event $f(i)<f(j)$.
	Thus there are three orders in the argument. The relation $i\prec j$
	is a relation in $P$, the inequality $i<j$ compares the heights, and
	$i\triangleleft j$ refers to one particular linear extension.
	
	The distinction between the last two orders will be important.
	For example, $[2]=\{1,2\}$ is always an order ideal of $P$, whereas a
	random linear extension need not start with either $1$ or $2$.
	We write $12$ for the event that it starts with $1$ followed by $2$,
	and use similar notation for other initial segments.
	From now on, $n$ denotes the number of elements whose predecessor sets
	have been specified, so that $[n]$ can be a proper subset of $P$.
	
	Our proof builds on the ordering and insertion arguments
	in~\cite{BC26} and on the use of initial segments and conditional
	counts in~\cite{Hei26}. The difficulty here is already
	visible in the example of $B_3$. In height order its only relation is
	$1\prec3$, and the heights are $4/3,2,8/3$. These three heights do
	not change if we put an arbitrary poset above $B_3$. Consequently, an
	argument based on the first three elements must distinguish a copy of
	$B_3$ which is an ordinal summand from one which only appears to be
	so. We return to precisely this question in Section~\ref{one}.
	
	\section{Rank and prefix probabilities}\label{ranks}
	
	Recall that the \defnb{height} of an element \(i\) of \(P\) is
	its expected rank \(h_i:=\E f(i)\) in a uniformly random linear
	extension. Suppose we reveal the elements of this extension one at
	a time. Once all the predecessors of \(i\) have appeared, how long
	do we have to wait for \(i\)? We begin with a simple observation
	about the distribution of this waiting time.
	
	\subsection{Heights and waiting times}
	Let \(D_i:=\{j\in P:j\prec i\}\) be the set of strict predecessors
	of \(i\), and let
	\[
	T_i:=\max_{j\prec i} f(j),\qquad S_i:=\min_{i\prec j} f(j),
	\]
	where the maximum and minimum of the empty set are taken to be
	\(0\) and \(|P|+1\), respectively. Write
	\[
	M_i:=\E T_i,\qquad w_i:=h_i-M_i,\qquad
	a_i:=\frac{e(P-i)}{e(P)}.
	\]
	We call \(w_i\) the \defnb{mean wait} and \(a_i\) the \defnb{mass}
	of \(i\). Here, as usual, \(P-i\) denotes the poset obtained by
	deleting \(i\), and \(e(P)\) is the number of linear extensions of~\(P\).
	
	Delete \(i\) from a uniformly random linear extension of \(P\).
	Given the resulting linear extension of \(P-i\), there are
	\(J:=S_i-T_i-1\) positions in which we can reinsert \(i\), all
	equally likely. In particular, \(f(i)-T_i\) and \(S_i-f(i)\) are
	both conditionally uniform on \([J]\). Note that the probability
	of obtaining a given linear extension of \(P-i\) is \(J/e(P)\),
	since it arises from exactly \(J\) linear extensions of~\(P\).
	It follows that
	\begin{equation}\label{insert}
		\begin{aligned}
			a_i&=\E(1/J)=\PP(f(i)=T_i+1),\\
			w_i&=\E(S_i-f(i))=\frac{1+\E J}{2}\ge\frac{1+1/a_i}{2},
		\end{aligned}
	\end{equation}
	where the last inequality follows from Jensen's inequality.
	In particular, if \(i\prec j\), then \(S_i\le f(j)\) and
	\(f(i)\le T_j\), so that
	\[
	h_j\ge h_i+w_i,\qquad h_j\ge h_i+w_j.
	\]
	
	The main estimates on heights and waiting times that we need are
	collected in the following proposition. Of particular importance
	is the fact that the height of an element differs from its label by
	at most \(1.36\), independently of the size of~\(P\).
	
	\begin{proposition}[Rank bounds]\label{rankprop}
		Suppose that \(\delta(P)\le q\). Then the heights of the elements
		of \(P\) are distinct. Label the elements in increasing order of
		height. For all \(i<j\), we have \(\PP(j\triangleleft i)\le q\),
		and for every \(i\), we have
		\[
		|h_i-i|\le1.36,\qquad a_i>1/28,\qquad w_i<20.25.
		\]
		For two consecutive labels \(i,i+1\), let
		\(v:=\max(w_i,w_{i+1})\) and \(W:=w_i+w_{i+1}\). Then
		\begin{equation}\label{gaps}
			h_{i+1}-h_i\ge\max\{.66465,\ I(v)+.0930v,\ .3889+.0728W\}.
		\end{equation}
		Here \(I(v)\) is given by the entry in the second row corresponding
		to the largest number in the first row that does not exceed~\(v\).
		\begin{center}\small
			\setlength{\tabcolsep}{4pt}
			\begin{tabular}{@{}c*{9}{r}@{}}\toprule
				\(v\) at least&1&4&5&6&7&8&10&14&19\\
				\(I(v)\)&.4416&.4523&.4588&.4635&.4668&.4689&.4723&.4755&.4773\\\bottomrule
			\end{tabular}
		\end{center}
		Finally, suppose there is an element outside \(\{i,\ldots,j\}\)
		incomparable with every element of this set. Then
		\[
		h_j-h_i\ge b(j-i),\qquad
		b(9s+r):=7.1140s+b(r)\quad (s\ge0,\ 0\le r<9),
		\]
		where \(s,r\) are integers and \(b(r)\) is given by the following table.
		\begin{center}\small
			\setlength{\tabcolsep}{4pt}
			\begin{tabular}{@{}c*{9}{r}@{}}\toprule
				\(r\)&0&1&2&3&4&5&6&7&8\\
				\(b(r)\)&0&.66465&1.3646&2.2553&2.9765&3.9013&4.6547&5.4975&6.2795\\\bottomrule
			\end{tabular}
		\end{center}
	\end{proposition}
	
	We defer the proof of Proposition~\ref{rankprop} to
	Appendices~\ref{pairs}--\ref{rec}. Note that \(i\prec j\) implies
	\(h_i<h_j\), so that \([n]\) is an order ideal for every
	\(n\le |P|\). We also record a useful consequence of~\eqref{gaps}.
	Since \(I\) is nondecreasing and \(h_{i+1}\le i+2.36\), we have
	\begin{equation}\label{end}
		h_i+.0930 w_i\le i+2.36-I(w_i)\le i+1.9184
	\end{equation}
	whenever \(i<|P|\).
	
	\subsection{Probabilistic tools and coordinates}\label{foundations}
	In this subsection we recall three classical inequalities and
	explain how we apply them to random linear extensions. The results
	of this subsection hold for all finite posets. In particular, we
	will apply them to posets obtained from \(P\) by deleting elements
	or imposing additional comparisons. We write \(t_+:=\max(t,0)\).
	
	\para{The Kahn--Saks inequality}
	For distinct elements \(x,y\) of a finite poset, let \(N_k\) be the
	number of linear extensions satisfying \(f(y)-f(x)=k\).
	By the log-concavity theorem of Kahn and Saks~\cite[Thm.~2.5]{KS84},
	\[
	N_k^2\ge N_{k-1}N_{k+1}\qquad (k>1).
	\]
	We apply this inequality separately on the two sides of zero,
	interchanging \(x\) and \(y\) for the negative differences.
	
	Recall also that the positive integers \(k\) for which \(N_k>0\)
	form an interval, possibly empty. Indeed, suppose we can impose
	\(x\prec y\). Any two linear extensions of the resulting poset are
	connected by a sequence of interchanges of adjacent incomparable
	elements. To see this, move the first element of the desired order
	to the front and proceed by induction. Each interchange changes
	\(f(y)-f(x)\) by at most one, as desired.
	
	\para{An upper bound on the mean wait}
	Let \(L_i:=f(i)-T_i\). To apply the Kahn--Saks inequality to
	\(L_i\), replace \(i\) by a two-element chain \(i'\prec i\), where
	\(i'\) has the same relations as \(i\) to all other elements.
	Fix a linear extension of the original poset and let \(j\ge1\).
	There is exactly one way to insert \(i'\) at distance \(j\)
	before \(i\) if \(L_i\ge j\), and none otherwise. Thus the number
	of extensions of the new poset with \(f(i)-f(i')=j\) is
	\(e(P)\PP(L_i\ge j)\).
	
	It follows that \(\PP(L_i\ge j)\) is log-concave in \(j\ge1\).
	By~\eqref{insert}, the first two terms of this sequence are \(1\)
	and \(1-a_i\). Since the ratios of successive nonzero terms are
	nonincreasing, we obtain
	\[
	\PP(L_i\ge j)\le(1-a_i)^{j-1},\qquad
	w_i=\sum_{j\ge1}\PP(L_i\ge j)\le1/a_i.
	\]
	If we condition on any consistent collection of comparisons, the
	same bounds hold with \(T_i\) and \(a_i\) computed in the resulting
	poset.
	
	\para{Pr\'ekopa's theorem}
	We use the following result of Pr\'ekopa~\cite[Thm.~6]{P}.
	Let \(g(x,y)\) be a nonnegative, jointly log-concave function.
	Then \(x\mapsto\int g(x,y)\,\dd y\) is log-concave whenever the
	integral is finite. In our applications, \(g\) is the exponential
	of a linear function on a convex region and vanishes outside this
	region.
	
	\para{Exponential spacings}
	Let \(f\) be a uniformly random linear extension of a finite poset
	\(Q\). Independently of \(f\), take \(|Q|+1\) independent exponential
	random variables \(E_1,\ldots,E_{|Q|+1}\) of mean one. Assign to
	each element \(i\) the time \(Z_i\), and define the ceiling \(R\), by
	\[
	Z_i:=\sum_{k=1}^{f(i)} E_k,\qquad R:=\sum_{k=1}^{|Q|+1}E_k.
	\]
	The joint density of the times and the ceiling is
	\begin{equation}\label{cone}
		\frac{e^{-R}}{e(Q)}\,
		\ind_{\{R\ge0,\ 0\le Z_i\le R\ \text{for all }i,\ 
			Z_i\le Z_j\ \text{if }i\prec j\}}.
	\end{equation}
	Indeed, for each fixed linear extension, the change of variables
	from the spacings to the times and the ceiling has Jacobian of
	absolute value one. The product of the exponential densities is
	\(e^{-R}\), and each linear extension has probability \(1/e(Q)\).
	The regions corresponding to distinct extensions intersect only
	on a set of measure zero.
	
	The advantage of these coordinates is that we can pass from times
	to ranks when computing expectations. For example,
	\[
	\E[Z_j-Z_i\mid f]=f(j)-f(i),\qquad
	\E[(Z_j-Z_i)_+\mid f]=(f(j)-f(i))_+,
	\]
	since the sign of the difference is determined by \(f\).
	The same argument applies to elements selected from the extension,
	such as the last predecessor or the first successor of \(i\),
	with the floor \(0\) and the ceiling \(R\) corresponding to ranks
	\(0\) and \(|Q|+1\), respectively.
	
	We will use two changes to these coordinates. First, delete an
	element \(i\). Given the remaining times and the ceiling, the possible
	values of \(Z_i\) form the interval between the time of the last
	predecessor and that of the first successor of \(i\). Let \(V\)
	denote its length. Integrating~\eqref{cone} with respect to \(Z_i\)
	multiplies the density for \(Q-i\) by \(Ve(Q-i)/e(Q)\). Thus
	\[
	\E_{Q-i}V=\frac{e(Q)}{e(Q-i)},
	\]
	and the marginal law of the remaining coordinates is the law for
	\(Q-i\) weighted by \(V/\E_{Q-i}V\).
	
	Second, we can translate all times so that a specified element
	\(x\) has time zero. The new floor is \(l:=-Z_x\), and the new
	ceiling is \(R':=R-Z_x\). Keeping \(l\) in place of the coordinate
	of \(x\), we obtain a change of variables with Jacobian of absolute
	value one. The factor \(e^{-R}\) in~\eqref{cone} becomes
	\(e^{l-R'}\), and all the constraints remain order inequalities.
	
	\para{Positive association}
	We use the following integral form of the FKG inequality~\cite{FKG},
	due to Karlin and Rinott~\cite[Thm.~2.3]{KR}.
	
	\begin{lemma}[FKG inequality]\label{assoc}
		Let \(w\) be a probability density on a product of real intervals.
		Suppose that for all \(x,y\),
		\[
		w(x)w(y)\le w(x\wedge y)w(x\vee y),
		\]
		where \(x\wedge y\) and \(x\vee y\) denote the coordinatewise
		minimum and maximum, respectively. Then
		\[
		\E_w(gh)\ge\E_w g\,\E_w h
		\]
		for any two coordinatewise increasing functions \(g,h\) with
		finite second moments.
	\end{lemma}
	
	The condition on \(w\) is called \defnb{log-supermodularity}.
	Note that it is unaffected by multiplication by a positive constant.
	Both the density in~\eqref{cone} and its translated version are
	products of functions of individual coordinates, restricted by
	order inequalities. Since these inequalities are preserved under
	coordinatewise minimum and maximum, both densities are
	log-supermodular. This remains true if we impose upper or lower
	bounds on individual coordinates.
	
	In particular, taking \(h\) to be the indicator of an increasing
	event of positive probability, we see that conditioning on this
	event can only increase the expectation of an increasing function
	\(g\). For a decreasing event, the inequality is reversed.
	
	\subsection{Probabilities of choosing the next element}\label{nextpoint}
	Let \(K\) be an order ideal of \(P\). Given that a linear extension
	begins with a specified ordering of \(K\) consistent with \(P\),
	the remaining elements form a uniformly random linear extension
	of \(P\setminus K\). We say that \(i\) is \defnb{available} if
	\(i\notin K\) and \(D_i\subseteq K\). Let \(\pi_i(K)\) be the
	probability that \(i\) is first in a uniformly random linear
	extension of \(P\setminus K\).
	
	\para{A lower bound on the first probability}
	We claim that for every available \(i\),
	\begin{equation}\label{first}
		\pi_i(K)\ge\frac1{2h_i-M_i-1}
		\ge c_i:=\frac1{2(i+1.36)-|D_i|-1}.
	\end{equation}
	The second inequality follows from \(M_i\ge |D_i|\) and
	Proposition~\ref{rankprop}. To prove the first, we show that
	deleting an order ideal can only decrease the expected time of
	the first successor of a remaining element.
	
	Indeed, let \(Q:=P\setminus K\), and fix the times of the elements
	of \(Q\) and the ceiling. Denote by \(U\) the volume of the set
	of possible times of the elements of \(K\). Since \(K\) is an
	ideal, all order relations between \(K\) and \(Q\) put the element
	of \(K\) below the element of \(Q\). Thus \(U\) is an increasing
	function of the retained coordinates. Let \(S\) be the time of
	the first successor of \(i\), or the ceiling if there is no such
	successor. All successors of \(i\) belong to \(Q\), so \(S\) is
	also an increasing function of these coordinates. Integrating
	out the times of the elements of \(K\) in~\eqref{cone} and applying
	Lemma~\ref{assoc}, we obtain
	\[
	\E_P S=\frac{\E_Q(US)}{\E_Q U}\ge\E_Q S.
	\]
	Here \(0\le U\le R^{|K|}\) and \(0\le S\le R\), so both functions
	have finite second moments.
	
	By~\eqref{insert}, \(\E_P S=h_i+w_i=2h_i-M_i\).
	In \(Q\), the element \(i\) is minimal and has mass \(\pi_i(K)\).
	Thus its mean wait equals its height in \(Q\), and another
	application of~\eqref{insert} gives
	\[
	2h_i-M_i\ge \E_Q S\ge 1+1/\pi_i(K).
	\]
	This proves~\eqref{first}.
	
	\para{Monotonicity of the first probability}
	Once \(i\) is available, its probability of being chosen next can
	only increase as we delete other elements. To see this, delete
	\(i\) from \(Q\). Since \(i\) is minimal in \(Q\), the interval
	of possible insertion times has length \(S\). Hence
	\[
	\frac1{\pi_i(K)}=\frac{e(Q)}{e(Q-i)}=\E_{Q-i} S.
	\]
	If we enlarge \(K\) to an ideal \(K'\) avoiding \(i\), then
	\(K'\setminus K\) is an ideal of \(Q-i\) containing no successor
	of \(i\). By the same volume argument, the expectation of \(S\)
	can only decrease. It follows that \(\pi_i(K')\ge\pi_i(K)\).
	
	In particular, at each subsequent step at which \(i\) is still
	present, the conditional probability of choosing \(i\) is at least
	\(\pi_i(K)\). Thus the probability that \(i\) does not appear in
	the first \(k\) positions of a uniform extension of \(Q\) is at
	most \((1-\pi_i(K))^k\). Summing over \(k\ge0\), we conclude that
	the expected rank of \(i\) in \(Q\) is at most \(1/\pi_i(K)\).
	By duality, the analogous statements hold for the probability of
	being last.
	
	\para{Elements with nested predecessor sets}
	Suppose that \(i<j\) and \(D_j\subseteq D_i\). In this case \(j\)
	is available as soon as \(i\) is available, provided \(j\) has
	not already appeared. We will use the following lower bound on
	the difference of their heights. Let
	\[
	m:=\#\{z\in D_i:D_j\subseteq D_z\}.
	\]
	Then
	\begin{equation}\label{earlier}
		h_j-h_i\ge
		\max\{.33315+.24855(h_i-M_j)+.2083m,\ .66465+.49835m\}.
	\end{equation}
	
	Indeed, \(i\) and \(j\) are incomparable, since \(j\prec i\)
	contradicts the height order and \(i\prec j\) would imply
	\(i\in D_j\subseteq D_i\). Let
	\[
	s:=1-q,\qquad d:=s^2/2-q^2,\qquad
	a:=\PP(f(j)=f(i)+1).
	\]
	We apply Lemma~\ref{comparison} in Appendix~\ref{local} with
	\(x=i\), \(y=j\), \(B=0\) and \(k=m\). The proof of that lemma
	uses the tools of Section~\ref{foundations} and is independent
	of Proposition~\ref{rankprop}. Here \(B=0\) since \(T_j\le T_i<f(i)\).
	By Proposition~\ref{rankprop}, \(p:=\PP(j\triangleleft i)\le q\).
	Replacing \(p\) by \(q\) in the lemma and using
	\((m+1)a\le p\le q\), we have
	\(\Delta_m(q)=mq-\binom{m+1}{2}a\ge mq/2\). Hence
	\[
	\begin{aligned}
		h_j-h_i&\ge s/2+d/a+qm/2,\\
		\frac1a&\ge\max\left\{\frac{h_i-M_j+qm/2}{q(1+q)},
		\frac{m+1}{q}\right\}.
	\end{aligned}
	\]
	Substituting the first lower bound on \(1/a\) gives the coefficients
	\[
	\frac s2,\qquad \frac{d}{q(1+q)},\qquad
	\frac q2\left(1+\frac{d}{q(1+q)}\right)
	\]
	of \(1\), \(h_i-M_j\) and \(m\), respectively. The second gives
	\(s/2+d/q\) and \(d/q+q/2\) as the coefficients of \(1\) and \(m\).
	Since \(h_i-M_j\ge0\), rounding these coefficients down gives
	\eqref{earlier}.
	
	\section{A finite test for all exterior orders}\label{cert}
	
	Suppose that we know the sets \(D_1,\ldots,D_n\) of strict
	predecessors of the first \(n\) elements in height order. We refer
	to the elements of \([n]\) as \defnb{named} and to the remaining
	elements as \defnb{exterior}. Recall that \([n]\) is an ideal of
	\(P\). Thus, we know the entire restriction of \(P\) to \([n]\).
	On the other hand, even the number of exterior elements can be
	arbitrarily large. How can we rule out such a configuration?
	
	Our approach is to condition on the relative order of the exterior
	elements in a random linear extension. We will show that, for a
	suitable linear combination of the inequalities in the preceding
	section and those derived below, the resulting sum can be computed
	by dynamic programming on the ideals of \([n]\). The key observation
	is that this sum is a polynomial of degree at most \(n+1\) in the
	multiplicities of certain ideals, no matter how many exterior
	elements there are.
	
	\subsection{Inequalities for initial segments}
	For an ideal \(K\subseteq[n]\), fix a linear extension of \(K\).
	Let \(W_K\) be the probability that a uniformly random linear
	extension of \(P\) begins with this \emph{particular} extension
	of \(K\). Let \(\lambda_K\) be the probability that, in addition,
	the next element is exterior, with the end of the list counted as
	an exterior entry. The number of completions in either case is
	independent of the chosen extension of \(K\). Conditioning on the
	next element gives
	\begin{equation}\label{prefix}
		W_K=\frac{e(P\setminus K)}{e(P)}
		=\lambda_K+\sum_{\substack{i\in[n]\setminus K\\ D_i\subseteq K}}W_{K+i},
		\qquad W_\varnothing=1 ,
	\end{equation}
	where \(K+i:=K\cup\{i\}\).
	
	For every available named element \(i\), we have
	\[
	W_{K+i}\ge c_i W_K,\qquad \lambda_{K+i}\ge c_i\lambda_K .
	\]
	The first inequality follows immediately from~\eqref{first}.
	For the second, suppose that our fixed listing of \(K\) is
	followed by an exterior element \(x\). By~\eqref{first}, the
	conditional probability that \(i\) comes next is at least \(c_i\).
	Since both \(i\) and \(x\) were available after \(K\), they are
	incomparable. Interchanging \(x\) and \(i\) gives an injection
	into the set of extensions counted by \(\lambda_{K+i}\).
	Similarly, if a collection of available exterior elements has
	total conditional probability at least \(c\) of coming next,
	then \(\lambda_K\ge cW_K\).
	
	Let \(J\) denote the random ideal consisting of the named elements
	preceding the first exterior element. If there are no exterior
	elements, set \(J=[n]\). We have
	\[
	\lambda_K=\frac{\PP(J=K)}{e(K)},\qquad
	W_K=\sum_{L\supseteq K}e(L\setminus K)\lambda_L ,
	\]
	where the sum is over ideals of \([n]\). Indeed, to complete the
	fixed listing of \(K\) up to the first exterior element when
	\(J=L\), we can choose any linear extension of \(L\setminus K\).
	Equivalently, the second identity follows by iterating~\eqref{prefix}.
	
	We can now write all our inequalities in terms of expectations
	of linear combinations of the random variables
	\begin{equation}\label{features}
		1,\quad f(i),\quad T_i,\quad
		\ind_{\{j\triangleleft i\}}\ (i<j,\ i\inc j),\quad
		\ind_{\{J=K\}}\ (K\text{ an ideal of }[n]).
	\end{equation}
	Here \(i,j\) range over \([n]\), and \(i\inc j\) means that
	\(i\) and \(j\) are incomparable.
	We refer to such a linear combination \(R\) as a \defnb{row}
	and write the corresponding inequality as \(\E R\le\eta_R\),
	where \(\eta_R\) is the stated error allowance, taken to be zero
	unless otherwise specified. For example, the bound in~\eqref{gaps}
	involving the coefficient \(.0930\) gives \(\E R\le0\) for
	\[
	R=f(i)-f(i+1)+.4416+.0930\bigl(f(i)-T_i\bigr).
	\]
	
	\subsection{The certificate criterion}
	Fix a linear extension of the restriction of \(P\) to the exterior
	elements. We call it an \defnb{exterior order}. By a \defnb{legal
		interleaving} we mean a linear extension of \(P\) inducing this
	exterior order. In particular, the relative order of the named
	elements is allowed to vary.
	
	\begin{lemma}[Certificate criterion]\label{criterion}
		For each row \(R\), subtract \(\eta_R+10^{-9}\) from its constant
		term. Take a linear combination of the resulting rows with
		nonnegative integer coefficients, at least one of which is positive.
		Round down each coefficient of the variables in~\eqref{features},
		including the constant term, to obtain an integer-valued score \(A\).
		If, for every exterior order, the sum of \(A\) over all legal
		interleavings is nonnegative, then the configuration is impossible.
	\end{lemma}
	
	\begin{proof}
		Each adjusted row has expectation at most \(-10^{-9}\). Thus the
		linear combination has strictly negative expectation. Since all the
		variables in~\eqref{features} are nonnegative, rounding down can
		only decrease the score. In particular, \(\E A<0\).
		On the other hand, conditional on an exterior order, all legal
		interleavings are equally likely. By assumption, the conditional
		expectation of \(A\) is nonnegative for every exterior order.
		Averaging gives \(\E A\ge0\), a contradiction.
	\end{proof}
	
	\subsection{Encoding the exterior order}
	Fix an exterior order \(x_1,\ldots,x_m\). Before placing \(x_j\)
	in a linear extension, we must have placed all its named
	predecessors. Since \(x_1,\ldots,x_{j-1}\) must also precede
	\(x_j\), we may replace this set of predecessors by the ideal
	\[
	G_j:=\bigcup_{k=1}^j \bigl(D_{x_k}\cap[n]\bigr).
	\]
	This does not change the set of legal interleavings. We call
	\(G_j\) the \defnb{requirement} of \(x_j\). Observe that
	\(G_1\subseteq\cdots\subseteq G_m\).
	
	We treat the first requirement \(g:=G_1\) separately, since the
	first exterior element determines \(J\). Extend the chain of
	distinct requirements to a saturated chain of ideals from \(g\)
	to \([n]\). For each proper ideal \(G\) on this chain, let
	\(z_G\) be the number of occurrences of \(G\) \emph{after} the
	first exterior element. In particular, \(z_G\) can be zero.
	Once the requirement is \([n]\), all named elements must have
	appeared and the rest of the interleaving is forced. Thus, for
	fixed \(n\), we have only finitely many chains to consider, and
	the only unbounded parameters are the nonnegative integers \(z_G\).
	
	\para{Example}
	Suppose that \(1\prec2\) are the only named elements and that
	the first exterior element and the next \(z\) exterior elements
	all have requirement \(\{1\}\). Suppose that all subsequent
	requirements are \([2]\). There are \(z+2\) possible positions
	for \(2\), according to the number \(k\) of exterior elements
	preceding it. The sum of the score \(f(2)-3\) is
	\[
	\sum_{k=0}^{z+1}(k-1)=-1+\binom z1+\binom z2 .
	\]
	This is negative at \(z=0\). For \(z=1+t\), however, the same
	expression becomes \(2\binom t1+\binom t2\), which is manifestly
	nonnegative for every integer \(t\ge0\). We will use this simple
	change of origin for polynomials in several variables.
	
	\subsection{The transfer rule}
	Write the score from Lemma~\ref{criterion} as
	\[
	A=a_0+\sum_i u_i f(i)+\sum_j v_j T_j
	+\sum_{\substack{i<j\\i\inc j}}s_{ij}\ind_{\{j\triangleleft i\}}
	+\sum_K t_K\ind_{\{J=K\}} .
	\]
	We compute the desired sum by keeping, at each ideal \(K\),
	a pair \((N_K,A_K)\) giving the number of partial interleavings
	and their total score so far. Initially, the pair at \(\varnothing\)
	is \((1,a_0)\) and all other pairs are zero.
	
	\para{Named elements}
	We call the interval between two consecutive exterior entries a
	\defnb{free slot}. We also allow a free slot before the first and
	after the last exterior entry. In a free slot we may insert any
	number of named elements, possibly none. Visit the ideals in order
	of increasing size. For every available named element \(i\), add
	\[
	\bigl(N_K,\ A_K+c(K,i)N_K\bigr)
	\quad\text{to the pair at }K+i,
	\]
	leaving the pair at \(K\) unchanged. Here
	\[
	c(K,i)=(|K|+1)\left(u_i+\sum_{j:\,D_j\setminus K=\{i\}}v_j\right)
	+\sum_{\substack{j<i,\ j\notin K\\ j\inc i}}s_{ji}.
	\]
	Indeed, \(i\) has rank \(|K|+1\) among the named elements.
	It is the last predecessor of \(j\) precisely when
	\(D_j\setminus K=\{i\}\). Finally, placing \(i\) before a
	still absent \(j<i\) contributes \(s_{ji}\). By retaining the
	pair at \(K\), we count the possibility of ending the slot
	there. Every legal listing within the slot corresponds to
	exactly one path of these insertions.
	
	\para{Exterior elements}
	For an exterior entry with requirement \(G\), discard the pairs
	at all \(K\) with \(G\not\subseteq K\). At each remaining ideal
	\(K\) add \(N_K d(K)\) to \(A_K\), where
	\[
	d(K)=\sum_{i\notin K}u_i+\sum_{j:\,D_j\not\subseteq K}v_j .
	\]
	This accounts for the difference between rank in \(P\) and rank
	among the named elements. Each exterior entry increases by one
	the rank of every absent named element and the last predecessor
	rank of every element with a predecessor still absent.
	At the \emph{first} exterior entry also add \(N_K t_K\), since
	at this step \(J=K\).
	
	Begin with a free slot and follow each exterior entry by another
	free slot. At the end, \(A_{[n]}\) is the desired sum. When there
	is no exterior entry, use a single free slot and take \(J=[n]\),
	which gives the same answer as \(g=[n]\).
	
	\begin{lemma}[Finite expansion]\label{poly}
		For a fixed chain of requirements as above,
		\[
		A_{[n]}=\sum_{|\alpha|\le n+1}c_\alpha
		\prod_G\binom{z_G}{\alpha_G},
		\qquad |\alpha|:=\sum_G\alpha_G .
		\]
		The coefficients can be computed using only the transfer rule
		and subtraction.
	\end{lemma}
	
	\begin{proof}
		After the first exterior entry, let \(T_G\) be the linear operator
		which processes an entry with requirement \(G\) and fills the
		following free slot. Let \(\Pi_G\) be the projection onto the
		coordinates indexed by ideals containing \(G\), and write
		\(D_G:=T_G-\Pi_G\) for the difference of these operators.
		On the image of \(\Pi_G\), we have \(T_G=I+D_G\).
		Moreover, \(T_G\) kills the other coordinates and maps into
		the image of \(\Pi_G\).
		
		Even for \(z_G=0\), we may project onto this image at the start
		of the corresponding block. Indeed, the next requirement, if any,
		contains \(G\), and in the end we only read the coordinate at
		\([n]\). Thus we may use the binomial theorem on each block
		separately, applying
		\[
		(I+D_G)^{z_G}\Pi_G
		=\sum_{r=0}^{z_G}\binom{z_G}{r}D_G^r\Pi_G
		\]
		in chain order. No commutativity between different blocks is needed.
		
		It remains to bound the degree. Every nonzero transition of \(D_G\)
		either strictly increases the ideal or sends a count to a score at
		the same ideal. Along a path the former can happen at most \(n\)
		times, and the latter at most once, since no score ever contributes
		to a count. Thus all terms of total degree greater than \(n+1\)
		vanish. Applying the indicated differences and projections in order
		gives the coefficients \(c_\alpha\), as claimed.
	\end{proof}
	
	\subsection{Checking nonnegativity}
	If all \(c_\alpha\ge0\), then \(A_{[n]}\ge0\) for all choices
	of the multiplicities \(z_G\).
	Otherwise, for a variable \(z\) occurring in a term with a negative
	coefficient, consider separately \(z=0\) and \(z=1+t\), \(t\ge0\).
	For the latter apply Pascal's identity, as in the example above.
	A negative constant term or an unresolved sign at the prescribed
	depth limit causes the test to fail.
	
	We describe a shortcut which often makes the polynomial expansion
	unnecessary. By backward induction on the ideals, compute the
	minimum cost \(C_K\) of completing the named order from \(K\),
	ignoring all exterior entries. Thus \(C_{[n]}=0\) and
	\[
	C_K=\min_{i\ \mathrm{available}}\bigl(c(K,i)+C_{K+i}\bigr)
	\quad (K\ne[n]),
	\]
	where the minimum is over named elements. Suppose all remaining
	exterior charges are nonnegative and \(A_K+N_K C_K\ge0\) at every
	surviving ideal. The latter inequalities are preserved by the
	transfer rule, since \(C_K\le c(K,i)+C_{K+i}\), and by addition of
	pairs. In particular, we obtain \(A_{[n]}\ge0\). The same argument
	works for \(D_G\). At an unchanged ideal containing \(G\), the
	contribution of \(D_G\) is just \((0,N_K d(K))\).
	
	For each possible next requirement \(G\), the checker can therefore
	test \(D_G\) followed by all possible continuations. To see why this
	suffices, write \(T_G=D_G+\Pi_G\). The contribution of \(\Pi_G\)
	is the same as if this exterior entry were omitted, since all later
	requirements contain \(G\). Induction on the remaining length now
	applies, with the coordinate at \([n]\) as the base case. If the
	difference test fails, one can instead take the full step \(T_G\)
	and test all its continuations. The checker takes only a bounded
	number of such full steps before reverting to Lemma~\ref{poly}.
	
	\section{The branching procedure}\label{tree}
	
	\subsection{The nodes of the tree}
	We are now ready to describe the case analysis. Encode a subset
	\(K\) of the named elements by \(\sum_{i\in K}2^{i-1}\), and
	let \(d_i\) be the code of \(D_i\). For example, \(d_i=5\) means
	that \(D_i=\{1,3\}\). We also use these codes as subscripts, so
	that \(W_5=W_{\{1,3\}}\) whenever \(\{1,3\}\) is an ideal.
	We call an element \(i\) a \defnb{child of \(1\)} if \(d_i=1\),
	i.e., if its only strict predecessor is \(1\).
	
	The word \((d_1,\ldots,d_n)\) determines the order on the named
	elements. It is also useful to distinguish, for instance, whether
	we have already seen all the minimal elements of \(P\). For this
	reason, each node consists of a word together with a \defnb{mode}
	recording additional information about the remaining elements.
	The following table gives the modes and the restrictions on the
	next code \(z=d_{n+1}\). In every case \(z\) must encode an ideal
	of the named poset. All children in the table are children of \(1\).
	
	\begin{center}\small
		\begin{tabular}{@{}c >{\raggedright\arraybackslash}p{.55\linewidth}
				>{\raggedright\arraybackslash}p{.28\linewidth}@{}}
			\toprule
			Mode&Condition&Restriction on \(z\)\\\midrule
			0&An exterior minimal element remains.&None\\
			3&All minimal elements are named.&\(z\ge1\)\\
			1&There is a further child after label \(3\).&\(z\ge1\)\\
			4&There is a further child after labels \(3,4\).&\(z\ge1\)\\
			5&Only \(3,4\) are children. Neither code \(2\) nor code \(3\) occurs.&\(z\ge4\)\\
			6&Only \(3,4\) are children. A code \(2\) or \(3\) is still required.&\(z\ge2\)\\
			2&Only \(3,4\) are children. A code \(2\) or \(3\) has occurred.&\(z\ge2\)\\
			7&Only \(3\) is a child. Code \(2\) is absent.&The ideal contains \(1\) and at least one of \(2,3\).\\
			\bottomrule
		\end{tabular}
	\end{center}
	
	\subsection{The branching rule}
	We begin with the word \((0)\) in mode \(0\). Indeed, the original
	component has at least two minimal elements, since a unique minimum
	would be comparable with every element. If a node has a certificate
	as in Lemma~\ref{criterion}, we discard it. Otherwise, we append in
	turn the code of each allowed ideal. The mode remains unchanged
	except in the following cases.
	\begin{enumerate}
		\item In mode \(0\) we always retain the continuation in mode \(0\).
		Whenever we append a zero, we also consider mode \(3\), allowing
		for the possibility that we have just seen the last minimal element.
		\item In mode \(3\), the word \((0,0,1)\) gives rise to two cases,
		according to whether there is a further child of \(1\) (mode \(1\))
		or none (mode \(7\)). The additional restriction in mode \(7\) is
		proved in Section~\ref{one}.
		\item In mode \(1\), if \(4\) is a child, we branch into modes
		\(4,5,6\). If a child with label greater than \(4\) appears in
		mode \(1\) or \(4\), we return to mode \(3\).
		\item In mode \(6\), the first appearance of code \(2\) or \(3\)
		takes us to mode \(2\).
	\end{enumerate}
	These alternatives cover every possible continuation. Note also
	that the first element of an exterior order has no exterior
	predecessor. Thus its requirement \(g\) satisfies the same
	restriction as the next predecessor set in the table. This is
	the only restriction on the exterior order that we impose in
	Section~\ref{cert}.
	
	\subsection{The first inequalities}
	In mode \(0\), an exterior minimal element \(i\) has probability
	\(a_i>1/28\) of appearing first, by Proposition~\ref{rankprop}.
	By the monotonicity in Section~\ref{nextpoint}, we obtain
	\(\lambda_K\ge W_K/28\) for every named ideal \(K\).
	When \(1,2\) are the only minimal elements, \(1\) appears first
	with probability at least \(1-q\), whence \(h_1\le1/(1-q)<1.50083\).
	
	Finally, suppose that an exterior element with a prescribed
	predecessor set is required. It is incomparable with every named
	element whose label exceeds its largest predecessor label, since
	\([n]\) is an ideal. If it has no predecessors, this holds for
	all named elements. Thus we may apply the bound \(b\) of
	Proposition~\ref{rankprop} to every subinterval of this block.
	The same observation applies whenever a later named element is
	known to be incomparable with a whole interval of labels.
	
	\section{The case of a single child}\label{one}
	
	We begin with mode~\(7\). The only minimal elements are \(1\) and
	\(2\), and \(3\) is the unique child of \(1\). Thus the first three
	elements in height order induce a copy of \(B_3\). Recall that
	\(\delta(B_3)=1/3\). How much can the rest of the poset affect the
	relative order of these three elements?
	
	Every linear extension starts with exactly one of \(2,12,13\).
	The probability of starting with \(2\) is at most \(q\), since
	\(2\triangleleft1\) in this case. By interchanging \(12\) and \(21\)
	we get the same bound for \(12\). Finally, \(13\) implies
	\(3\triangleleft2\), so its probability is also at most \(q\).
	It follows that each of the three probabilities lies in
	\([1-2q,q]\).
	
	Suppose that some element \(i\) has code~\(2\), i.e., \(D_i=\{2\}\).
	Since \(h_i=w_i+h_2<20.25+3.36\), it follows from \eqref{first}
	that the probability of starting with \(2i\) is at least
	\((1-2q)/50\). On the other hand, the probability of starting
	with \(2\) but not with \(21\) is at most
	\(q-(1-2q)=3\eps<(1-2q)/50\), a contradiction.
	This proves the exclusion of code~\(2\) in Section~\ref{tree}.
	In particular, every element with label greater than \(3\) lies
	above \(1\) and at least one of \(2\) and \(3\).
	Indeed, the first exception would be a third minimal element, another
	child of \(1\), or an element of code~\(2\).
	
	\subsection{Consequences of near equality}
	The three possible beginnings are now \(12,21,13\). In the notation
	of Section~\ref{cert}, their respective probabilities are \(t,t,s\),
	where
	\[
	t=W_3,\qquad s=W_5,\qquad 2t+s=1.
	\]
	Put \(u=W_7\), the probability of any one specified listing of
	\([3]\) at the beginning of the extension. Given that the first
	element is \(1\), the conditional probabilities of choosing \(2\)
	and \(3\) next are \(t/(t+s)\) and \(s/(t+s)\), respectively.
	Both are at least
	\(\rho=(1-2q)/(2q)\).
	By Section~\ref{nextpoint}, the same lower bound holds at every
	subsequent step as long as the element in question is available.
	In particular, \(u\ge\rho\max(t,s)\). For either of the two
	elements, once it is available, the expected number of steps
	until it appears is at most \(1/\rho\). Conditioning on the three
	beginnings gives
	\[
	\begin{aligned}
		h_1&=1+t, & h_2&\le 3t+3s+(s-u)/\rho,\\
		2+2t&\le h_3, & h_3&\le2+2t+2(t-u)/\rho .
	\end{aligned}
	\]
	For example, \(2\) has rank \(2\) and \(1\) on \(12\) and \(21\),
	respectively. On \(13\), its earliest possible rank is \(3\).
	The probability that the extension starts with \(13\) but not
	\(132\) is \(s-u\), giving the error term \((s-u)/\rho\) in
	the estimate for \(h_2\).
	
	For use in the certificates, we record the following rounded
	inequalities. An entry \(A\le B\) with allowance \(c\) means that
	\(A\le B+c\eps\). This convention allows us to use the same
	linear combinations with the indicated error terms.
	\begin{center}
		\begin{tabular}{@{}lr@{\qquad}lr@{}}\toprule
			Inequality&\(c\)&Inequality&\(c\)\\\midrule
			\(1/3\le s\)&2&\(2h_2-h_3\le2\)&30\\
			\(h_2\le7/3\)&12&\(h_2\le2+2(s-u)\)&12\\
			\(h_3\le10/3\)&20&\(h_3\le8/3+4(t-u)\)&20\\\bottomrule
		\end{tabular}
	\end{center}
	Indeed, \(s\ge1-2q=1/3-2\eps\). Substituting
	\(u\ge\rho\max(t,s)\) in the height bounds gives
	\(h_2\le1.5+q/2+q/\rho\) and \(h_3\le2+2q/\rho\).
	Combining the former with \(h_3\ge2+2(1-2q)\) gives the bound
	on \(2h_2-h_3\). The errors in the last two inequalities on the
	right are bounded by \(1.5\eps+q(1/\rho-2)\) and
	\(2\eps+2q(1/\rho-2)\), respectively.
	
	For a nonempty set \(A\) of labels, write
	\(M(A)=\E\max_{i\in A}f(i)\).
	As \(\min\{f(1),f(2)\}=1\) and
	\(\E\min\{f(2),f(3)\}=2-t\), we have
	\(M(\{1,2\})=t+h_2\), \(M(\{1,3\})=h_3\) and
	\(M([3])=h_2+h_3-2+t\). Thus
	\begin{equation}\label{triplemeans}
		M(\{1,2\})\le2.67016,\quad M(\{1,3\})\le3.33922,\quad
		M([3])\le4.00938 .
	\end{equation}
	
	\subsection{The two sides of the triple}
	Among the elements of \(P\setminus[3]\), distinguish those above \(2\)
	but not \(3\), and those above \(3\) but not \(2\). We call these
	the two \defnb{sides} of the triple. Their minimal elements have
	codes \(3\) and \(5\), respectively, corresponding to predecessor
	sets \(\{1,2\}\) and \(\{1,3\}\).
	The key point is that the two sides must interact with the triple
	in nearly the same way.
	
	\begin{lemma}\label{sides}
		Both codes \(3\) and \(5\) occur. If exactly one element has one
		of these codes, its label is smaller than every label of the
		other code.
	\end{lemma}
	\begin{proof}
		Take a uniformly random linear extension of \(S=P\setminus[3]\).
		Let \(U\) be the length of its longest initial segment consisting
		entirely of elements above \(2\) but not \(3\), and define \(V\)
		similarly with \(2\) and \(3\) interchanged. Write
		\(u_0=\E_S U\) and \(v_0=\E_S V\).
		
		Each extension of \(S\) gives rise to exactly \(3+2U+V\)
		extensions of \(P\). Indeed, if we start with either \(12\) or
		\(21\), we may insert \(3\) after any of the first \(0,\ldots,U\)
		elements of the extension of \(S\). Similarly, after \(13\) we
		may insert \(2\) after \(0,\ldots,V\) elements. Put
		\[
		N=3+2u_0+v_0,\qquad \beta=\frac q{1-2q}.
		\]
		Counting the extensions beginning with \(12\) and \(13\), respectively,
		we obtain
		\[
		t=\frac{1+u_0}{N},\qquad s=\frac{1+v_0}{N},\qquad
		\frac{1}{\beta}\le\frac{1+u_0}{1+v_0}\le\beta,
		\]
		where the inequalities follow from \(s,t\in[1-2q,q]\).
		
		If both sides were empty, \([3]\) would lie below all remaining
		elements, contrary to the connectedness of the original
		incomparability component. A nonempty side contains a minimal
		element \(i\) of \(S\) of the corresponding code. By \eqref{first}
		and \eqref{triplemeans}, the probability that \(i\) comes first
		in \(S\) exceeds \(1/43\), since
		\(2w_i+M_i-1<2(20.25)+3.33922-1<43\).
		Thus \(\max(u_0,v_0)>1/43\). Since \(\beta<1+1/43\), the ratio
		bound implies that both sides are nonempty.
		
		Let \(A=\PP_S(U>0)\) and \(B=\PP_S(V>0)\).
		As long as the initial segment on the first side continues,
		the minimal elements outside this side remain available with
		total probability at least \(1-A\), by Section~\ref{nextpoint}.
		Thus \(\PP_S(U\ge k)\le A^k\), and similarly for \(V\).
		Summing the two geometric series gives
		\[
		u_0\le\frac{A}{1-A},\qquad v_0\le\frac{B}{1-B}.
		\]
		Since \(A+B\le1\), we have \(u_0v_0\le1\). At least one of the
		means is at most \(1\), so the ratio bound gives
		\(\max(u_0,v_0)\le2\beta-1<1.01\), whence \(N<6.03\).
		
		Now suppose \(j\) is the only element of one code, and let \(i\)
		be any element of the other code. Write \(a,b\) for the first
		probabilities of \(i,j\) in \(S\), and \(X,Y\) for the mean
		lengths of the initial segments on their respective sides.
		Every nonempty initial segment on the side of \(j\) starts with
		\(j\). In particular, \(Y\le b/(1-b)\).
		
		\para{A lower bound for \(b\)}
		Let \(y\) be the smallest label of code \(3\) or \(5\).
		By Proposition~\ref{rankprop} and \eqref{triplemeans},
		\(y\le h_y+1.36<20.25+3.33922+1.36<27\).
		Suppose \(17\le y\le26\). Every element of label \(4\) through
		\(x=y-1\) is above the whole triple, so \(D_y\subseteq D_x\).
		Here we use \eqref{cap} of Section~\ref{delay} with \(B=k=0\)
		and \(M=3.33922\). The proof of that estimate is independent
		of the present lemma. Direct substitution for the ten possible
		values of \(y\) gives the contradiction
		\[
		y-2.36\le h_x\le F(y,3.33922,0,0)<y-2.36 .
		\]
		Thus \(y\le16\). It is minimal in \(S\), with exactly two predecessors
		in \(P\). By \eqref{first}, its first probability in \(S\) is at least
		\(1/(2(16+1.36)-3)>1/32\). Consequently
		\(\max(X,Y)>1/32\). Since \(1+Y\ge(1+\max(X,Y))/\beta\) and
		\(Y\le b/(1-b)\), we obtain the useful bound
		\begin{equation}\label{singleton}
			b>1-32\beta/33>1/37.
		\end{equation}
		Note that \(y\) need not lie on the side of \(j\).
		
		\para{Comparison in the smaller poset}
		Suppose, towards a contradiction, that \(i<j\), and let
		\(p=\PP_S(j\triangleleft i)\). Although
		\(\PP_P(j\triangleleft i)\le q\), deleting the triple may change
		this comparison probability. To bound \(p\), observe that each
		extension counted by \(p\) gives at least three extensions of \(P\)
		with \(j\triangleleft i\). Moreover, every extension of \(S\)
		beginning on the side of \(j\) is counted by \(p\) and contributes
		at least as many additional extensions as the length of its initial
		segment on that side. Thus \(3p+Y\le qN\), and
		\begin{equation}\label{pupper}
			b\le p\le(qN-Y)/3\le (1+(3q-1)N)/3<.33555 .
		\end{equation}
		Here we used \(1+Y\ge(1-2q)N\) and \(N<6.03\).
		
		In \(S\) both points are minimal. Applying \eqref{minima} from
		Appendix~\ref{local} to \(S\) gives
		\[
		p\ \ge\sum_{k\ge0}\frac{b(1-ka)_+}{(1+b)^{k+1}}
		\ \ge 1-\frac ab\bigl(1-(1+b)^{-1/a}\bigr).
		\]
		Indeed, moving \(i\) to the front gives an injection from the
		extensions of \(S\) with \(i\) in a fixed position into those
		beginning with \(i\). It follows that
		\(\PP_S(f(i)>k)\ge(1-ka)_+\). For the second inequality, put
		\(m=\lfloor1/a\rfloor\), \(\xi=1/a-m\) and \(z=(1+b)^{-1}\).
		The sum equals \(1-(a/b)(1-(1-\xi)z^m-\xi z^{m+1})\), and
		convexity gives \((1-\xi)z^m+\xi z^{m+1}\ge z^{1/a}\).
		
		\para{Two tangent lines}
		To see that this lower bound contradicts \eqref{pupper},
		put \(t'=a/b\) and \(L=\log(1+b)/b\). Since
		\(a\le X\le\beta(1+Y)-1\) and \(Y\le b/(1-b)\), we obtain
		\[
		t'\le T(b):=\frac{1+(\beta-1)/b}{1-b}
		=\frac{\beta}{1-b}+\frac{\beta-1}{b}.
		\]
		For any \(\lambda>0\), the tangent line to \(1-e^{-x}\) at
		\(x=\lambda\) lies above the graph and has nonnegative intercept.
		Evaluating at \(x=L/t'\), we have
		\[
		1-p\le t'(1-e^{-L/t'})\le
		[1-(1+\lambda)e^{-\lambda}]T(b)+e^{-\lambda}L .
		\]
		The right side is convex in \(b\). Indeed, \(T\) is convex by
		partial fractions and \(L=\int_0^1(1+bs)^{-1}\,\dd s\).
		In view of \eqref{singleton} and \eqref{pupper}, it suffices to
		bound this expression at the endpoints of the following intervals,
		using a different tangent line on each interval.
		\begin{center}\small
			\begin{tabular}{@{}cccc@{}}\toprule
				Range of \(b\)&\(\lambda\)&Left endpoint, upper bound&Right endpoint, upper bound\\\midrule
				\([1/37,.2]\)&.85&.6632&.6556\\
				\([.2,.336]\)&.60&.6553&.6589\\\bottomrule
			\end{tabular}
		\end{center}
		The upper bounds in the table follow by using
		\(L\le\sum_{k=0}^4(-b)^k/(k+1)\) and
		\(e^{-\lambda}\ge\sum_{k=0}^7(-\lambda)^k/k!\), since the coefficient
		of \(e^{-\lambda}\) is \(L-(1+\lambda)T(b)<0\).
		Thus \(p\ge1-.6632>.33555\), contradicting \eqref{pupper}.
	\end{proof}
	
	\para{Consequences for the branching tree}
	Suppose neither code has appeared among the named elements.
	By Lemma~\ref{sides}, at least three elements of these two codes
	remain, with at least one of each code. Indeed, if both classes
	were singletons, each label would have to precede the other.
	If only one code has appeared, at least two elements of the
	missing code remain. Finally, if we have seen exactly one element
	of a given code and its label exceeds a label of the other code,
	there must be a further element of the former code.
	
	By \eqref{first} and \eqref{triplemeans}, each such exterior
	element contributes at least \(1/45\) to \(\lambda_K/W_K\)
	as soon as \(K\) contains its predecessors. For instance, when
	neither code has appeared, \(W_3,W_5\ge1-2q\) give
	\(\lambda_3+\lambda_5\ge3(1-2q)/45\).
	Hence we may use \(1/45\le\lambda_3+\lambda_5\) with
	allowance \(\eps\).
	
	\section{The case of two children}\label{two}
	
	We now turn to modes \(2,5\) and \(6\). As in Section~\ref{one},
	the only minimal elements are \(1\) and \(2\), but now \(1\) has
	exactly two children, \(3\) and \(4\). Our first goal is to bound
	the expected rank of the later of the two minimal elements.
	In mode~\(5\), every element outside \([4]\) lies above \(3\) or
	\(4\), and a separate counting argument gives two additional
	inequalities for the prefix probabilities.
	
	\subsection{The later of the two minimal elements}\label{twofirst}
	We claim that in all three modes,
	\begin{equation}\label{mean12}
		M([2])=\E\max\{f(1),f(2)\}\le3.245 .
	\end{equation}
	The key is to bound from below the conditional probability \(u\)
	of choosing \(2\) immediately after an initial \(1\). Indeed, if
	\(u\) is small, many extensions begin with \(13\) or \(14\).
	We will show that in this case at least one of the events
	\(4\triangleleft3\) and \(3\triangleleft2\) has probability greater
	than \(q\).
	
	Let \(r=\PP(1\triangleleft2)\), which is also the probability
	that the extension starts with \(1\). Put
	\(\alpha=(1-r)/r\) and \(Q=q/r=q(1+\alpha)\).
	The table gives our notation for the probabilities of the next
	choice, conditional on the indicated beginning.
	\begin{center}\small
		\begin{tabular}{@{}lll@{}}\toprule
			Start&Next choices&Probabilities\\\midrule
			\(1\)&\(2,3,4\)&\(u,v,w\), with \(u+v+w=1\)\\
			\(12\)&\(4\), or an element other than \(3,4\)&\(p,e\), respectively\\
			\(14\)&\(3\), or an element other than \(2,3\)&\(t,k\), respectively\\\bottomrule
		\end{tabular}
	\end{center}
	Note that neither \(p+e\) nor \(t+k\) need equal \(1\).
	Since \(12\) and \(21\) have the same probability \(ru\),
	the conditional probability of choosing \(1\) after \(2\)
	is \(u/\alpha\). Since \(r\ge1-q\), we have
	\[
	u\le\alpha\le q/(1-q)<.501,\qquad Q<.501 .
	\]
	By monotonicity of the first probabilities
	(Section~\ref{nextpoint}), we have \(p\ge w\), \(t\ge v\) and
	\(e\ge1-u/\alpha\). For the last inequality, observe that
	every alternative to \(1\) after an initial \(2\) remains
	available after \(21\) and differs from both \(3\) and \(4\).
	Interchanging the last two entries of \(142\) gives \(124\).
	Consequently \(w(1-t-k)=up\), or \(wk=w(1-t)-up\).
	
	\para{Two counting arguments}
	Set \(R=\alpha+u+2u(1-u/\alpha)\). We claim that
	\begin{equation}\label{twocount}
		Q\ge w+Rp,\qquad
		Q\ge (1-u-w)(1+w+w^2)-uv(p-w).
	\end{equation}
	First, consider extensions with \(4\triangleleft3\).
	The following four disjoint families all have this property.
	\begin{center}\small
		\begin{tabular}{@{}ll@{}}\toprule
			Beginning of the extension&Probability at least\\\midrule
			\(14\)&\(rw\)\\
			\(124\)&\(rup\)\\
			\(2\), with \(4\) immediately following \(1\)&\((1-r)p\)\\
			\(12b4\) or \(21b4\), with \(d_b=2\) or \(3\)&\(2ruep\)\\\bottomrule
		\end{tabular}
	\end{center}
	To see the third bound, note that neither \(3\) nor \(4\) can
	precede \(1\). Once \(1\) occurs, the conditional probability of
	choosing \(4\) next is at least \(p\), by monotonicity.
	The same argument gives the last bound, since the alternatives
	to \(3\) and \(4\) after \(12\) or \(21\) have code \(2\) or \(3\).
	Adding these bounds, dividing by \(r\) and using \(e\ge1-u/\alpha\)
	gives the first inequality in \eqref{twocount}.
	
	Next, consider extensions with \(3\triangleleft2\).
	The beginnings \(13,143,14c3\), where \(c\) ranges over all
	alternatives counted by \(k\), have probabilities at least
	\(rv,rwt,rwkt\), respectively. Dividing their sum by \(r\)
	and substituting \(wk=w(1-t)-up\), we obtain
	\[
	Q\ge v+t\big[w(2-t)-up\big].
	\]
	The function \(z\mapsto z[w(2-z)-up]\) is increasing on \([v,t]\)
	since \(w(1-t)\ge up\). Substituting \(v\) for \(t\) gives the
	second inequality of \eqref{twocount}.
	
	\para{Combining the two inequalities}
	Suppose, towards a contradiction, that \(u\le .372\).
	The first inequality in \eqref{twocount} and \(p\ge w\) give
	\(w\le Q/(1+R)\le q<.334\), since \(R\ge\alpha\).
	On the other hand, counting just \(13\) and \(143\) gives
	\[
	.501> Q\ge v(1+w)=(1-u-w)(1+w).
	\]
	The last product decreases in both variables. Substituting
	\(w=.334\) gives \(u>.29\), and substituting \(u=.372\) gives
	\(w>.2\).
	
	Set \(W=Q/(1+R)\) and \(F_u(z)=(1-u-z)(1+z+z^2)\).
	We now eliminate \(p\) from \eqref{twocount}. The first inequality
	gives \(R(p-w)\le(1+R)(W-w)\), whence
	\[
	uv(p-w)\le uv(1+1/R)(W-w)
	\le v(u+1/2)(W-w)\le\tfrac12(W-w).
	\]
	Here \(R\ge2u\), \(v<.51\), and \(u+.5\le.872\).
	On \([.2,.334]\) we have
	\[
	\tfrac12 < -F_u'(z)=u(1+2z)+3z^2<1.
	\]
	In particular, \(F_u(w)-F_u(W)\ge(W-w)/2\).
	The second inequality in \eqref{twocount} now yields
	\(Q\ge F_u(w)-uv(p-w)\ge F_u(W)\).
	
	\para{A comparison at the endpoint}
	The preceding bound is nearly tight when \(\alpha=.501\)
	and \(u=.372\). To compare with these values, let
	\(a=.501-\alpha,\ b=.372-u\) and
	\(R_* = .501+3(.372)-2(.372)^2/.501\).
	Then \(R_*-R\le3(a+b)\), since
	\(u^2/\alpha-(.372)^2/.501\le u^2(1/\alpha-1/.501)\le a\).
	Using \(Q=q(1+.501-a)<.501-qa\), together with
	\(.243(1+R_*)>.501\) and \(1+R>1.58\), gives
	\[
	(1+R)(W-.243)\le(.729-q)a+.729b,\qquad
	W\le.243+a/3+b/2 .
	\]
	Now \(F_u(.243)\ge F_{.372}(.243)+b\). Since
	\(-F'_u(z)<1\) throughout the interval between \(W\) and
	\(.243\), it follows that
	\[
	Q\ge F_u(W)\ge F_{.372}(.243)+b-a/3-b/2
	> .501-qa>Q,
	\]
	since \(F_{.372}(.243)=.501288865\). We conclude \(u>.372\).
	
	\para{Proof of \eqref{mean12}}
	Conditional on the first element being \(1\) or \(2\), the expected
	number of additional steps before the other minimal element appears is
	at most \(1/u\) or \(\alpha/u\), respectively, by
	Section~\ref{nextpoint}. Averaging with weights \(r\) and \(1-r\)
	gives
	\[
	M([2])\le1+\frac{1+\alpha^2}{(1+\alpha)u}
	\le1+\frac{.834}{.372}<3.245 .
	\]
	For the middle inequality, note that \(.372<u\le\alpha<.501\)
	and that the convex quadratic \(1+\alpha^2-.834(1+\alpha)\)
	is negative at both endpoints of this interval.
	This proves \eqref{mean12}.
	
	\subsection{Two more inequalities in the absence of codes 2 and 3}
	Suppose we are in mode~\(5\). We will count extensions by
	deleting \([4]\) and reinserting its elements, as in the proof of
	Lemma~\ref{sides}. Since neither code \(2\) nor code \(3\) occurs,
	every element outside \([4]\) lies above \(3\) or \(4\).
	
	Choose a uniformly random linear extension of \(P\setminus[4]\).
	Let \(U,V,L\) be the lengths of its longest initial segments
	avoiding successors of \(4,3,2\), respectively. Throughout this
	subsection, \(u,v,l\) denote their means. Note that \(UV=0\),
	since the first element of the extension is above \(3\) or \(4\).
	
	For a fixed extension of \(P\setminus[4]\), let \(F\) denote
	the number of extensions of \(P\) inducing this extension, and
	\(G,H\) the corresponding numbers subject to \(3\triangleleft2\)
	and \(4\triangleleft3\), respectively. We claim that, for
	\(A=\min(U,L)\) and \(B=\min(V,L)\),
	\[
	\begin{aligned}
		F&=8+3(U+V)+2L+(U+V)L+A+B,\\
		G&=3+U+2L+UL+A+BL-\tbinom B2,\\
		H&=4+3V+L+VL+B .
	\end{aligned}
	\]
	To see this, first omit \(1\) and \(2\). If \(3\triangleleft4\),
	the extension must start with \(3\), and we can insert \(4\)
	after \(j\) entries of the residual extension for \(0\le j\le U\).
	Similarly, if \(4\triangleleft3\), we start with \(4\) and insert
	\(3\) after \(0\le j\le V\) entries.
	
	We must now insert \(1\) at the beginning. The number of elements
	preceding the first successor of \(2\) is then
	\(T_j=L+2+\ind_{\{j\le L\}}\), with the usual convention if
	\(2\) has no successor. Indeed, we count the first \(L\) residual
	entries, \(1\), the first child and, if \(j\le L\), the other child.
	Inserting \(2\) in each of the \(T_j+1\) possible positions thus
	gives the following contributions.
	\[
	\begin{array}{c|ccc}
		\text{First child and range}&F&G&H\\\hline
		3,\ 0\le j\le U&T_j+1&T_j-1&0\\
		4,\ 0\le j\le V&T_j+1&(T_j-j-2)_+&T_j+1 .
	\end{array}
	\]
	In the second row the positive part is \(L+1-j\) when \(j\le L\)
	and zero otherwise. Summing columns gives the stated counts.
	
	Every extension of \(P\) determines a unique extension of
	\(P\setminus[4]\). Hence
	\[
	\PP_P(3\triangleleft2)=\frac{\E G}{\E F},\qquad
	\PP_P(4\triangleleft3)=\frac{\E H}{\E F}.
	\]
	Both probabilities are at most \(q=1/3+\eps\), so
	\(3\E G-\E F\) and \(3\E H-\E F\) are each at most
	\(R:=3\eps\E F\). We first show that \(R<1\).
	Indeed, \(\E F=e(P)/e(P\setminus[4])=1/W_{15}\). Applying
	\eqref{first} to the successive choices in \(1234\) gives
	\[
	W_{15}\ge (1-q)c_2c_3c_4
	=\frac{1-q}{5.72\cdot 6.72\cdot 8.72}>3\eps.
	\]
	
	\para{The first inequality}
	A useful cancellation occurs if we combine the two counts
	before averaging. Direct expansion gives
	\[
	\begin{aligned}
		(3H-F)+\tfrac12(3G-F)
		&=\tfrac92+\tfrac92V+3L-3U\\
		&\quad+\tfrac32\left(VL+B+BL-\tbinom B2\right).
	\end{aligned}
	\]
	The parenthesis is nonnegative since \(B\le L\). The left side
	has expectation at most \(3R/2\), so \(u\ge1.5+1.5v+l-R/2\).
	In particular \(u>1\).
	
	\para{The second inequality}
	Here we need to control the part of the run of length \(V\)
	that extends beyond the common initial segment of length
	\(B=\min(V,L)\). More precisely, we claim that
	\[
	\E[B(V-B)]\le\E B .
	\]
	Let \(\alpha=\PP(U>0)\). As in the proof of Lemma~\ref{sides},
	the minimal elements that would end the first run remain
	available throughout that run. Hence \(\PP(U\ge j)\le\alpha^j\)
	for \(j\ge1\), which together with \(u>1\) implies \(\alpha>1/2\).
	
	Conversely, a minimal element that can start the run counted
	by \(U\) would end the run counted by \(V\). Such elements
	remain available throughout the latter run, with total
	probability at least \(\alpha\). Thus, given any first \(h\)
	entries for which \(B\ge h\), the expected value of \(V-h\)
	is at most \((1-\alpha)/\alpha<1\). Since the event \(B\ge h\)
	depends only on those entries, we obtain
	\[
	\E[B(V-B)]\le\E\sum_{h=1}^B(V-h)
	\le\sum_{h\ge1}\PP(B\ge h)=\E B.
	\]
	The expansion of the second count is
	\[
	3G-F=1-3V+4L+2UL+2A+
	2B(L-B)+\binom{B+1}{2}-B(V-B).
	\]
	Since \(\binom{B+1}{2}\ge B\), the last two terms have nonnegative
	sum in expectation. Thus \(3v\ge1+4l-R\). Substituting in the
	first constraint gives \(u\ge2+3l-R\).
	
	Finally, after a specified listing of \(\{1,2,3\}\), there are
	\(1+U\) positions for \(4\) in the residual extension.
	The analogous counts for the missing elements \(3\) and \(2\)
	are \(1+V\) and \(1+L\), respectively. Thus
	\[
	(W_7,W_{11},W_{13})=W_{15}(1+u,1+v,1+l).
	\]
	Substituting the bounds on \(u,v\) and using \(RW_{15}=3\eps\)
	gives the desired inequalities
	\begin{equation}\label{extra}
		3W_{13}\le W_7+3\eps,\qquad 4W_{13}\le3W_{11}+3\eps .
	\end{equation}
	
	\section{Bounds for elements with few predecessors}\label{delay}
	
	Several of the modes in Section~\ref{tree} require an element
	with a specified predecessor set to occur somewhere beyond the
	named elements. What prevents us from postponing this element
	indefinitely in the height order? If its label \(y\) is large
	but its predecessors tend to appear early in a random extension,
	then \(w_y=h_y-M_y\) is large. As we will see, this forces a
	large gap between \(h_{y-1}\) and \(h_y\). Combined with the
	upper bound on \(h_y\), this gives an upper bound on the heights
	of the named elements.
	
	\subsection{The general estimate}
	Let \(y\) be such an exterior element and put \(x=y-1\).
	Assume \(x\inc y\). To apply the estimate, we need upper bounds
	\(M\ge M_y\) and \(B\ge B_0:=\PP(f(x)<T_y)\).
	Suppose \(B\le.18\), and assume further that \(y\ge8\) and
	\(M\le3.34\) whenever \(B>0\).
	We may always take \(k=0\). When \(D_y\subseteq D_x\) and \(B=0\),
	we may also take any integer \(0\le k\le m\), where \(m\) is the
	count in \eqref{earlier}. Put
	\[
	s=1-q,\quad C=\frac{s(s-B)/2-q^2}{q(1-B+q)},\quad
	I=I(\max(1,y-1.36-M)).
	\]
	For \(k=0\), let \(A=0\). For \(k>0\), assume that
	\(y-2.36-M+qk/2>0\), as will be the case in all our applications,
	and set
	\[
	U=\frac{q(1+q)}{y-2.36-M+qk/2},\qquad
	A=\max\{qk/2,\ kq-\tbinom{k+1}2 U\}.
	\]
	With this notation, we claim that
	\begin{equation}\label{cap}
		h_x\le F(y,M,B,k):=
		M+\frac{(y+2.36-I-M)/1.0930-s/2-CB}{1+C}-A.
	\end{equation}
	
	\begin{proof}
		Write \(p=\PP(y\triangleleft x)\le q\) and
		\(a=\PP(f(y)=f(x)+1)\). Lemma~\ref{comparison} in
		Appendix~\ref{local}, first with \(k=0\), gives
		\begin{align}
			h_y-h_x&\ge\frac{(1-p)(1-p-B_0)/2-p^2}{a}+(1-p)/2,\label{delay1}\\
			h_x-M_y+B_0&\le p(1-B_0+p)/a .\label{delay2}
		\end{align}
		These inequalities also hold if \(D_y=\varnothing\).
		Replacing \(p\) by \(q\) and eliminating \(1/a\) gives
		\[
		h_y-h_x\ge s/2+C(B_0)(h_x-M_y+B_0),
		\]
		where we have indicated the dependence of \(C\) on \(B\).
		For \(B>0\), the hypotheses give
		\(h_x-M_y\ge8-2.36-3.34>4/3\).
		For fixed \(H\ge4/3\), the function \(C(B)(H+B)\) is decreasing
		on \([0,.18]\), as can be checked by differentiation.
		Moreover, \(C(B)>0\) throughout this interval. Thus we can
		replace \(B_0\) by \(B\) and then \(M_y\) by \(M\) in the lower
		bound. For \(B=0\), only the latter substitution is needed.
		
		Now suppose \(k>0\), so \(B=B_0=0\).
		By Lemma~\ref{comparison}, after replacing \(p\) by \(q\), we
		can add \(\Delta_k(q)=kq-\binom{k+1}2a\) to the right side
		of \eqref{delay1} and to the left side of \eqref{delay2}.
		Indeed, \((k+1)a\le p\), and \(t^2/a-kt\) is increasing on
		\([p,q]\). We first use the weaker bound \(\Delta_k(q)\ge kq/2\).
		Together with \(h_x\ge y-2.36\), \eqref{delay2} gives
		\(y-2.36-M+qk/2\le q(1+q)/a\), i.e., \(a\le U\).
		Consequently \(\Delta_k(q)\ge A\). Eliminating \(1/a\) as above,
		we obtain in all cases
		\[
		h_y-h_x\ge s/2+C(h_x-M+B+A)+A .
		\]
		Finally, \(w_y\ge\max\{1,y-1.36-M\}\). By monotonicity of the
		function \(I\) in Proposition~\ref{rankprop}, \eqref{end} implies
		\(h_y\le M+(y+2.36-I-M)/1.0930\).
		Substituting this upper bound and solving for \(h_x\) gives
		\eqref{cap}.
	\end{proof}
	
	\para{Applying the estimate}
	The wait and displacement bounds give
	\(y\le h_y+1.36<M+21.61\). Throughout this section it will
	suffice to consider \(y\le26\).
	Suppose that \(n\) elements are named and that every element
	with label from \(n\) to \(x\) is incomparable with \(y\).
	To prove \(h_n\le H\), assume \(h_n\ge H\).
	By Proposition~\ref{rankprop}, we have \(h_x\ge y-2.36\) and
	\(h_x\ge H+b(x-n)\). We obtain a contradiction to \eqref{cap}
	as soon as we verify the following \defnb{direct test}.
	\begin{equation}\label{direct}
		\max\{y-2.36,\ H+b(x-n)\}>F(y,M,B,k).
	\end{equation}
	If this test is inconclusive, we propagate lower bounds \(h'_i\)
	on the heights from \(n\) to \(x\). Start with \(h'_n=H\).
	For each successive \(j\), let \(h'_j\) be the maximum of
	\(h'_i+b(j-i)\) over \(n\le i<j\) and any additional bounds
	available at \(j\). In particular, when \(M_j\le R\), we use
	the following consequences of \eqref{gaps} and \eqref{earlier}.
	\[
	\begin{aligned}
		h_j&\ge L(h_{j-1},R)=(h_{j-1}+.4416-.0930R)/.9070,\\
		h_{j+1}&\ge N(h_j,R)=h_j+.4416+.0930(h_j-R),\\
		h_j&\ge D(h_{j-1},R,k)=h_{j-1}+.33315+.24855(h_{j-1}-R)+.2083k .
	\end{aligned}
	\]
	The first two inequalities use \(w_j\ge h_j-R\).
	The last requires \(D_j\subseteq D_{j-1}\) and a lower bound
	\(k\) on the count in \eqref{earlier}. Since all three expressions
	are increasing in the input height, we may substitute the corresponding
	lower bounds \(h'_i\). We then replace \(H+b(x-n)\) by \(h'_x\)
	in \eqref{direct}. Once \(h_n\le H\) is established, it also
	gives \(h_i\le H-b(n-i)\) for each \(i\le n\) such that \(y\)
	is incomparable with every element from \(i\) through \(n\).
	
	\para{A refinement by deletion}
	If \(x\) has a greatest predecessor \(u\), then for every
	\(t\ne x\) we have
	\begin{equation}\label{erasure}
		\PP(x\triangleleft t)\le\frac{\E(f(t)-f(u))_+}{h_x-h_u}.
	\end{equation}
	To see this, let \(Q=P\setminus\{x\}\) and use the exponential
	coordinates of Section~\ref{foundations}. Translate the origin to
	\(u\), retaining the translated floor and ceiling.
	Let \(V\) be the length of the insertion interval for \(x\) and
	\(Z=(Z_t-Z_u)_+\). Both \(V\) and \(Z\) are increasing in the
	translated coordinates, since the lower endpoint of the interval
	is now fixed at zero. The density is proportional to the exponential
	of the floor minus the ceiling on a region defined by order
	inequalities. Thus Lemma~\ref{assoc} implies
	\[
	\E_Q Z\le \frac{\E_Q(VZ)}{\E_Q V}=\E_P Z.
	\]
	The portion of the insertion interval for which \(x\triangleleft t\)
	has length at most \(Z\). It follows that
	\[
	\PP_P(x\triangleleft t)
	\le\frac{\E_Q Z}{\E_Q V}
	\le\frac{\E_P Z}{h_x-h_u},
	\]
	where \(\E_Q V=1/a_x\ge w_x=h_x-h_u\) by
	Section~\ref{foundations}. Conditioning on the linear extension,
	we obtain \(\E_P Z=\E_P(f(t)-f(u))_+\), as desired.
	
	\subsection{An exterior minimal element or a further child}
	In mode~\(0\), let \(y\) be an exterior minimum.
	Then \(M=B=k=0\) and \(y\le21\).
	For convenience, we allow two additional values of \(y\)
	in the maximum below. Since \(y\) is incomparable with every
	earlier label, applying the span bound separately from \(i\) to
	\(n\) and from \(n\) to \(y-1\) gives, for \(i\le n\),
	\[
	h_i\le\max_{n<y\le23}
	\{F(y,0,0,0)-b(y-1-n)\}-b(n-i).
	\]
	
	In modes \(1\) and \(4\), let \(y\) be the first exterior child
	of \(1\). Here \(M_y=h_1\le M:=1.50083\).
	If \(1\prec x\), take \(B=0\). Otherwise, the conditional
	probability of choosing \(1\) remains at least \(1-q\) until
	\(1\) appears. For \(x\) to precede \(1\), all of \(D_x\)
	and then \(x\) must be chosen before \(1\). Thus
	\(B_0\le q^{|D_x|+1}\). We may take \(B=.11136\) for a
	nonminimal \(x\), and \(B=.03716\) if \(|D_x|\ge2\).
	Substituting \(B=.11136\) in \eqref{cap} gives
	\(F(y,M,B,0)<y-2.36\) for \(18\le y\le26\).
	Hence \(y\le17\), and \eqref{first} gives
	\(\lambda_K\ge.025W_K\) whenever \(1\in K\).
	
	For \(n=7,8,9\), we obtain \(h_n\le H\), where \(H=.8n+2.25\)
	for \(n=7,8\) and \(H=9.43\) for \(n=9\).
	Indeed, \eqref{direct} holds except possibly for
	\(y=n+3,\ D_x=\{2\}\). In this case \(M_x=h_2\le3.36\),
	so we may use \(h_x\ge L(H+b(1),3.36)\) instead.
	
	\para{A refinement at nine labels}
	Suppose \(3,\ldots,9\) are all above \(1\) and \(d_9\ge7\).
	We claim that we may take \(H=8.85\).
	
	First suppose \(1\prec x\). The direct test succeeds whenever
	we can take \(k=1\). If the count in \eqref{earlier} is zero,
	only \(y=11,12\) remain. No predecessor of \(x\) can then be
	above \(1\). A predecessor with label greater than \(9\) would
	therefore force a predecessor \(v>9\) of code \(2\), giving
	\(h_x\ge h_v+w_v\ge2(H+b(1))-3.36\), contrary to \eqref{cap}.
	Hence \(D_x\subseteq[2]\), so \(M_x\le h_1+h_2-1\le3.861\),
	and the bound \(L\) at \(x\) suffices.
	
	Now suppose \(1\not\prec x\). Choose an element \(v\) of code
	\(2\) among \(x\) and its predecessors. For each \(10\le v\le x\),
	apply \(L,N\) at \(v\) with \(R=3.36\). If \(v<x\), take
	\(B=.03716\). If \(v=x\), the greatest predecessor of \(x\)
	is \(2\). In this case \eqref{erasure} with \(t=1\) and
	\(\E(f(1)-f(2))_+\le h_1-1\le.50083\) allows us to take
	the smaller of \(.11136\) and \(.50083/(h'_x-3.36)\).
	These substitutions give the desired bound in each case.
	
	\subsection{An exterior element of code 2 or 3}
	In mode~\(6\), let \(y\) be the first exterior label of code
	\(2\) or \(3\), and put \(x=y-1\). By \eqref{mean12},
	\(M_y\le M:=3.245\). Since \(2w_y+M_y-1<43\),
	\eqref{first} gives \(\lambda_K\ge.022W_K\) if \([2]\subseteq K\).
	
	Suppose \(2\in D_n\). All elements from \(3\) to \(x\) are above
	\(1\) and incomparable with \(y\). Indeed, the first among them
	not above \(1\) would have code \(2\), and \(D_y\subseteq[2]\).
	Thus \(B_0=\PP(f(x)<T_y)\le E\), where
	\[
	E=\PP(\text{some exterior entry precedes }2)
	=\sum_{K:\,2\notin K}e(K)\lambda_K .
	\]
	Indeed, for \(x=n\) we have \(B_0=0\) by the assumption
	\(2\in D_n\). Otherwise \(x\) is itself exterior, and
	\(f(x)<T_y\) implies \(x\triangleleft2\).
	
	The advantage of using \(E\) is that the resulting bound on
	\(h_n\) can be made linear in the prefix probabilities.
	More precisely, we claim that \(h_n\le H_n+c_n E\) for the
	following choices of \(H_n,c_n\).
	\begin{center}\small
		\begin{tabular}{@{}lrrrrr@{}}\toprule
			\(n\)&7&8&9&10&11\\\midrule
			\(H_n\)&7.958&8.688&9.418&10.450&10.840\\
			\(c_n\)&6&6&6&6&9\\\bottomrule
		\end{tabular}
	\end{center}
	In the last column we assume, in addition, that \emph{each}
	element with label from \(5\) to \(11\) is above both \(1\) and
	\(2\). The checker verifies this hypothesis every time it uses
	the column. Some certificates use the weaker constant \(10.883\)
	in place of \(10.840\).
	
	\para{Reduction to two endpoints}
	For \(E\ge.18\), the claim follows from
	\(h_n\le n+1.36\le H_n+.18c_n\). Assume \(0\le E\le.18\)
	and put \(j=x-n\), so that \(0\le j\le18\).
	Write \(F_y(B)=F(y,M,B,0)\). Even when \(D_y\subseteq D_x\),
	we may use \eqref{cap} at \(B=E\), since for \(k=0\) the bound
	holds for any \(B\in[B_0,.18]\).
	To contradict \(h_n\ge H_n+c_nE\), it suffices to check
	the direct test at the two endpoints,
	\begin{equation}\label{twoends}
		H_n+c_n B+b(j)>F_y(B)\qquad(B=0,\ .18).
	\end{equation}
	Indeed the same strict inequality holds between the endpoints.
	To see this, put \(N=s(s-B)/2-q^2\), \(D=q(1-B+q)\) and
	\(T=(y+2.36-I-M)/1.0930-s/2\), where \(s=1-q\).
	For an affine lower bound \(L(B)\) of slope \(c_n\),
	\(L(B)>F_y(B)\) is equivalent to
	\[
	(L(B)-M)(D+N)-TD+BN>0 .
	\]
	Here \(D+N>0\), and this polynomial is concave since its quadratic
	coefficient is \(-c_n(q+s/2)-s/2\).
	
	We verify \eqref{twoends} first for all cases except
	\(n=11,\ j=1,2\). By \eqref{cap} and monotonicity of \(I\),
	increasing \(y\) by one increases \(F_y(0)\) and \(F_y(.18)\)
	by at most \(.733\) and \(.809\), respectively.
	For \(j=0\), the table gives lower bounds rounded down.
	\begin{center}\small
		\begin{tabular}{@{}lrrrrr@{}}\toprule
			\(n\)&7&8&9&10&11\\\midrule
			\(H_n-F_{n+1}(0)\)&.089&.094&.096&.399&.059\\
			\(H_n+.18c_n-F_{n+1}(.18)\)&.712&.642&.569&.796&.920\\\bottomrule
		\end{tabular}
	\end{center}
	At \(B=.18\), the excess of the left side of \eqref{twoends}
	over the right side is at least
	\(.569-.216-.019(18)>0\), since \(b(j)\ge .7903j-.216\).
	For \(B=0\) and \(j\ge3\), use \(b(j)\ge.74j\).
	Both bounds on \(b\) follow by checking the nine residue classes
	in Proposition~\ref{rankprop}. For \(n\le10\), the case \(j=1\)
	follows from \(b(1)=.66465\), and direct substitution at \(j=2\)
	gives \(H_n+b(2)-F_{n+3}(0)>.001\) in all four cases.
	
	\para{The last column}
	Let \(n=11\) and \(x\in\{12,13\}\).
	If some \(z\in D_x\) has \(5\le z\le11\), then \(D_y\subseteq D_z\)
	by the additional hypothesis. We may therefore use \eqref{cap}
	with \(B=0\) and \(k=1\), gaining at least \(q/2\).
	This suffices since \(.059+q/2+b(j)>.733j\) for \(j=1,2\).
	
	Otherwise we claim that \(h_x-h_{x-1}\ge.76\).
	If \(x\) has a predecessor with label greater than \(11\), that
	label must be \(x-1=12\), giving a gap of at least \(1\).
	In the remaining case \(D_x\subseteq[4]\). The three smallest
	ranks among the elements of \([4]\) sum to at least \(6\).
	Moreover \(h_1+h_2=1+M([2])\le4.245\) by \eqref{mean12}.
	Thus
	\[
	M_x\le h_1+h_2+h_3+h_4-6
	\le 4.245+4.36+5.36-6=7.965 .
	\]
	Under our assumption \(h_{11}\ge H_{11}+c_{11}E\), we have
	\(w_x\ge10.840+.66465-7.965\), so \eqref{gaps} proves the
	gap claim. We may now replace \(b(j)\) in \eqref{twoends} by
	\(.76+(j-1)\cdot.66465\). This improves the bound at \(.18\)
	and suffices at zero since \(.059+.76+(j-1)\cdot.66465>.733j\).
	This proves the last column.
	
	\subsection{A missing element on either side of the triple}
	Finally, suppose we are in mode~\(7\) with \(n=9\), and that
	Lemma~\ref{sides} requires an exterior element of code \(3\)
	or \(5\). Let \(y\) be the first exterior label of either code.
	By \eqref{triplemeans}, we may take \(M=2.67016\) for code \(3\)
	and \(M=3.33922\) for code \(5\). All elements from \(4\) through
	\(x=y-1\) are incomparable with \(y\), and \(10\le y\le26\).
	We give two tables of upper bounds \(H\) on \(h_9\).
	When several rows apply, we use the strongest bound.
	
	\para{Neither code has appeared}
	All elements from \(4\) through \(x\) are above the entire triple.
	Let \(k\) count the predecessors of \(x\) outside \([3]\).
	Each contributes to \(m\) in \eqref{earlier}. We take \(B=0\)
	and use \(M=3.33922\) for both codes.
	\begin{center}\small
		\begin{tabular}{@{}lr@{}}\toprule
			Condition on the named word&\(H\)\\\midrule
			No further condition&9.442\\
			\(|D_9|\ge4\)&9.245\\
			\((d_4,\ldots,d_9)=(7,15,15,31,31,127)\)&9.100\\
			\((d_4,\ldots,d_9)=(7,7,15,63,63,127)\) or \((7,15,31,63,63,127)\)&8.985\\\bottomrule
		\end{tabular}
	\end{center}
	
	The first row follows from \eqref{direct}. For the second row,
	\(x=9\) implies \(k\ge1\), and for \(x\ge10\) only \(k=0\)
	requires a further estimate. In this case \(d_x=7\), and
	we apply \(D\) at \(x\) with \(R=4.00938\) and count zero.
	
	For the last two rows, \(x=9\) gives four predecessors outside
	\([3]\). The direct test succeeds for \(k\ge3\), and we treat
	\(k=0\) as above. When \(k=1\), only \(y\le14\) remains,
	and when \(k=2\), only \(y\le12\) remains.
	
	We claim that every predecessor of \(x\) has label at most \(9\).
	Indeed, for \(v\in D_x\) with \(v>9\), we have
	\(h_x\ge h_v+w_v=2h_v-M_v\).
	If \(d_v=7\), this gives \(h_x\ge2(H+b(1))-4.00938\),
	contradicting \eqref{cap}. The only remaining possibility is
	that \(v\) has exactly one predecessor outside \([3]\). This
	predecessor must have code \(7\) and hence, by the preceding
	argument and the displayed words, label at most \(5\).
	Thus \(h_x\ge2(H+b(1))-6.36\), again a contradiction.
	
	For \(H=9.100\), only \(k=1,\ y\le12\) remain.
	The unique predecessor of \(x\) outside \([3]\) is \(4\).
	If \(x-1\) is above \(4\), apply \(D\) at \(x\) with \(R=5.36\).
	Otherwise \(x=11\) and \(d_{10}=7\), so we apply \(D\) at
	\(10\) with \(R=4.00938\) and add \(b(1)\).
	
	For \(H=8.985\), let \(j\) be the first label from \(10\) through
	\(x\) not above all of \([6]\). Such a label exists since \(k\le2\).
	Every label from \(7\) to \(j-1\) is above \([6]\), so \(D_j\)
	is a proper ideal of \([6]\). We have \(M_j\le7.721\).
	Indeed, if \(D_j=[3]\), use \eqref{triplemeans}. If \(D_j\)
	has a greatest element, its height is at most \(6+1.36\).
	The only other possibility is that \(4\) and \(5\) are its
	maximal elements, in which case their earlier rank is at least
	\(4\), giving \(M_j\le5.36+6.36-4\).
	
	At \(x\), take \(R=6.36\) for \(k=1\) and \(R=7.721\) otherwise.
	For each possible \(j\), apply \(D\) at \(j\), with the tighter
	bound when \(j=x\). Take count \(1\) if \(j=10\), since \(7\in D_9\)
	and \(D_7=[6]\), and count zero otherwise. Applying \(L\) at
	\(x\) as well gives the last row.
	
	\para{At least one code has appeared}
	If \(d_9\) is \(3\) or \(5\), the displacement bound gives
	\(H=10.36\). Otherwise we use the following estimates.
	Here a code contains another if the corresponding sets satisfy
	the same inclusion.
	\begin{center}\small
		\begin{tabular}{@{}p{.80\linewidth}r@{}}\toprule
			Condition&\(H\)\\\midrule
			No further condition&10.238\\
			\(d_9\) contains \(7\) or equals \(21\), and neither code \(3\) nor \(5\)
			occurs at labels \(6\) through \(9\)&9.970\\
			\((d_4,d_5,d_6)=(3,5,15)\), each of \(d_7,d_8,d_9\) contains \(15\),
			and \(d_9\) contains \(31\)&9.530\\\bottomrule
		\end{tabular}
	\end{center}
	If \(D_y\subseteq D_x\), the direct test with \(B=k=0\)
	suffices. Otherwise \(x\) and \(y\) lie on opposite sides of the
	triple. Let \(r=|D_x\setminus[3]|\). Then \(r\ge1\), since \(x\)
	has neither code \(3\) nor code \(5\). Throughout this case we
	use \(k=0\) in \eqref{cap}.
	
	If \(d_y=5\), then \(f(x)<T_y\) requires that \(x\) precede
	\(3\), so the extension must begin with \(12\) or \(21\).
	If \(d_y=3\), then \(x\) must precede \(2\), and the only
	possible beginning is \(13\). In either case we must then
	choose \(r+1\) further elements, including \(x\), before the
	missing element of the triple, whose conditional probability
	at every step is at least \(\rho\) by Section~\ref{one}.
	It follows that
	\[
	B_0\le (2-\ind_{\{d_y=3\}})q(1-\rho)^{r+1}.
	\]
	Substitution for \(r=1,2,3\) and monotonicity for \(r\ge3\)
	allow us to take
	\[
	B=\frac{1.01437}{3\cdot2^{\min(r,3)+\ind_{\{d_y=3\}}}} .
	\]
	The first row follows from \eqref{direct}. In the second row
	only \(d_y=5,\ r=1\) requires an additional estimate. In this
	case \(x\ge10\) has a greatest predecessor of label \(4\) or
	\(5\), so we apply \(L\) at \(x\) with \(R=6.36\).
	
	For the final row, put \(u=4\) if \(d_y=5\) and \(u=5\)
	otherwise. Let \(v\) be the first label greater than \(9\) in
	\(D_x\cup\{x\}\). By the hypotheses of this row, \(v\) lies on
	the same side as \(x\) and has \(u\) as its only predecessor
	outside \([3]\). Test each \(10\le v\le x\), with \(v=x\)
	if and only if \(r=1\). Apply \(L,N\) at \(v\) with
	\(R=u+1.36\). If \(v=10\), also apply \(D\) with count zero.
	If \(v=11\) and \(u=4\), either \(10\) is above \(4\) and
	\(D\) applies at \(11\), or \(M_{10}\le6.36\) and \(L\) applies
	at \(10\). Take the weaker of the two resulting bounds.
	
	Finally, for \(r=1\), the element \(u\) is the greatest predecessor
	of \(x\). Let \(t\) denote the missing element of the triple.
	We have \(\PP(u\triangleleft t)\le q\), and conditional on any
	prefix ending at \(u\) before \(t\), the expected number of
	further steps until \(t\) appears is at most \(1/\rho\).
	Thus \(\E(f(t)-f(u))_+\le q/\rho\le.66961\).
	By \eqref{erasure}, we may replace \(B\) by the smaller of
	\(B\) and \(.66961/(h'_x-R)\). This completes the verification
	of the last row.
	
	\section{Completion of the proof}\label{finish}
	
	\subsection{An example of a certificate}\label{worked}
	Before giving the proof, let us examine one of the three cases in
	which it suffices to name just three elements. Consider the word
	\((0,0,2)\) in mode~\(0\). Thus the only relation on \([3]\) is
	\(2\prec3\), and at least one minimal element is yet to come.
	Put
	\[
	H:=\max_{4\le y\le23}\{F(y,0,0,0)-b(y-4)\}.
	\]
	By Proposition~\ref{rankprop}, \eqref{earlier} with \(i=1,j=2\),
	and the estimates for an exterior minimum in
	Sections~\ref{tree} and~\ref{delay}, each expression in the left
	column of the following table is nonpositive. The right column
	gives the multiplier used in the certificate.
	\begin{center}
		\begin{tabular}{@{}lr@{}}
			\toprule
			Expression & Multiplier\\\midrule
			\(\PP(2\triangleleft1)-q\)&\(3\,184\,874\,356\,368\)\\
			\(.33315+1.24855h_1-h_2\)&\(1\,019\,110\,876\,716\)\\
			\(W_\varnothing/28-\lambda_\varnothing\)&\(4\,776\,903\,890\,201\)\\
			\(h_3-H\)&\(1\,019\,110\,876\,716\)\\
			\(h_i-i-1.36\), \quad \(i=1,2,3\) &\(2\,942\,462\,496\) each\\
			\bottomrule
		\end{tabular}
	\end{center}
	The maximum defining \(H\) is attained at \(y=6\).
	Here the allowance \(\eps\) for the first row is already included
	in \(q\). We expand \(W_\varnothing\) by~\eqref{prefix} before
	rounding as in Lemma~\ref{criterion}. Using \(T_2=0\) and
	\(\sum_K\ind_{\{J=K\}}=1\), we obtain the score
	\begin{equation}\label{score-example}
		\begin{aligned}
			A={}&-4\,825\,036\,752\,241+1\,275\,353\,347\,619\, f(1)\\
			&-1\,016\,168\,414\,220\,f(2)+1\,022\,053\,339\,212\,f(3)\\
			&+3\,184\,874\,356\,368\,\ind_{\{2\triangleleft1\}}
			-4\,776\,903\,890\,201\,\ind_{\{J=\varnothing\}} .
		\end{aligned}
	\end{equation}
	
	Let us first check the sign for one family of exterior orders. Suppose
	that the first \(m\) requirements are empty and all subsequent
	requirements are \([3]\). There are \(3\binom{m+3}{3}\) legal
	interleavings. Indeed, we choose the positions of the three named
	elements among the first \(m+3\) positions, and then choose one of
	the three linear extensions of the named poset. Write \(\E_m\)
	and \(\PP_m\) for expectation and probability under this uniform
	choice. Since \(f(2),f(3)\) are the smaller and larger elements of
	a uniform two-element subset of \([m+3]\), we have
	\[
	\E_m f(1)=\frac{m+4}{2},\qquad
	\E_m f(2)=\frac{m+4}{3},\qquad
	\E_m f(3)=\frac{2(m+4)}{3}.
	\]
	Also \(\PP_m(2\triangleleft1)=2/3\) and
	\(\PP_m(J=\varnothing)=m/(m+3)\). Substituting in~\eqref{score-example}
	gives
	\[
	\begin{aligned}
		2(m+3)\E_m A
		={}&1\,960\,645\,523\,755\,m(m-1)\\
		&+727\,782\,046\,980\,m+7\,317\,023\,197\,086>0
	\end{aligned}
	\]
	for every integer \(m\ge0\).
	Note that \(A<0\) on every extension beginning with \(123\).
	It is precisely the freedom to sum over interleavings that makes
	the certificate useful.
	
	\para{The remaining exterior orders}
	Let us complete the verification for this node. The saturated chains
	from \(\varnothing\) to \([3]\) are obtained by adjoining the
	elements in the orders \(123,213,231\). By allowing any starting
	ideal \(g\) on these chains, we obtain nine distinct chains
	from \(g\) to \([3]\). For a given chain let \(S(z)\) be the sum
	of~\eqref{score-example} over the legal interleavings, where
	\(z_G\) counts occurrences of the proper ideal \(G\) \emph{after}
	the first exterior entry, as in Section~\ref{cert}.
	
	Here are details of the small calculation. For a chain with \(r\)
	proper ideals, Lemma~\ref{poly} gives \(\binom{r+4}{4}\) coefficients
	to check. They can also be obtained by taking forward differences,
	\[
	c_\alpha=\sum_{0\le\beta\le\alpha}(-1)^{|\alpha|-|\beta|}
	\bigg(\prod_G\binom{\alpha_G}{\beta_G}\bigg) S(\beta)
	\qquad (|\alpha|\le4).
	\]
	To compute \(S(\beta)\), take the first requirement \(g\) followed
	by \(\beta_G\) copies of each \(G\) in chain order. Choose three
	positions among the \(4+|\beta|\) positions and fill them in one
	of the orders \(123,213,231\). Add~\eqref{score-example} if, at
	each remaining position, all elements of its requirement have
	already appeared.
	
	Of the \(3\cdot35+3\cdot15+2\cdot5+1=161\) coefficients, \(115\)
	are positive and \(43\) vanish. All three negative coefficients
	occur on the chain
	\(\varnothing,\{1\},\{1,2\},[3]\).
	Put \(t=z_{\{1\}}\) and \(u=z_{\{1,2\}}\). The negative terms
	are multiples of \(t,\binom t2,tu\). Retaining these and four
	positive terms, and rounding the coefficients down in units of
	\(10^9\), gives
	\[
	\begin{aligned}
		10^{-9} S(z)\ \geq\ 
		&12\,067-3688t-322\binom t2+2055\binom t3\\
		&+\left(4822-334t+2055\binom t2\right)u .
	\end{aligned}
	\]
	Taking first differences, we see that the first line is minimized
	at \(t=3\), with value \(2092\). The coefficient of \(u\) is
	minimized at \(t=1\), with value \(4488\). This proves the required nonnegativity in all cases
	and completes the verification of this certificate.
	
	\subsection{The terminal cases}
	\begin{proof}[Proof of Proposition~\ref{prop:component}]
		Suppose that \(C\) is a counterexample, and let \(P\) be as in
		Section~\ref{intro}. We use Proposition~\ref{rankprop}, proved in
		Appendices~\ref{pairs}--\ref{rec}. Starting with \((0)\) in mode~\(0\),
		we follow the branching rule of Section~\ref{tree}, stopping at a
		node whenever we have a certificate for it.
		
		Let us specify how the inequalities used at a node are checked.
		The certificate lists the rows and their nonnegative integer
		multipliers. From the word and the mode we recover the coefficients
		of each row and check its hypotheses. For nested predecessor sets
		we use Lemma~\ref{comparison} with \(B=0\) and \(k=m\), as
		in~\eqref{earlier}. For delayed elements we use \(k=0\)
		in~\eqref{delay1} and~\eqref{delay2}, retaining the term
		\(\Delta_k(q)\) when applying the sharper bound~\eqref{cap}.
		In both applications it suffices to know that \(p\le q\).
		
		Of the estimates in Section~\ref{twofirst}, we need only the bound
		on \(M([2])\) in~\eqref{mean12}. The last column of the table for
		mode~\(6\) in Section~\ref{delay} is used at \(38\) terminal nodes.
		At each of them we check that every element with label from \(5\)
		to \(11\) is above both \(1\) and \(2\).
		For a comparison row with right-hand side \(1/3\) we allow an
		error of \(\eps\). The other nonzero allowances are given in
		Section~\ref{one} and in~\eqref{extra}. We now apply the uniform
		subtraction and rounding of Lemma~\ref{criterion}.
		
		The finite verification described in Appendix~\ref{reproduce}
		establishes two facts. First, expanding every node without a
		certificate gives exactly the supplied list of terminal cases.
		The counts by length and by mode are as follows.
		\begin{center}\small
			\begin{tabular}{@{}l*{10}{r}@{}}
				\toprule
				Length \(n\)&3&4&5&6&7&8&9&10&11&Total\\\midrule
				Cases&3&30&182&534&1866&3180&3781&1188&338&\(11,102\)\\
				\midrule
				Mode&0&1&2&3&4&5&6&7&&Total\\\midrule
				Cases&435&1197&3584&610&859&478&1190&2749&&\(11,102\)\\
				\bottomrule
			\end{tabular}
		\end{center}
		Second, at every terminal node, the test of Section~\ref{cert}
		gives a nonnegative sum of the score over the legal interleavings
		for every exterior order. Lemma~\ref{criterion} therefore rules out
		every terminal node. But the successive predecessor sets of \(P\)
		must follow at least one branch of the tree, and every such branch
		reaches a terminal node. This contradiction proves the proposition.
	\end{proof}
	
	By Section~\ref{intro}, this completes the proof of
	Theorem~\ref{thm:main} and hence of Conjecture~\ref{conj:1323}.
	
	\subsection{How to read the appendices}\label{proofguide}
	We have used the estimate \(|h_i-i|\le 1.36\) throughout the case
	analysis. Its proof is independent of the branching procedure.
	Let us describe the order of the arguments, since several of the
	bounds improve one another.
	
	\para{Two comparisons}
	Appendix~\ref{local} can be read immediately after
	Section~\ref{foundations}. We apply the FKG inequality twice,
	in different coordinates. In Section~\ref{twomin} we vary the
	lower endpoint of an interval. In Section~\ref{unfinished} we
	center the coordinates at \(x\), so that the position of \(y\)
	is an increasing function. We need~\eqref{minima} after deleting
	three elements, when we have no bound on the balance constant of
	the remaining poset. Similarly, we keep the reversal probability
	\(p\) as a variable in Lemma~\ref{comparison} and only use
	\(p\le q\) when applying the lemma in~\eqref{earlier} and~\eqref{cap}.
	
	\para{Insertion}
	The basic calculation in Appendix~\ref{pairs} consists of erasing
	one or two elements of a linear extension and summing over all
	ways to put them back. For one element, we integrate a convex
	function over an interval. For two elements, the two intervals
	of available positions have four endpoints, regardless of how
	many elements remain. Once we fix the order of these endpoints,
	the sum is a piecewise cubic polynomial in the three intervening
	gaps. This is the reason a finite test suffices here as well.
	In Section~\ref{applications} we work out how one such sum gives
	a bound on an expected distance.
	
	\para{Displacement}
	We apply the insertion inequalities to a gap between consecutive
	heights in Appendix~\ref{pairs}, to sums of such gaps in
	Appendix~\ref{spans}, and to a wait stopped at the first successor
	in Appendix~\ref{shorten}. Put
	\(D:=\max_i|h_i-i|\) and \(W_*:=\max_i w_i\).
	The three steps of the recurrence in Appendix~\ref{rec} use the
	same initial ideal. Only the last step requires the stronger
	bounds of Section~\ref{outs}.
	\begin{center}\small
		\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.34\linewidth}
				>{\raggedright\arraybackslash}p{.61\linewidth}@{}}
			\toprule
			Order of the arguments & Estimates obtained\\\midrule
			Appendix~\ref{pairs} & The majority order agrees with height order.
			We obtain the gap estimates with the stated truncations.\\[3pt]
			Appendix~\ref{ideal} & \(D<20\), \(W_*<250\), and an affine bound
			on a positive contribution.\\[3pt]
			Sections~\ref{slotsec} and~\ref{threesec}, then Appendix~\ref{shorten}
			& The unconditional three-gap estimate and bounds on the wait
			up to the first successor.\\[3pt]
			Appendix~\ref{rec}, first two steps & First \(D\le1.970\) and
			\(W_*<27\), then \(D\le1.487\).\\[3pt]
			Section~\ref{outs} & \(a_i>1/28\), \(W_*<22\), and the stronger
			span estimates in the presence of an outside element.\\[3pt]
			Appendix~\ref{rec}, last step & \(D\le1.356\) and \(W_*<20.25\),
			completing Proposition~\ref{rankprop}.\\
			\bottomrule
		\end{tabular}
	\end{center}
	
	Two further dependencies are worth pointing out. In
	Section~\ref{nextpoint}, only the second inequality in~\eqref{first}
	uses the displacement bound. The first inequality and the
	monotonicity argument are unconditional. Also, in Section~\ref{one}
	we use the general estimate~\eqref{cap} of Section~\ref{delay} with
	\(B=k=0\). Its proof uses the rank bounds and the local comparison
	inequality and is independent of the single-child case.
	
	\appendix
	
	\section{From comparison probabilities to gaps}\label{pairs}
	Throughout Appendices~\ref{pairs}--\ref{rec} we assume only that
	\(P\) is a finite poset with \(\delta(P)\le q\).
	Our goal is to prove Proposition~\ref{rankprop}. We begin with
	a qualitative assertion. If \(x\) precedes \(y\) in a majority
	of linear extensions, then \(h_x<h_y\). We will need a quantitative
	form of this assertion, relating \(h_y-h_x\) to the mean waits
	of \(x\) and \(y\).
	
	\subsection{Height order and tail estimates}\label{gapstart}
	Orient an incomparable pair \(x,y\) so that
	\(p=\PP(V<0)\le q\), where \(V=f(y)-f(x)\). Put
	\[
	b_j=\PP(V=j),\quad \ell=p/b_1,\quad r=1+1/\ell,\quad d=\E V.
	\]
	Since \(x,y\) are incomparable, they occur consecutively in some
	linear extension. Interchanging them in every such extension gives
	\(b_{-1}=b_1>0\), whence \(\ell\ge1\).
	
	To compare the sign of \(V\) with that of its mean, consider the
	random times in \eqref{cone} and let
	\[
	Z=Z_y-Z_x,\qquad F(t)=\PP(Z\le t).
	\]
	The density in \eqref{cone}, multiplied by the indicator of the
	half-space \(Z_y-Z_x\le t\), is jointly log-concave in \(t\) and
	the time coordinates. Integrating over the times and the ceiling,
	we conclude from Pr\'ekopa's theorem that \(F\) is log-concave.
	
	Conditionally on \(V=k\ne0\), the variable \(Z\) is a sum of
	\(|k|\) independent exponential spacings, multiplied by
	\(\operatorname{sgn} k\). The resulting mixtures of gamma densities
	on the two half-lines give
	\[
	F(0)=p,\qquad F'(0)=b_1,\qquad F''(0+)=b_2-b_1.
	\]
	The tangent line to \(\log F\) at zero gives \(F(t)\le p\exp(t/\ell)\),
	while \((\log F)''(0+)\le0\) gives \(b_2\le b_1r\).
	Now \(\min\{1,p\exp(t/\ell)\}\) is the distribution function of
	\(\ell(\log(1/p)-E)\), where \(E\) is an exponential random
	variable of mean one. By stochastic domination,
	\[
	d=\E Z\ge\ell(\log(1/p)-1)>0,
	\]
	since \(p\le q<1/e\). Thus the majority order agrees with the
	height order. Integrating the tangent bound over the negative
	half-line also gives \(\E(-V)_+=\E(-Z)_+\le p\ell\).
	
	By the Kahn--Saks inequality, the ratios of successive nonzero
	terms of each of the sequences \((b_j)_{j\ge1}\) and
	\((b_{-j})_{j\ge1}\) are nonincreasing, see
	Section~\ref{foundations}. In particular, \(b_2\le b_1r\) gives
	the first of the following bounds, for integers \(j\ge1,\ k\ge0\),
	\begin{equation}\label{tails}
		b_j\le(p/\ell)r^{j-1},\qquad
		\PP(V\le k)\le pr^k,\qquad \E(k-V)_+\le p\ell r^k .
	\end{equation}
	Summing the first bound gives the second. Summing the second over
	\(0,\ldots,k-1\) and using \(\E(-V)_+\le p\ell\) gives the third.
	For the negative tail, observe that the ratio of a tail sum to its
	first term is nonincreasing for a log-concave sequence with interval
	support. Indeed, this ratio is a sum of products of successive ratios.
	Since the initial ratio is \(p/b_{-1}=\ell\), it follows that
	\begin{equation}\label{neg}
		\PP(V\le-j)\le\ell b_{-j},\qquad
		\PP(V\le-j)\le p(1-1/\ell)^{j-1}.
	\end{equation}
	
	Fix either endpoint \(i\in\{x,y\}\). If we erase \(i\) from a linear
	extension, each prescribed value of \(V\) admits at most one
	reinsertion. Thus \(b_s\le e(P-i)/e(P)=a_i\) for every \(s\).
	For integers \(j,m\ge0\), we have
	\[
	\E(V-j)_+\ge\sum_{s=0}^{m-1}\PP(V>j+s)
	\ge m(1-pr^j)-\tbinom m2 a_i .
	\]
	Combining this with the bound on \(\E(j-V)_+\) in \eqref{tails}
	gives
	\begin{equation}\label{dist}
		d\ge j+m-q(\ell+m)r^j-\binom m2 a_i\qquad(j,m\ge0).
	\end{equation}
	We also have \(b_2\le b_1+b_3\). Indeed, in an extension in
	which \(V=2\), the intervening element can be interchanged with
	at least one of \(x,y\), since \(x,y\) are incomparable. Conversely,
	an extension with \(V=1\) admits at most two such moves in reverse.
	If both are possible, performing both gives an extension with
	\(V=3\), from which the original extension is uniquely recovered.
	This proves the claim. In particular, \(2b_2\le b_1+b_2+b_3\le1-p\).
	Summing the first three positive tails and subtracting
	\(\E(-V)_+\) gives
	\[
	d\ge \mathcal D_0=2.5-q(\ell+2.5+2/\ell).
	\]
	Put \(\mathcal D_j=j-q\ell r^j\) for \(j\ge1\). We claim
	\begin{equation}\label{base}
		d\ge\max\{.66465,\ \alpha+\beta\ell\},\qquad
		\alpha=.4988,\quad\beta=.0975 .
	\end{equation}
	By \eqref{dist} with \(m=0\), we have \(d\ge\mathcal D_j\) for
	every \(j\ge1\). As functions of \(\ell\), the concave curves
	\(\mathcal D_j,\mathcal D_{j+1}\) meet at
	\(\ell_j=(q^{-1/j}-1)^{-1}\), with common value \(j-\ell_j\).
	For real \(j>0\), differentiation and \(2\sinh(t/2)\ge t\) give
	\(\ell'_j\le1/\log(1/q)<1/(1+\beta)\).
	Consequently \(j-(1+\beta)\ell_j\) is increasing.
	To obtain the affine bound in \eqref{base}, use \(\mathcal D_2\)
	on \([1,\ell_2]\) and \(\mathcal D_{j+1}\) on
	\([\ell_j,\ell_{j+1}]\) for \(j\ge2\). By concavity it suffices
	to check \(2-(1+\beta)\ell_2\ge\alpha\) and
	\(\mathcal D_2(1)\ge\alpha+\beta\).
	Finally, \(\mathcal D_0\ge.66465\) at both endpoints of \([1,2]\),
	hence throughout this interval. For \(\ell\ge2\) the affine bound
	already implies the constant bound.
	
	\subsection{A common insertion argument}\label{prices}
	
	In the proof of Proposition~\ref{rankprop} we need three types of
	estimates. We bound the gap \(d\) from below in terms of the two
	waits, bound the contribution of an element to the displacement
	from above, and estimate the span of a short block of consecutive
	labels. We derive all three from the same observation. If we erase
	one or two elements and fix the remaining order, we can sum over
	all possible reinsertions. The difficulty is to verify the resulting
	inequality for intervals of \emph{arbitrary} length.
	
	\para{The quantities to be compared}
	Recall that \(L_i=f(i)-T_i\) is the wait of \(i\).
	In addition to \(L_i\) and its truncations \(\min(L_i,k)\), we
	consider the loss \(\mathcal L=(f(y)-S_x)_+\). This is the
	number of positions by which \(y\) follows the first successor
	of \(x\), or zero if \(y\) occurs earlier.
	Let \(P_i\) be a linear combination of the identity and the
	functions \(t\mapsto\min(t,k)\).
	For a function \(\Phi\) of the signed distance, we seek to prove
	\begin{equation}\label{price}
		\E\big[\Phi(V)+\sigma\mathcal L\big]+c_x a_x+c_y a_y
		\ \ge\ U+\E\big[P_x(L_x)+P_y(L_y)\big].
	\end{equation}
	All coefficients are fixed rational numbers. We first explain
	how to verify \eqref{price} for a given choice of coefficients.
	In Section~\ref{applications} we show how to use these inequalities
	to obtain bounds on \(d\).
	
	\para{Two insertions}
	Suppose \(x,y\) are incomparable. Erase both elements and fix the
	remaining linear extension. Translating the slot numbers, we may
	assume that the admissible slots for \(x\) and \(y\) are the
	integers in \([0,m)\) and \([s,s+n)\), respectively.
	Denote by \(o\) the number of common slots. Each choice \(u,v\)
	of slots for \(x,y\) gives one extension if \(u\ne v\) and two
	extensions if \(u=v\), one for each relative order. Conditionally
	on the remaining extension, all \(T=mn+o\) choices, counted with
	this multiplicity, are equally likely.
	
	For \(z=v-u\) the distance is \(z+1\) if \(z>0\), \(z-1\) if
	\(z<0\), and either \(1\) or \(-1\) at a tie. Include both values
	at zero by putting
	\[
	F(z)=\ind_{\{z\ge0\}}\big(\Phi(z+1)-U\big)
	+\ind_{\{z\le0\}}\big(\Phi(z-1)-U\big).
	\]
	Here we evaluate each term only on the indicated set.
	We compute the remaining contributions to the sum over all
	reinsertions as follows.
	\begin{itemize}
		\item For each fixed slot of \(y\), there is one earliest position
		of \(x\). By \eqref{insert} the two mass terms thus contribute
		\(c_x n+c_y m\).
		\item With \(v\) fixed, the waits of \(x\) are \(1,\ldots,m\),
		with one further value \(m+1\) if \(v\) is a common slot. Thus
		the sum for \(x\) is \(C_x=n\sum_{j=1}^{m}P_x(j)+oP_x(m+1)\).
		Interchange \(m,n\) and use \(P_y\) for \(C_y\).
		\item For every \(v\) beyond the first successor of \(x\), all
		\(m\) choices for \(x\) give loss \(v-m+1\). Earlier slots give
		zero. The total loss is \(m\sum_{v=s}^{s+n-1}(v-m+1)_+\).
	\end{itemize}
	Consequently, to prove \eqref{price} it suffices to verify that
	the following expression is nonnegative for all \(m,n,s\),
	\begin{equation}\label{rectangle}
		\sum_{u=0}^{m-1}\sum_{v=s}^{s+n-1} F(v-u)
		+c_x n+c_y m+\sigma m\sum_{v=s}^{s+n-1}(v-m+1)_+-C_x-C_y .
	\end{equation}
	Indeed, division by \(T\) gives the conditional inequality.
	Averaging over the remaining order proves \eqref{price}.
	
	\para{Example}
	Take \(m=2,n=3,s=1\), so that the only common slot is 1.
	The entries of the following array are the possible values of \(V\)
	for each choice of \(u,v\),
	\[
	\begin{array}{c|ccc}
		u\backslash v&1&2&3\\ \hline
		0&2&3&4\\
		1&\{-1,1\}&2&3
	\end{array}
	\]
	The total wait of \(x\) is \(3(1+2)+3=12\), and the total loss
	is \(2(0+1+2)=6\). Dividing by seven gives the conditional means.
	
	\para{Comparable endpoints}
	When \(x\prec y\), the endpoints satisfy \(s\ge0,\ s+n\ge m\)
	because every predecessor of \(x\) precedes \(y\) and every
	successor of \(y\) follows \(x\). Keep only \(u\le v\), with
	distance \(v-u+1\). The mass counts are unchanged, since each
	slot of either point still admits the other point. In this case
	we use only the distance and mass terms.
	
	\para{One point and one interval}
	To bound a single wait we need only erase the corresponding element.
	As its slot varies, \(z=V-\ind_{\{V>0\}}\) runs once through the
	integers of some interval \([s,s+n)\), in one direction or the other,
	and the wait runs through \(1,\ldots,n\). One convexity argument
	will suffice for all the inequalities of this type.
	
	Take \(0\le a\le1,\ \theta\ge0\), and let \(X,Y\) be independent
	uniform random variables on \([-1/2,1/2]\). Define
	\[
	g(t)=at+(-t)_+,\quad H(t)=\E(t+X+Y)_+
	=t_++\tfrac16(1-|t|)_+^3 .
	\]
	The formula follows by integrating the triangular density
	\((1-|v|)_+\). Put \(M=a(1-a)\), \(U=a\theta+a(1+a)/2\) and
	\[
	\Phi(V)=aV+(-V)_++(a+\theta)\ind_{\{V<0\}}
	+\sum_{i\ge1}H(\theta+1-i)\ind_{\{V=i\}} .
	\]
	Only finitely many coefficients are nonzero. We claim
	\begin{equation}\label{smooth}
		\sum_{z=s}^{s+n-1}\big[\Phi(z+\ind_{\{z\ge0\}})-U\big]
		\ \ge\ Mn(n+1)/2 .
	\end{equation}
	By symmetry and substitution, the summand is
	\(M/2+\E g(z-\theta+X+Y)\). For \(z<0\), this uses
	\(H(\theta-z)=\theta-z\).
	By Jensen's inequality, \(\E g(z-\theta+X+Y)\ge\E g(z-\theta+X)\).
	The \(n\) intervals of integration for \(X\) translate into
	consecutive unit intervals. We are therefore left with the
	integral of \(g\) over an interval of length \(n\).
	This integral is minimized on \([-an,(1-a)n]\), where the two
	endpoint values agree. The minimum is \(Mn^2/2\), which together
	with the constant contribution \(Mn/2\) proves \eqref{smooth}.
	
	For instance, the first row of the numerical data has
	\(a=.532\) and \(\theta=.1\). The only nonzero coefficients
	in the sum defining \(\Phi\) are \(H(.1)=.2215\) and
	\(H(-.9)=1/6000\). The companion program verifies the coefficient
	identities for all \(358\) one-point rows using exact arithmetic.
	
	\subsection{A finite test for all pairs of slot intervals}\label{cubic}
	
	In the case of two insertions, the number of slots in each interval
	is unbounded. The next lemma reduces the verification of
	\eqref{rectangle} to a finite collection of polynomial inequalities.
	
	\begin{lemma}[Polynomial reduction]\label{piece}
		Suppose \(F\) is affine on each of the two tails \(z\ge k\) and
		\(z\le-k\), where \(k\) also bounds all the caps in the waits.
		Order the four endpoints \(0,m,s,s+n\). For each of the three
		successive gaps, fix a value in \(0,\ldots,k-1\) or write the gap
		as \(k+t\), \(t\) a free nonnegative integer. On each resulting
		region \eqref{rectangle} is a polynomial of total degree at most
		three in the free variables.
	\end{lemma}
	\begin{proof}
		Choose a function \(H\) on the integers with second difference
		\(H(z+1)-2H(z)+H(z-1)=F(z)\). Summing twice, we see that the
		double sum in \eqref{rectangle} telescopes to
		\[
		H(s+n)-H(s+n-m)-H(s)+H(s-m).
		\]
		On either tail, \(H\) agrees with a polynomial of degree at most
		three. Each of the four arguments is a signed sum of consecutive
		gaps. If this sum involves a free gap, it has a fixed sign and
		absolute value at least \(k\). Otherwise the argument is constant.
		For a fixed order of the endpoints the overlap \(o\) is linear.
		The sum of a truncated wait over an interval is either fixed or
		a polynomial of degree at most two. Finally, the loss term is
		\(m\) times a difference of triangular numbers. This proves the
		claimed degree bound.
	\end{proof}
	
	\para{Checking a polynomial}
	There are six ways to interleave the two pairs of endpoints,
	allowing ties in each order. Thus it suffices to start with at
	most \(6(k+1)^3\) regions. Often fewer are needed. Indeed, if
	\(F\) is affine from \(r+1\) onwards on one side, the recurrence
	for \(H\) shows that \(H\) is polynomial on that side from \(r\)
	onwards. Previously fixed gaps contribute to this threshold.
	We can thus stop subdividing a gap as soon as all sums involving
	it are in their polynomial ranges.
	
	As in Lemma~\ref{poly}, we expand in the binomial basis.
	A polynomial in three variables of total degree at most three
	has just 20 coefficients, including the constant term.
	These are the forward differences at zero.
	If all are nonnegative, the polynomial is nonnegative throughout
	the region. Otherwise, the program makes one of the following
	subdivisions and checks both resulting regions.
	\begin{enumerate}
		\item Split one variable into \(t=0\) and \(t=1+u\).
		\item Compare two variables. Substitute \((u+v,v)\) and \((u,u+v)\)
		for the pair. This covers both possible orders, including equality.
	\end{enumerate}
	For instance, \(x^2-2xy+y^2\) has a negative mixed coefficient.
	The second substitution gives \(u^2\) and \(v^2\), respectively.
	Both subdivisions preserve the degree bound. The program accepts
	an inequality only after verifying it on every region. Reaching a
	resource limit constitutes a failed check.
	
	\subsection{Using the insertion tests}\label{applications}
	The bounds on \(V\) in Section~\ref{gapstart} are unconditional.
	In contrast, the insertion argument fixes the remaining order,
	and for some pairs of slot intervals we may even have \(V<0\)
	with probability one. How, then, can we use the fact that reversals
	are rare?
	
	The idea is to start with \(AV\), of mean \(Ad\), and add terms
	that facilitate the conditional estimate and whose unconditional
	means we can bound from above. For instance, adding
	\(C\ind_{\{V<0\}}\) increases the left-hand side by \(C\) at every
	reversal, at a cost of at most \(qC\) after averaging.
	Each row of the numerical data specifies the coefficients
	in \eqref{price} and the choice of these additional terms.
	For \(l\le\ell\le r_0\), we take
	\[
	\begin{aligned}
		\Phi(V)={}& A V+\eta(-V)_++C\ind_{\{V<0\}}
		+\sum_{j\ge1}B_j\ind_{\{V=j\}}+\tau(-V-48)_+\\
		&+\sum_{j\ge2}H_j\big(\ind_{\{V\le-j\}}-r_0\ind_{\{V=-j\}}\big).
	\end{aligned}
	\]
	The parameters \(A,\eta,C,B_j,\tau,H_j\) are nonnegative
	and the sums are finite. By \eqref{neg} the last sum has nonpositive mean.
	Summing the geometric tail in \eqref{neg} from 49 bounds the
	extra negative part by \(q\ell(1-1/\ell)^{48}\). Put
	\(\mathcal U=\E V_+-\E\mathcal L\), so
	\(\E\mathcal L=\E(-V)_+-(\mathcal U-d)\).
	Substitution of \eqref{tails} in \eqref{price} gives
	\begin{equation}\label{rule}
		\begin{aligned}
			&A d-\sigma(\mathcal U-d)+c_x a_x+c_y a_y
			\ge K(\ell)+\E[P_x(L_x)+P_y(L_y)],\\
			&K(z)=U-q\left[C+(\eta+\sigma)z+
			\tau z(1-1/z)^{48}+\sum_{j\ge1}B_j(1+1/z)^{j-1}/z\right].
		\end{aligned}
	\end{equation}
	Here \(\sigma\ge0\). Note that \(K\) is concave for \(z\ge1\).
	Indeed, the last sum expands in inverse powers of \(z\) with
	nonnegative coefficients, and \(z(1-1/z)^{48}\) is convex by
	differentiation. Hence to bound \(K\) from below throughout
	\([l,r_0]\), it suffices to check the two endpoints.
	
	\para{Example with two masses}
	Take the first row used to prove \eqref{masswait}. It has
	\(U=2.949999,\ c_x=c_y=.6\), no loss or wait terms, and
	\[
	\Phi(V)=V+1.05(-V)_++2.8\,\ind_{\{V<0\}}+
	1.5\,\ind_{\{V=1\}}.
	\]
	One infinite family can be checked by hand. Suppose the slot
	intervals coincide, so \(s=0,\ n=m\). By symmetry the sum of
	\(V\) vanishes. There are \(m(m+1)/2\) negative distances and
	\(m\) placements with \(V=1\). The sum of \((-V)_+\) is
	\(\sum_{j=1}^m j(m+1-j)=m(m+1)(m+2)/6\). Thus \eqref{rectangle}
	divided by \(m\) is
	\[
	\begin{aligned}
		&.175(m+1)(m+2)+(1.4-2.949999)(m+1)+1.5+1.2\\
		&\hspace{12mm}=.175(m-3)^2+.025(m-3)+10^{-6}(m+1).
	\end{aligned}
	\]
	For \(m=1,2\) this is positive by substitution. For \(m=3+t\)
	all coefficients in \(t\) are positive. This is the first
	subdivision of Section~\ref{cubic} applied twice, starting at
	\(m=1\).
	
	The companion checks this row for all pairs of intervals. By
	\eqref{rule}, for \(1\le\ell\le1.607\),
	\[
	d+.6(a_x+a_y)\ge2.949999-q(2.8+1.05\ell+1.5/\ell)\ge1.1375 .
	\]
	Appendix~\ref{spans} uses six more rows for the rest of the range.
	
	\subsection{From insertion tests to bounds on waits}\label{usewait}
	We now apply \eqref{rule} with no mass or loss terms to prove
	the affine bounds of Proposition~\ref{rankprop}.
	Each row gives \(Ad\ge MZ+K(\ell)\) for some \(A,M>0\).
	For \(Z=\max(w_x,w_y)\), we erase the point with larger mean wait.
	For \(Z=w_x+w_y\), we erase both points and take
	\(P_x(t)=P_y(t)=Mt\).
	
	Suppose our goal is to show \(d\ge C_0+B_0 Z\) whenever
	\(Z\ge m_0\). We check \(M\ge A B_0\) and verify one of
	the following two inequalities at both endpoints \(z\) of the
	interval associated with the row,
	\[
	K(z)+(M-A B_0)m_0\ge A C_0,\qquad
	B_0K(z)+(M-A B_0)\mathcal D_j(z)\ge M C_0 .
	\]
	The first inequality suffices by \(Z\ge m_0\).
	For the second, multiply \(Ad\ge MZ+K(\ell)\) by \(B_0\)
	and add \(M-A B_0\) times \(d\ge\mathcal D_j\).
	Dividing by \(M\) gives the desired bound.
	Concavity extends either estimate to the entire interval.
	
	For each desired bound, the companion program covers the range
	\(1\le\ell\le42\) by intervals. For the nine single-wait
	intercepts, in order of increasing threshold, it uses
	\(25,29,33,38,41,43,48,57,44\) intervals, respectively.
	For the joint intercept \(.3889\) with \(w_x+w_y\ge2\), it uses
	33 intervals.
	
	\para{Large waits}
	In the first steps of the recurrence we need a bound valid
	without any restriction on \(\ell\). We claim that
	\(d\ge.09v\), where \(v=\max(w_x,w_y)\).
	Let \(Z=Z_y-Z_x\) as in Section~\ref{gapstart}, and take
	\(\theta=.91\). Condition on all the times in \eqref{cone}
	except that of the endpoint with larger mean wait, keeping
	the ceiling fixed. Then \(Z\) is uniform on an interval of
	random length \(J\), with \(\E J=2v\) by \eqref{insert} and
	the time representation.
	Over any interval of length \(J\), the mean of
	\(\theta t+(-t)_+\) is at least \(\theta(1-\theta)J/2\),
	as follows by minimizing over translations.
	Applying this to \(t=Z-\ell\), then averaging and integrating
	the bound \(F(t)\le p e^{t/\ell}\), gives
	\[
	\theta(1-\theta)v\le\theta(d-\ell)+\E(\ell-Z)_+
	\le\theta(d-\ell)+q e\ell .
	\]
	Since \(qe<\theta\), the claim follows.
	For \(\ell>42\), \eqref{base} also gives \(d\ge4.5938\).
	Thus we can use the affine bounds for all \(\ell\) provided
	we truncate them at \(4.5938\). Once both waits are known to
	be at most \(27\), the truncation has no effect.
	For comparable endpoints we have \(d\ge v\) by \eqref{insert},
	which suffices for all of these conclusions.
	
	\section{Displacement from one initial ideal}\label{ideal}
	We now turn to the main difficulty in Proposition~\ref{rankprop}.
	How far can the height of an element be from its label? Let
	\[
	D=\max_i|h_i-i|,\qquad W_*=\max_i w_i .
	\]
	Note that a bound on \(D\) immediately gives a bound on \(W_*\).
	Indeed, the smaller of the two gaps incident to any element \(i\)
	is at most \(1+D\). If \(h_i\ge i\), use the next gap, and
	otherwise use the preceding gap. Here we include a bottom and
	a top element with zero displacement and wait one. By the bound
	\(d\ge.09v\) in Appendix~\ref{pairs}, we have \(.09W_*-1\le D\).
	
	Suppose \(D>0\). By passing to the dual poset if necessary,
	we may assume \(m-h_m=D\) for some \(m\). Duality preserves the
	mean waits by \eqref{insert}. To ensure that all indices used
	below are in range, prepend a chain of 1000 elements. This
	shifts the old ranks and labels by the same amount and preserves
	all mean waits and displacements. For \(0\le j<m\), write
	\[
	t_j=h_m-h_{m-j},\qquad u_j=w_{m-j},\qquad
	j-2D\le t_j\le j\quad(0\le j<m).
	\]
	The inequalities follow from \(-D\le h_{m-j}-(m-j)\le D\).
	If \(D=0\), there is nothing to prove concerning displacement,
	and all the local consequences of an upper bound on \(D\)
	continue to apply.
	
	\subsection{Comparing two ideals}
	The key is to compare the fixed ideal \(I=[m]\) in height order
	with the random ideal \(J_k\) formed by the first \(k\) elements
	of a uniformly random linear extension of \(P\).
	For any ideal \(J\), let \(p_J(a)\) be the probability that \(a\)
	appears last in a uniformly random linear extension of \(J\),
	with \(p_J(a)=0\) if \(a\notin J\).
	For \(0\le j<m\), set \(a=m-j\) and let
	\[
	\lambda_j=p_I(a),\qquad
	\Gamma_j=\sum_{k=1}^{|P|}\E\min\{\lambda_j,p_{J_k}(a)\},
	\qquad F_j=\Gamma_j-\lambda_j(t_j+\tau).
	\]
	Here \(\tau\) is a common shift. We first use \(\tau=0\) for a
	preliminary estimate, then take \(\tau=.55\) in the final bound.
	The quantity \(\Gamma_j\) measures how much of the probability
	that \(a\) is last in \(J_k\) survives truncation at \(\lambda_j\),
	summed over all \(k\).
	
	\begin{lemma}\label{weighted}
		For every \(\tau\) we have
		\[
		D\le\tau-1+\sum_{j=0}^{m-1}F_j,\qquad
		\Gamma_j\le\min(1,\lambda_j u_j).
		\]
	\end{lemma}
	\begin{proof}
		For any ideal \(J\), put \(H=I\cap J\). For \(a\in I\),
		\[
		\ind_{\{a\in J\}}p_I(a)+p_J(a)
		\le p_H(a)+\min\{p_I(a),p_J(a)\}.
		\]
		Indeed, both sides vanish if \(a\notin H\). For \(a\in H\),
		deleting the complementary filter from either ideal can only
		increase the probability that \(a\) is last, by duality and
		Section~\ref{nextpoint}. Thus \(p_H(a)\) is at least the larger
		of \(p_I(a),p_J(a)\).
		
		Take \(J=J_k\) and sum over \(a\in I\) and \(k\), taking expectations.
		The intersection terms sum to at most \(|P|\), even if some
		intersections are empty. Given \(J_k\), its internal order is uniform,
		so \(\E p_{J_k}(a)=\PP(f(a)=k)\). Since
		\(\sum_k\PP(a\in J_k)=|P|+1-h_a\), we obtain
		\[
		m+1-\sum_{a\in I}p_I(a)h_a\le\sum_j\Gamma_j.
		\]
		Substituting \(h_{m-j}=m-D-t_j\) and using \(\sum_j\lambda_j=1\)
		gives the first inequality of the lemma.
		For the second, summing \(\E p_{J_k}(a)=\PP(f(a)=k)\) gives
		\(\Gamma_j\le1\). On the other hand, a nonzero summand in
		\(\Gamma_j\) requires \(f(a)\le k<S_a\). There are \(S_a-f(a)\)
		such indices, so \(\Gamma_j\le\lambda_j\E(S_a-f(a))=\lambda_j u_j\)
		by \eqref{insert}.
	\end{proof}
	
	\para{An initial bound on the displacement}
	Take \(\tau=0\). By Lemma~\ref{weighted},
	\(F_j\le\min(1,\lambda_j u_j)-\lambda_j t_j\).
	Maximizing over \(\lambda_j\) gives, for \(j\ge1\),
	\[
	F_j\le(1-t_j/u_j)_+\le \frac{u_j}{4t_j}
	\le\frac{t_j-t_{j-1}}{.36t_j}.
	\]
	The middle inequality follows from \((u_j-2t_j)^2\ge0\),
	and the last from \(t_j-t_{j-1}\ge.09u_j\).
	We bound \(F_0,F_1\) by 1. Whenever \(t_j\ge W_*\), we have
	\(F_j\le0\), so it remains to sum over \(j\ge2\) with \(t_j<W_*\).
	
	To this end, split the intervals \((t_{j-1},t_j]\) at the points
	\(b_0=.66,\ b_{i+1}=\lfloor5b_i/4\rfloor_6\) up to
	\(b_{26}=218.375335\), followed by \(b_{27}=250\).
	Here \(\lfloor\cdot\rfloor_6\) denotes rounding down to millionths.
	A piece of length \(s\) in a band starting at \(b\) contributes
	at most \(s/(.36b)\). Since \(t_1>.66\) and each of the 27 bands
	has length at most \(b/4\), Lemma~\ref{weighted} gives
	\[
	.09W_*-1\le D\le 1+\frac{27}{4(.36)}+\frac{(W_*-250)_+}{90}.
	\]
	At \(W_*=250\) the left-hand side is \(21.5>19.75\), and it
	increases faster than the right-hand side thereafter.
	Consequently \(W_*<250\) and \(D<20\).
	
	\subsection{An affine bound for the overlap}
	From now on, take \(\tau=.55\). We need only bound the positive
	terms in Lemma~\ref{weighted}. Suppose \(j\ge1\) and \(F_j>0\).
	Then \(\lambda_j>0\), so \(a=m-j\) is maximal in \(I\).
	In particular \(a\) and \(b=a+1\) are incomparable.
	are incomparable. Write \(V=f(b)-f(a)\), \(d=t_j-t_{j-1}\)
	and abbreviate \(\Gamma_j,\lambda_j\) by \(\Gamma,\lambda\).
	For every integer \(k\ge0\),
	\begin{equation}\label{shift}
		\Gamma\le\PP(V\le k)+\lambda\E(V-k)_+
		\le qr^k+\lambda(d-k+q\ell r^k).
	\end{equation}
	Indeed, conditioning on \(J_i\) and on the order of the remaining
	elements gives
	\[
	\PP(V>k)=\sum_i\E[\ind_{\{f(b)>i+k\}}p_{J_i}(a)].
	\]
	Replacing \(p_{J_i}(a)\) by \(\lambda\ind_{\{a\in J_i\}}\) gives
	\(\lambda\E(V-k)_+\). The decrease is at most
	\[
	\sum_i\E\big[p_{J_i}(a)-\min\{\lambda,p_{J_i}(a)\}\big]
	=1-\Gamma .
	\]
	This proves the first inequality in \eqref{shift}. The second
	follows from \(\E(V-k)_+=d-k+\E(k-V)_+\) and \eqref{tails}.
	
	Set \(c=.621,\ h=.225\). We claim that
	\begin{equation}\label{forward}
		\Gamma\le c+\lambda(d-h).
	\end{equation}
	To see this, choose a random integer \(k\) supported on the
	two integers bracketing \(c\ell+h\), with \(\E k=c\ell+h\).
	Averaging \eqref{shift} over \(k\) shows that it suffices to
	prove \(q\E r^k\le c\). Indeed, this choice of the mean cancels
	the terms involving \(\lambda c\ell\).
	
	Put \(n=\lfloor c\ell+h\rfloor,\ x=1/\ell\), and
	\(y=1+c-(n-h)x\). Then \(\E r^k=(1+x)^n y\) and \(y\ge1\).
	For \(n=0\) use \(x\le1\) and \(q(1+c+h)<c\).
	Otherwise put \(z=(1-h/n)(1+x)\). The sum \(nz+y=n+1+c-h\)
	is independent of \(x\). By the arithmetic-geometric mean inequality,
	\[
	q\E r^k=q(1-h/n)^{-n}z^n y
	\le q\left(1-\frac hn\right)^{-n}
	\left(1+\frac{c-h}{n+1}\right)^{n+1}.
	\]
	We already have \(d\le1+2D\le41\). By \eqref{base},
	\(\ell\le(41-.4988)/.0975\), so \(n\le258\).
	For \(1\le n\le258\), the last bound is at most \(c\), as
	verified by the companion program using the integer inequalities
	\[
	3337\,n^n(1000(n+1)+396)^{n+1}
	\le6210000\,(n+1)^{n+1}(1000n-225)^n .
	\]
	
	\section{Insertion inequalities and short spans}\label{spans}
	In this appendix we estimate the span \(h_{i+j}-h_i\) of a
	block of \(j\) consecutive gaps. We first prove a lower bound
	for \(j=3\) without any lower bound on the individual masses.
	For blocks admitting a common incomparable element outside the block,
	we obtain stronger estimates. These will be used only after the
	second pass of Appendix~\ref{rec}.
	
	\subsection{Two incomparable points}\label{slotsec}
	Let \(x,y\) be incomparable, with \(h_x<h_y\), and write
	\(d=h_y-h_x,\ W=w_x+w_y\).
	We begin with an observation about the masses of an antichain.
	
	Adjoin a bottom and a top element to the poset. To each cover
	relation assign the probability that its endpoints occur
	consecutively in a uniformly random linear extension.
	By \eqref{insert}, the sums of the incoming and outgoing
	weights at each original element \(i\) both equal \(a_i\).
	These weights thus form a unit flow from bottom to top.
	Decomposing the flow into chains and observing that each chain
	meets an antichain in at most one element, we obtain
	\begin{equation}\label{mass}
		\sum_{i\in A'}a_i\le1\qquad(A'\text{ an antichain}).
	\end{equation}
	In particular \(W\ge 1+(1/a_x+1/a_y)/2\ge3\) by \eqref{insert}.
	
	We will use the following two consequences of the insertion
	argument in Appendix~\ref{pairs},
	\begin{equation}\label{masswait}
		d+.6(a_x+a_y)\ge1.1375,\qquad d+.5W\ge2.2973 .
	\end{equation}
	For the first inequality, we use seven rows covering \(1\le\ell\le7\),
	beginning with the example in Section~\ref{applications}.
	For the second, we use three rows covering \(1\le\ell\le4\)
	with \(P_x(t)=P_y(t)=-t/2\). A row may include an extra term
	\(c(a_x+a_y)\), \(c\ge0\), on the left of either inequality.
	By \eqref{mass}, it suffices to subtract \(c\) from the lower
	bound to remove this term. Beyond the indicated intervals
	both estimates follow from \eqref{base} and \(W\ge3\).
	
	\subsection{Three consecutive gaps}\label{threesec}
	Taking \(m=2,3,4\) in \eqref{dist}, with a suitable choice of
	\(j\) for each interval of values of \(\ell\), gives the
	following bounds for either endpoint \(i\),
	\begin{equation}\label{smallmass}
		d+a_i\ge.99560,\quad d+3a_i\ge1.4006,\quad d+6a_i\ge1.7921 .
	\end{equation}
	The routine \code{check\_pairbounds} verifies the inequalities
	at both endpoints of each interval. This suffices by concavity.
	Beyond the last interval we use \eqref{base}.
	
	Consider four consecutive labels, denoted locally by \(1,2,3,4\),
	with gaps \(g_1,g_2,g_3\) of total length \(G\).
	We claim that \(G\ge2.2125\).
	If two adjacent elements are comparable, then \(G\ge1+2(.66465)\).
	We may therefore assume that each adjacent pair is incomparable.
	There are three cases.
	
	\smallskip
	\noindent\emph{Case 1. Both consecutive triples are antichains.}
	Sum the first bound in \eqref{masswait} over the three gaps.
	Applying \eqref{mass} to each triple gives
	\(G\ge3(1.1375)-1.2=2.2125\).
	
	\smallskip
	\noindent\emph{Case 2. We have \(1\prec3\) and \(2\prec4\).}
	The waits of 1 and 3 are each at most \(g_1+g_2\), while the
	waits of 2 and 4 are each at most \(g_2+g_3\).
	Summing the second bound in \eqref{masswait} over gaps 1 and 3
	gives \(2G\ge2(2.2973)\).
	
	\smallskip
	\noindent\emph{Case 3. Exactly one consecutive triple is an antichain.}
	By duality we may assume it is the first triple, so that \(2\prec4\).
	By \eqref{smallmass} and \eqref{insert},
	\[
	g_1+a_1\ge.99560,\quad (g_2+g_3)/2+a_3\ge.99560,\quad
	(g_2+g_3)/2+a_2\ge w_2/2+a_2\ge1.25 .
	\]
	For the last inequality, use \(w_2\ge(1+1/a_2)/2\).
	Summing and applying \eqref{mass} to the first triple gives
	\(G\ge2(.99560)+.25\), proving the claim.
	
	Partitioning a span of \(j\) gaps into consecutive triples
	and using \eqref{base} for the remaining gaps gives the lower bound
	\begin{equation}\label{three}
		.7375j-.07285(j\bmod3).
	\end{equation}
	
	\subsection{Stronger bounds after proving \texorpdfstring{\(D\le1.49\)}{D at most 1.49}}\label{outs}
	In this subsection suppose \(D\le1.49\), as established in the
	second pass of Appendix~\ref{rec}.
	The smaller gap at each element is at most \(1+D\le2.49\).
	Since \(.4773+.093(22)>2.49\), the gap bound for waits at
	least 19 implies \(W_*<22\).
	
	We claim that \(a_i>1/28\) for every \(i\).
	Otherwise \(w_i\ge14.5\) by \eqref{insert}, so the smaller of
	the two gaps incident to \(i\) must correspond to incomparable
	endpoints. For \(1\le\ell\le22\), \eqref{dist} gives a lower bound
	of \(2.50\) on this gap, a contradiction. The table gives the
	successive right endpoints of the intervals of \(\ell\) and
	the values \(j,m\) used on each interval. For \(\ell>22\) the
	same contradiction follows from \eqref{base}.
	\begin{center}\small
		\begin{tabular}{@{}crrrrrrrr@{}}\toprule
			Right endpoint&12.08929&15.37586&16.14866&16.70153&17.48379&18.32897&21.07743&22\\
			\(j\)&0&7&9&10&11&12&14&23\\
			\(m\)&19&14&12&12&11&10&9&0\\\bottomrule
		\end{tabular}
	\end{center}
	Now suppose a block has an outside element incomparable with
	every element of the block. Adjoining this element to any
	antichain in the block and applying \eqref{mass} bounds the mass of
	the original antichain by \(27/28<.964286\).
	If there are two such outside elements incomparable to one another,
	we can use \(26/28<.928572\), or \(25/28<.892858\) if one of them
	has mass at least \(1/14\).
	
	\para{An asymmetric bound}
	For adjacent incomparable elements with masses \(a,b\), in either
	order, we have
	\[
	d+1.2a+.6b\ge1.2998 .
	\]
	Apply \eqref{rule} with \(A=1,\ \sigma=\tau=0,\ P_x=P_y=0\).
	For each order of the masses, eleven intervals cover \([1,8.121]\).
	The companion checks \(K\ge1.2998\) at their endpoints. Thereafter
	use \eqref{base} and \(a,b>1/28\).
	
	\para{Comparable endpoints}
	If the endpoints are comparable, use \(d+c(a+b)\ge R_c\) with
	\[
	\begin{array}{c|rrrr}
		c&1&1.5&2.5&3.5\\ \hline
		R_c&2.666666&3.166666&4&4.666666 .
	\end{array}
	\]
	Use the comparable variant of Section~\ref{prices} with
	\(\Phi(V)=V,\ c_x=c_y=c,\ U=R_c\) and all other terms zero.
	Lemma~\ref{piece} applies with \(F(z)=\ind_{\{z\ge0\}}(z+1-R_c)\).
	
	\para{Three consecutive elements}
	Let \(V,W'\) denote the signed differences of ranks across
	two consecutive gaps. Suppose the neighbors are incomparable
	and the two extremes are comparable. Writing \(b\) for the
	mass of the middle element, we claim that
	\[
	\E(V+W')+6.9b\ge3.1487.
	\]
	If \(b\ge.2637\), the claim follows by applying \eqref{base}
	twice. Otherwise, since \(V+W'\ge1\), we have
	\((-V-3)_+\le(W'-4)_+\) and \((-W'-3)_+\le(V-4)_+\).
	Thus, in taking the sum of the two expectations, we can
	cancel the negative tails beyond 3 against the positive
	tails beyond 4. By \eqref{neg}, the contribution from \(V\)
	is at least the following quantity, where \(z=1/\ell\),
	\[
	\phi(V)=\sum_{j=0}^3\PP(V>j)-q\ell(1-(1-z)^3).
	\]
	The sum is at least \(4(1-q)-\min(6b,3qz+3b)\), since
	\(b_1,b_2,b_3\le b\) and \(b_1\le qz\).
	It follows that
	\[
	\phi(V)+3.45b\ge4-7q-qz^2+.45b+3(qz-b)_+
	\ge4-7q-b^2/q+.45b\ge1.57435 .
	\]
	For the second inequality we minimize the expression in \(z\)
	at \(z=b/q\). For the last, it suffices by concavity to check
	\(b=0\) and \(b=.2637\). Adding the analogous estimate for \(W'\)
	proves the claim.
	
	\para{A simultaneous proof of the three span bounds}
	Index the three bounds on antichain mass above by \(p=0,1,2\),
	so that every antichain in the block has mass at most
	\(M_p=.964286-.035714p\).
	We prove by induction on \(n\) that a block of \(n\) consecutive
	gaps, \(0\le n\le9\), has span at least \(b(n)+pe_n\), where
	\(b(n)\) is as in Proposition~\ref{rankprop}, \(e_0=e_1=0\), and
	\[
	(e_2,\ldots,e_9)=(.035,.042,.064,.092,.109,.137,.147,.163).
	\]
	For \(n=0,1\), the assertion follows immediately from \eqref{base}.
	Suppose first that some adjacent pair is comparable. We may
	bound its gap by 1 from below, or bound its gap together with
	either neighboring gap by 2. To see the latter, suppose the
	neighboring pair is incomparable, and let \(a,b\) be the masses
	of the shared element and the remaining element of this pair,
	respectively. The comparable pair has gap at least \(2-a\) by
	\eqref{insert}, and the other gap is at least \(.99560-b\) by
	\eqref{smallmass}. Their sum is at least \(2.99560-M_p>2\).
	If both pairs are comparable the bound is immediate.
	For each possible position, one of these choices together with
	the induction hypothesis on either side gives the desired bound,
	as verified by \code{check\_strong}.
	
	Suppose now that all adjacent pairs are incomparable. We branch
	on the comparability of selected pairs two or three steps apart.
	At a leaf of this binary tree we use only comparisons already
	decided. In particular, to apply an antichain inequality we require
	all pairs of elements of the antichain to be known incomparable.
	For comparable endpoints the span bounds both mean waits from above.
	We also use the preceding gap inequalities, the induction hypothesis
	for shorter blocks, and the following consequence of \eqref{insert}.
	Since every atom of \(L_i\) is at most \(a_i\), summing the first
	\(k+1\) tail probabilities gives
	\[
	w_i+\tbinom{k+1}{2}a_i\ge k+1\qquad(1\le k\le4).
	\]
	For example, take two gaps with comparable extremes and masses
	\(a,b,c\) in order. Add the two inequalities \(g_i+b\ge.99560\)
	to \(g_1+g_2+a+c\ge2.666666\), and use
	\(a+b,b+c\le M_p\). This gives
	\[
	g_1+g_2\ge 2.328933-M_p=1.364647+.035714p .
	\]
	At each leaf a similar nonnegative linear combination gives the
	required inequality. The companion program checks that all masses
	and waits cancel exactly and, after division by a common denominator,
	that each gap has coefficient one. The right-hand side is affine
	in \(p\), so it suffices to check the cases \(p=0,2\).
	The following table gives the number of leaves for each \(n\).
	\begin{center}\small
		\begin{tabular}{@{}crrrrrrrr@{}}\toprule
			Gaps&2&3&4&5&6&7&8&9\\
			Leaves&2&4&6&14&18&27&24&37\\\bottomrule
		\end{tabular}
	\end{center}
	Concatenating blocks of nine gaps and a remainder, with \(p=0\),
	gives the bound \(b(j)\) of Proposition~\ref{rankprop} for all
	\(j\ge0\). In particular,
	\begin{equation}\label{outside}
		b(j)\ge.79030j-.216 .
	\end{equation}
	
	\section{Counting only up to the first successor}\label{shorten}
	We return to the notation of Appendix~\ref{ideal}, with
	\(a=m-j,\ b=a+1\), and \(F_j>0\) for \(j\ge1\).
	The elementary bound \(\Gamma\le\lambda w_a\) counts every rank
	from the appearance of \(a\) up to, but excluding, its first
	successor. Can we stop counting when \(b\) appears? Let
	\[
	V=f(b)-f(a),\qquad \mathcal U=\E\min(V_+,S_a-f(a)),\qquad
	\mathcal L=(f(b)-S_a)_+ .
	\]
	Split the sum defining \(\Gamma\) according to whether \(b\in J_k\).
	If \(b\in J_k\), bound the summand by \(p_{J_k}(a)\). After taking
	expectations this part contributes at most
	\(\sum_k\PP(f(b)<f(a)=k)=p\), where \(p=\PP(V<0)\).
	If \(b\notin J_k\), use \(\lambda\) as an upper bound whenever
	\(f(a)\le k<\min(f(b),S_a)\). For all other \(k\) in this second
	case the summand vanishes. We have proved that
	\begin{equation}\label{short}
		\Gamma\le p+\lambda\mathcal U,\qquad
		\mathcal U=\E V_+-\E\mathcal L.
	\end{equation}
	\para{Truncated waits}
	By Section~\ref{foundations}, the sequence \(\PP(L_i\ge j)\)
	is log-concave. Its tail sums \(\E(L_i-k)_+\) are also
	log-concave by the ratio argument in Section~\ref{gapstart}.
	Thus the successive ratios of these sums are at most the
	initial ratio \((w_i-1)/w_i\). Subtracting the resulting
	upper bound on \(\E(L_i-k)_+\) from \(w_i\) gives
	\begin{equation}\label{capped}
		\E\min(L_i,k)\ge H_k(w_i),\qquad
		H_k(w)=w[1-(1-1/w)^k].
	\end{equation}
	Each \(H_k\) is nondecreasing, since it is a sum of powers of
	\(1-1/w\).
	
	To exploit \eqref{short} we need an upper bound on \(\mathcal U-d\).
	We use the insertion inequality \eqref{rule} for \(x=a,\ y=b\),
	with \(A-1\) in place of \(A\), \(\sigma=\tau=1\),
	\(c_x=c_y=0\), and
	\[
	P_a(t)=B\min(t,22),\quad
	P_b(t)=D'\min(t,22)+E\min(t,2)+G\min(t,5).
	\]
	The following table describes three families of inequalities
	giving bounds of the form \(K(\ell)\ge K_*(\ell)\).
	\begin{center}\small
		\begin{tabular}{@{}rrrrrcrr@{}}\toprule
			\(A-1\)&\(B\)&\(D'\)&\(E\)&\(G\)&\(K_*(\ell)\)&Last \(\ell\)&Rows\\\midrule
			4&0&.26&.47&.20&.70&8.1&26\\
			5&.23&.20&.25&.20&1.43&8.1&26\\
			2.6&0&.14&0&0&\(\min(1.17,1.31-.035\ell)\)&10.5&32\\\bottomrule
		\end{tabular}
	\end{center}
	In each family the intervals cover the range from 1 to the
	indicated endpoint. We check both endpoints of each interval
	and, in the third family, also \(\ell=4\), where the formula
	for \(K_*\) changes. This suffices by concavity of \(K-K_*\)
	on each piece. Combining \eqref{rule} and \eqref{capped} gives
	\begin{equation}\label{short2}
		\mathcal U-d\le (A-1)d-BH_{22}(w_a)-D'H_{22}(w_b)
		-EH_2(w_b)-GH_5(w_b)-K_*(\ell) .
	\end{equation}
	Since \(K_*\) is nonincreasing, we may replace \(\ell\) in
	\(K_*(\ell)\) by an upper bound \(L\). In Appendix~\ref{rec}
	we use the first two families for \(L\le8.1\) and the third
	for \(L\le10\).
	
	\section{A certificate for the displacement}\label{rec}
	We are now ready to prove the displacement bound in
	Proposition~\ref{rankprop}. The argument consists of three
	successive applications of the same recurrence. The bound on
	the displacement from each of the first two applications improves
	the bound on the mean waits, which we can then use in the next
	application.
	
	As in Appendix~\ref{ideal}, take \(I=[m]\) and \(\tau=.55\).
	We retain the index 0 and every index \(j>0\) for which \(F_j>0\).
	By Lemma~\ref{weighted},
	\begin{equation}\label{kept}
		D\le\tau-1+F_0+\sum_{\substack{1\le j<m\\F_j>0}}F_j .
	\end{equation}
	For each retained index \(j>0\),
	\(0<F_j\le\lambda_j(u_j-t_j-\tau)\).
	In particular \(u_j>t_j+\tau\), and \(m-j\) is maximal in \(I\).
	Consequently \(m-j\) is incomparable with every element of \(I\)
	with a larger label. This is the observation that allows us to
	apply the span bounds of Appendix~\ref{spans}.
	
	\subsection{The span preceding a positive contribution}
	Let \(B_0(n)=.7375n-.07285(n\bmod3)\) as in \eqref{three}.
	In the first two passes set \(B=B_0\). In the last pass put
	\[
	B(0)=0,\qquad B(n)=\max_{1\le i\le\min(9,n)}\{b(i)+B(n-i)\}.
	\]
	For a retained index \(j>0\), the element \(m-j\) is incomparable
	with every element of the block \(m-v,\ldots,m-r\), for
	\(0\le r\le v<j\). Applying the appropriate span bound to
	consecutive subblocks gives
	\begin{equation}\label{before}
		t_v-t_r\ge B(v-r)\qquad(0\le r\le v<j).
	\end{equation}
	Let \(g\) be the maximum in \eqref{gaps}, with the two affine
	terms truncated at \(4.5938\) and with the additional term
	\(.09\max(w_i,w_{i+1})\). By Appendix~\ref{pairs}, \(g\) is a
	lower bound on the gap, nondecreasing in both waits.
	
	\para{A second outside point}
	Suppose \(u\le u_r\) and put \(g_0=g(u,1)\).
	For \(n\ge1\) with \(r+n<j\), we may apply \eqref{before}
	either to all \(n\) gaps or to the last \(n-1\) gaps, bounding
	the first by \(g_0\). Thus \(t_{r+n}-t_r\) is at least
	\[
	A_n(u)=\max\{B(n),\,g_0+B(n-1)\}.
	\]
	In the last pass include in this maximum, for \(2\le i\le\min(9,n-1)\),
	\begin{equation}\label{secondoutside}
		\min\{u,\ b(i)+\min(g_0+2e_i,\ \max(g_0,1.1643)+e_i)\}+B(n-i-1).
	\end{equation}
	Here \(e_i\) is the increment of Section~\ref{outs}.
	Indeed, consider the first \(i+1\) gaps. If they span at least \(u\),
	we are done. Otherwise \(m-r-1,\ldots,m-r-i-1\) are all
	incomparable with \(m-r\) by \eqref{insert}. The two outside
	points \(m-r,m-j\) are themselves incomparable. If \(u_r\le7.5\),
	then \(a_{m-r}\ge1/14\), giving \(b(i)+2e_i\) after the first gap.
	If \(u_r>7.5\), we still have \(b(i)+e_i\) and the first gap is
	at least \(.4668+.093(7.5)=1.1643\). In both cases use
	\eqref{before} on the remainder.
	
	\para{The recurrence}
	It remains to bound the sum in \eqref{kept} uniformly over all
	choices of the retained indices. We describe the finite records
	used in the computation. At index \(r\), a row \((u,y,s)\)
	records lower bounds \(u,y\) on \(u_r,t_r\), respectively, and
	an upper bound \(s\) on the right-hand side of \eqref{kept}
	through \(r\). We call \(s\) the score. A row covers another
	if its lower bounds are no larger and its score is no smaller.
	Thus the same row can account for many choices of the indices.
	
	We call the transition across omitted indices a \emph{skip},
	and the addition of \(F_j\) at a retained index \(j>0\) a
	\emph{charge}. A row corresponding to a retained index can
	start either transition. A row used only to record the end of
	a skip can be followed only by a charge.
	At index zero, for each wait interval \([u,v]\), we require a
	retained row covering \((u,0,\tau(1-1/v))\).
	Indeed, \(F_0\le\min(1,\lambda_0v)-\lambda_0\tau\), so
	\(\tau-1+F_0\le\tau(1-1/v)\).
	
	Assume \(D\le D_0,\ W_*\le W_0\), and put
	\(L_k=\max(B_0(k),k-2D_0)\).
	Suppose that \(r,j\) are consecutive retained indices and let
	\(k=j-1\). If \(k=r\), we use the row at \(r\) directly.
	Otherwise we skip to \(k\), where we require a row covering
	\[
	(1,\ \max\{L_k,y+A_{k-r}(u)\},\ s).
	\]
	We can discard any proposed lower bound on \(t_k\) exceeding
	\(k\) or reaching \(W_0-\tau\), since \(t_k\le k\) and
	\(t_k<t_j<W_0-\tau\). Likewise, no \(j>0\) with
	\(L_j\ge W_0-\tau\) can be retained.
	
	\subsection{Bounding a single contribution}
	At \(k=j-1\), we may raise \(y\) to at least \(B(k)\) by
	\eqref{before}.
	For \(w\le u_j\le v\) we have \(x\le t_j\le T\), where
	\[
	x=\max\{L_j,y+g(u,w)\},\qquad
	T=\min\{j,j+1-g(w,1),v-\tau\}.
	\]
	The second upper bound follows from \(t_{j+1}\le j+1\).
	We cover \([1,W_0]\) by wait intervals \([w,v]\).
	For each interval, we then cover \([x,T]\cap(-\infty,v-\tau)\)
	by intervals \([z,z']\) with \(z<v-\tau\).
	On the rectangle \([w,v]\times[z,z']\), put
	\[
	R=y+\tau,\quad X=z+\tau,\quad P=v-X,\qquad
	d'=z'-y,\qquad L=(d'-.4988)/.0975 .
	\]
	
	Since \(d=t_j-t_{j-1}\le d'\), we have \(\ell\le L\) by
	\eqref{base}. Thus \(\mathcal U-d\le C\) with \(C=qL\) by
	\eqref{tails}. Alternatively, we may take \(C\) to be any
	applicable bound from \eqref{short2}, using \(d',w,u,L\) in
	place of \(d,w_a,w_b,\ell\), respectively.
	Combining Lemma~\ref{weighted}, \eqref{forward} and \eqref{short}
	with \(d-t_j=-t_{j-1}\), we obtain four affine bounds in
	the single unknown \(\lambda_j\),
	\begin{equation}\label{fourlines}
		F_j\le\min\{\lambda P,\ 1-\lambda X,\ .621-\lambda(R+.225),\
		q+\lambda(C-R)\},\qquad\lambda=\lambda_j .
	\end{equation}
	
	\para{Cancelling the unknown probability}
	For each rectangle we choose a retained row at \(j\) with
	lower bounds at most \(w,z\), respectively.
	Let \(U\) be its score minus the incoming score. Our goal is
	to prove \(F_j\le U\). To this end, it suffices to find two
	lines \(b+a\lambda,c-d\lambda\) in \eqref{fourlines} with
	\(a,d\ge0,\ a+d>0\) such that
	\[
	bd+ca\le U(a+d).
	\]
	Indeed, multiply the two inequalities by \(d,a\), respectively,
	and add. For instance, the first two lines suffice if \(P\le Uv\).
	If a pair among the first three lines suffices, then the same row
	covers all larger \(t_j\) in this wait interval, since none of
	the three bounds increases with \(z\).
	By induction over the retained indices, every possible history
	in \eqref{kept} is now covered by a row. The largest score
	therefore bounds \(D\), even when 0 is the only retained index.
	
	\subsection{The three certificates}
	The companion program partitions the range of waits starting
	at 1 and ending at \(W_0\). In the first pass the step at \(u\)
	is \(\max(.1,\lfloor u/20\rfloor_6)\), with rounding down to
	millionths. In the remaining passes the step is \(.04\).
	The partition of the span starts at \(x\) with step \(\eta\)
	and ends at \(T\). In both partitions we shorten the last
	interval if necessary.
	
	The program rounds \(g\) down to millionths. In computing \(C\)
	it groups the terms involving the same wait and rounds positive
	terms up and subtracted terms down to millionths. Scores are
	in units of \(10^{-5}\), and all coverage tests use exact integer
	comparisons. The following table gives the parameters and
	conclusions of the three passes.
	\begin{center}\small
		\begin{tabular}{@{}rrrrrrr@{}}\toprule
			Pass&\(D_0\)&\(W_0\)&\(\eta\)&Kept rows&All rows&Bound on \(D\)\\\midrule
			1&20&250&.050&1\,241&3\,171&1.970\\
			2&2&27&.004&3\,317&3\,803&1.487\\
			3&1.50&22&.004&3\,234&3\,679&1.356\\\bottomrule
		\end{tabular}
	\end{center}
	
	\begin{proof}[Conclusion of Proposition~\ref{rankprop}]
		The bounds in Appendix~\ref{ideal} allow us to start the first
		pass. This gives \(D\le1.970\), so the smaller incident gap
		at every element is at most \(2.970\). Since
		\(.4773+.093(27)>2.97\), we have \(W_*<27\).
		The second pass now gives \(D\le1.487<1.49\).
		We can thus apply Section~\ref{outs}, obtaining \(a_i>1/28\),
		\(W_*<22\), and the stronger span bounds.
		Finally, the third pass gives \(D\le1.356<1.36\), whence
		\(W_*<20.25\) by \(.4773+.093(20.25)>2.36\).
		The truncations in the gap estimates are therefore redundant.
	\end{proof}
	
	\section{Two local comparison inequalities}\label{local}
	
	In this appendix we prove two inequalities for arbitrary finite posets.
	The first is used in the proof of Lemma~\ref{sides}, after we delete
	the first three elements of~\(P\). Since deleting an ideal can change
	the balance constant, it is important that this inequality requires
	no assumption on the balance constant of the remaining poset.
	The second inequality gives both~\eqref{earlier} and~\eqref{cap}.
	Here we retain the exact comparison probability until the very end.
	Throughout this appendix we use the exponential coordinates of
	Section~\ref{foundations}.
	
	\subsection{Two minimal elements in the residual poset}\label{twomin}
	
	Let \(i,j\) be distinct minimal elements of a finite poset~\(P\). For a
	uniformly random linear extension \(f\), write
	\[
	a=\PP(f(i)=1),\qquad b=\PP(f(j)=1),\qquad
	p=\PP(j\triangleleft i).
	\]
	We claim that
	\begin{equation}\label{minima}
		p\ge 1-\E\bigl[(1+b)^{-f(i)}\bigr].
	\end{equation}
	To see the meaning of this inequality, let \(X=Z_i\), \(Y=Z_j\), and
	let \(W\) be an independent exponential random variable of rate~\(b\).
	Conditionally on \(f\), the random variable \(X\) is the sum of
	\(f(i)\) independent exponential random variables of mean one. Thus
	\[
	\PP(W<X)=1-\E e^{-bX}=1-\E\bigl[(1+b)^{-f(i)}\bigr].
	\]
	In other words, we wish to show that replacing \(Y\) by \(W\) can
	only decrease the probability that \(X\) is the larger of the two.
	
	\para{The first of the two elements}
	Let
	\[
	M=\E\min(X,Y)=\E\min\{f(i),f(j)\},\qquad \rho=p/M,
	\]
	where the second equality follows by conditioning on~\(f\).
	First, observe that \(\rho\ge b\). Indeed, as long as neither \(i\)
	nor \(j\) has appeared, the conditional probability that \(j\)
	appears next is at least \(b\), by Section~\ref{nextpoint}. Hence
	\[
	p=\sum_{k\ge1}\PP(f(j)=k<f(i))
	\ge b\sum_{k\ge1}\PP(\min\{f(i),f(j)\}\ge k)=bM.
	\]
	It therefore suffices to prove the stronger inequality
	\(p\ge1-\E e^{-\rho X}\).
	
	\para{An application of FKG}
	For \(s,t\ge0\), let
	\[
	G(s,t)=\E\bigl[(\min\{X-s,Y-t\})_+\bigr].
	\]
	The key observation is that
	\[
	M G(s,t)\ge G(s,0)G(0,t).
	\]
	To apply the FKG inequality, we allow the lower endpoint in
	\eqref{cone} to vary. Consider the measure with density
	\(e^{\ell-R}\) in the variables \(\ell,R,(z_u)_{u\in P}\), subject to
	\[
	\ell\le0,\qquad \ell\le z_u\le R,\qquad
	z_u\le z_v\ \text{if }u\prec v,\qquad z_i,z_j\ge0.
	\]
	The density is a product of one-variable factors on a region
	closed under coordinatewise minimum and maximum. Thus, after
	normalization, the increasing events \(z_i\ge s\) and \(z_j\ge t\)
	are positively correlated by the integral FKG inequality
	(Lemma~\ref{assoc}, see also~\cite[Thm.~2.3]{KR}).
	
	We claim that the joint probability of these events is \(G(s,t)/M\).
	Indeed, translate the lower endpoint to zero by setting
	\(Z_u=z_u-\ell\) and \(R'=R-\ell\). The density becomes \(e^{-R'}\).
	For fixed translated coordinates, the additional restrictions on
	\(-\ell\) are precisely
	\[
	0\le -\ell\le\min\{X-s,Y-t\}.
	\]
	Thus the length of the interval of integration is
	\((\min\{X-s,Y-t\})_+\). By~\eqref{cone}, the unnormalized mass
	of the intersection is \(e(P)G(s,t)\), while the total mass is
	\(e(P)G(0,0)=e(P)M\). This proves the claim. Setting one threshold
	at a time equal to zero gives the two marginal probabilities, and
	the desired inequality follows.
	
	\para{A differential inequality}
	Let \(g(s)=G(s,0)\). Since the two sides of the last correlation
	inequality agree at \(t=0\), we can compare their right derivatives
	there. Note that
	\[
	-\partial_t G(s,0)=\PP(0<Y<X-s),\qquad
	-\partial_t G(0,0)=p.
	\]
	Indeed, the integrand is Lipschitz with constant one in each
	threshold, and ties have probability zero. It follows that
	\[
	\PP(0<Y<X-s)\le \rho g(s),\qquad
	g'(s)=-\PP(X>s)+\PP(0<Y<X-s).
	\]
	Combining these inequalities, we obtain
	\[
	(e^{-\rho s}g(s))'\le-e^{-\rho s}\PP(X>s).
	\]
	Since \(0\le g(s)\le g(0)=M\), integration gives
	\[
	\int_0^\infty e^{-\rho s}\PP(X>s)\,\dd s\le M,\qquad
	1-\E e^{-\rho X}\le\rho M=p.
	\]
	Together with \(\rho\ge b\), this proves~\eqref{minima}.
	
	Finally, for each fixed rank of \(i\), moving \(i\) to the front
	gives an injection into the set of linear extensions starting
	with~\(i\). Thus \(\PP(f(i)>k)\ge(1-ka)_+\). Expanding the
	geometric sum in~\eqref{minima} gives the estimate used in the
	proof of Lemma~\ref{sides},
	\[
	p\ge\sum_{k\ge0}\frac{b\,\PP(f(i)>k)}{(1+b)^{k+1}}
	\ge\sum_{k\ge0}\frac{b(1-ka)_+}{(1+b)^{k+1}}.
	\]
	
	\subsection{The effect of the predecessor sets}\label{unfinished}
	
	We now consider two incomparable elements \(x,y\) of a finite
	poset \(P\). If \(D_y\subseteq D_x\), then every predecessor
	of \(y\) has appeared by the time \(x\) appears. In general this
	can fail, and we denote the probability of failure by~\(B\).
	The following lemma gives estimates for both situations.
	
	\begin{lemma}[Local comparison]\label{comparison}
		Let \(x,y\) be incomparable. Set
		\[
		p=\PP(y\triangleleft x),\quad a=\PP(f(y)=f(x)+1),\quad
		B=\PP(f(x)<T_y).
		\]
		We may always take \(k=0\). If \(D_y\subseteq D_x\), we may take
		any integer \(k\) satisfying
		\[
		0\le k\le\#\{z\in D_x:D_y\subseteq D_z\}.
		\]
		Let \(\Delta_k(p)=kp-\binom{k+1}2 a\). Then \((k+1)a\le p\) and
		\begin{equation}\label{bothlocal}
			\begin{aligned}
				h_x-M_y+B+\Delta_k(p)&\le p(1-B+p)/a,\\
				h_y-h_x&\ge
				\frac{(1-p)(1-p-B)/2-p^2}{a}+\frac{1-p}2+\Delta_k(p).
			\end{aligned}
		\end{equation}
		Both inequalities in~\eqref{bothlocal} remain valid if \(p\) is
		replaced throughout by any \(t\in[p,1]\).
	\end{lemma}
	
	\begin{proof}
		Let \(Q=P\setminus\{y\}\). In the coordinates of~\eqref{cone},
		let \(T\) be the time of the last predecessor of \(y\) and \(S\)
		the time of its first successor. As usual, take the lower and upper
		endpoints, respectively, when the corresponding sets are empty.
		Write
		\[
		X=Z_x-T,\quad V=S-T,\quad R_0=\min(X_+,V),\quad
		\mu=\E_Q V,\qquad Y=Z_y-T,
		\]
		where \(Y\) is defined only on the full poset~\(P\).
		By Section~\ref{foundations}, to restore \(y\) we first weight the
		law on \(Q\) by \(V/\mu\), then choose \(Y\) uniformly on \([0,V]\).
		Consequently,
		\[
		\E_Q R_0=p\mu,\qquad \PP_Q(0<X<V)=a\mu,\qquad
		\PP_P(X<0)=B.
		\]
		Indeed, \(R_0\) is the length of the interval in which \(y\) can be
		inserted before \(x\). For the second identity, each linear extension
		of \(Q\) with \(0<X<V\) admits exactly one insertion of \(y\)
		immediately after \(x\), and \(\mu=e(P)/e(Q)\).
		Note that \(a>0\), since we can start a linear extension with the
		ideal \(D_x\cup D_y\), followed by \(x\) and then~\(y\).
		
		We split \(\E_P X=h_x-M_y\) according to the following three
		events, which partition the sample space up to a set of measure zero.
		\begin{center}\small
			\begin{tabular}{@{}llr@{}}\toprule
				Event & Order in the linear extension & Probability\\\midrule
				\(X<0\) & Some predecessor of \(y\) follows \(x\) & \(B\)\\
				\(0<X<Y\) & All predecessors of \(y\) precede \(x\), and \(x\) precedes \(y\) & \(1-p-B\)\\
				\(Y<X\) & \(y\) precedes \(x\) & \(p\)\\\bottomrule
			\end{tabular}
		\end{center}
		Since these events depend only on the linear extension, the
		conditional means of time differences agree with those of the
		corresponding rank differences.
		
		\para{An upper bound for \(h_x-M_y\)}
		We begin with the second event. Let \(A=\{0<X<V\}\), and center
		the coordinates of \(Q\) at \(x\). Then \(A\) imposes only
		coordinate bounds, placing all predecessors of \(y\) below zero
		and all successors above zero. In these coordinates \(X\) is
		decreasing and \(V-X\) is increasing. By Lemma~\ref{assoc}, their
		conditional covariance given \(A\) is nonpositive. Integrating
		over the interval of possible insertions of \(y\) after \(x\) gives
		\[
		\begin{aligned}
			\E_P[X\ind_{\{0<X<Y\}}]
			&=\mu^{-1}\E_Q[X(V-X)\ind_A]\\
			&\le \mu^{-1}\E_Q[(V-X)\ind_A]\E_Q[X\mid A]\\
			&=(1-p-B)\E_Q[X\mid A]\le(1-p-B)p/a .
		\end{aligned}
		\]
		The last inequality follows from \(X\ind_A\le R_0\) and
		\(\PP_Q(A)=a\mu\).
		
		On the third event, write \(X=Y+(X-Y)\). To bound the contribution
		of \(Y\), observe that conditioning on \(Y<X\) gives a uniform
		linear extension of the poset \(P^-\) obtained by imposing
		\(y\prec x\). This leaves \(D_y\) unchanged, so the conditional
		mean of \(Y\) is the mean wait of \(y\) in \(P^-\).
		We claim that the mass of \(y\) in \(P^-\) is at least \(a/p\).
		Indeed, exchanging adjacent incomparable elements shows that a
		proportion \(a/p\) of the linear extensions of \(P^-\) place \(y\)
		immediately before \(x\). On this set, deleting \(y\) gives an
		injection into the linear extensions of \(P^-\setminus\{y\}\).
		The bound on the mean wait in Section~\ref{foundations} now gives
		\[
		\E_P[Y\ind_{\{Y<X\}}]\le p\cdot(p/a)=p^2/a .
		\]
		
		\para{The contribution from the reversed order}
		It remains to bound \(\E_P(X-Y)_+\). For \(j\ge1\), let
		\[
		c_j=\PP(f(x)-f(y)=j),\qquad s_j=\sum_{t\ge j}c_t.
		\]
		By adjacent exchange, \(c_1=a\). In fact, \(c_j\ge a\) for
		\(1\le j\le k+1\). To see this for \(k>0\), consider a linear
		extension in which \(y\) immediately precedes \(x\). Each of the
		\(k\) chosen predecessors of \(x\) occurs after all elements of
		\(D_y\) and before \(y\). Thus we can move \(y\) towards the
		beginning of the extension by \(j-1\) positions without passing
		a predecessor of \(y\). For fixed \(j\) the resulting map is
		injective. In particular, \((k+1)a\le p\).
		
		By the Kahn--Saks inequality~\cite{KS84}, the ratios \(c_{j+1}/c_j\)
		are nonincreasing on the positive support of the sequence.
		Summing products of consecutive ratios shows that \(s_j/c_j\)
		is nonincreasing as well. Hence, starting at \(j=k+1\),
		\[
		\frac{s_{j+1}}{s_j}=1-\frac{c_j}{s_j}
		\le 1-\frac{c_{k+1}}{s_{k+1}}
		\qquad\text{whenever }s_j>0.
		\]
		It follows that \(\sum_{j\ge k+1}s_j\le s_{k+1}^2/c_{k+1}\).
		Combining this with \(s_j\le p-(j-1)a\) for \(j\le k+1\), we obtain
		\begin{equation}\label{moment}
			\E_P(X-Y)_+=\sum_{j\ge1}s_j
			\le kp-\binom k2a+\frac{(p-ka)^2}a
			=p^2/a-kp+\binom{k+1}2a .
		\end{equation}
		Finally, on the event \(X<0\), the rank of \(x\) is at least one
		less than \(T_y\), so \(\E_P[X\ind_{\{X<0\}}]\le-B\).
		Adding the contributions of the three events gives
		\[
		\E_P X\le -B+(1-p-B)p/a+p^2/a+p^2/a-\Delta_k(p),
		\]
		which proves the first inequality in~\eqref{bothlocal}.
		
		\para{A lower bound for \(h_y-h_x\)}
		Let \(E=\{Y>X\}\) and \(C=\{X>0\}\). Thus \(E\) is the event
		that \(x\) precedes \(y\), and \(C\) is the event that all
		predecessors of \(y\) precede \(x\). Write
		\(s=\PP_P(E\cap C)=1-p-B\). We have \(s\ge a>0\), since
		\(E\cap C\) contains the event that \(y\) immediately follows \(x\).
		
		This time we center the coordinates of \(P\) at \(x\). Conditioning
		on \(E\) restricts the coordinate \(Z_y-Z_x\) to be positive,
		so Lemma~\ref{assoc} still applies. In these coordinates,
		\(Y-X=Z_y-Z_x\) is increasing, while \(C\) is decreasing since it
		places every predecessor of \(y\) below zero. The FKG inequality
		gives
		\[
		\E_P[Y-X\mid E]\ge \E_P[Y-X\mid E\cap C].
		\]
		Again, both conditional means are unchanged if we replace
		\(Y-X\) by \(f(y)-f(x)\).
		
		Fix \(j\ge1\). In a linear extension in \(E\cap C\) with
		\(f(y)-f(x)=j\), move \(y\) to the position immediately after \(x\).
		This is possible by \(C\), and the map is injective for fixed \(j\).
		Consequently, the unconditional probability of this set of
		extensions is at most \(a\). Given \(E\cap C\), each positive
		distance therefore has probability at most \(a/s\).
		
		Spread each atom uniformly over the unit interval centered at that
		atom. This preserves the mean and gives a density bounded above by
		\(a/s\) on \([1/2,\infty)\). Among all such densities, the smallest
		mean is attained by the uniform distribution on \([1/2,1/2+s/a]\).
		It follows that
		\[
		\E_P(Y-X)_+\ge(1-p)\left(\frac12+\frac{s}{2a}\right).
		\]
		Since \(h_y-h_x=\E_P(Y-X)_+-\E_P(X-Y)_+\), subtracting
		\eqref{moment} proves the second inequality in~\eqref{bothlocal}.
		
		\para{Monotonicity in \(p\)}
		Move \(\Delta_k(p)\) to the right in the first inequality
		in~\eqref{bothlocal}, and replace \(p\) by \(t\in[p,1]\) in both
		inequalities. The derivatives of the two right-hand sides are,
		respectively,
		\[
		\frac{1-B+2t}{a}-k>0,\qquad
		k-\frac12-\frac{1+t-B/2}{a}<0,
		\]
		where both signs follow from \(ka\le p\le t\).
		Thus both inequalities remain valid. Finally, \((k+1)a\le p\)
		implies \(\Delta_k(t)\ge kt/2\) for all \(t\ge p\).
	\end{proof}
	
	\section{Formal verification and finite calculations}\label{reproduce}
	
	\subsection{The statements in Lean}
	The verification files for this paper are available in the
	repository linked in Section~\ref{ss:structure}. We describe the
	release for Lean~4.19.0 using \code{native\_decide}.
	For distinct \(x,y\) in a finite poset \(Q\), write
	\[
	N_k(x,y):=\#\{f\in\cE(Q): f(y)-f(x)=k\}.
	\]
	The sole external mathematical hypothesis of the formal proof is
	the log-concavity theorem of Kahn and Saks~\cite[Thm.~2.5]{KS84},
	\[
	N_k(x,y)N_{k+2}(x,y)\le N_{k+1}(x,y)^2
	\qquad(k\ge1).
	\]
	It occurs explicitly in the theorem statements as
	\code{Insertion.Thirds.LogConcavity}. The ranks in the formalization
	start at zero. This changes neither their differences nor the
	relative order of any two elements.
	
	In the namespace \code{Insertion.NativeProof}, the theorem
	\code{classification} characterizes the finite nonchains having
	a pair for which both orders occur with probability strictly
	greater than \(3337/10\,000\). These are precisely the nonpagodas.
	The theorem \code{conjecture} gives the inclusive bounds in
	Conjecture~\ref{conj:1323}. Both declarations can be found in
	\code{native/NativeTheorem.lean}.
	
	\subsection{An example of the passage to finite counts}
	Several arguments in the text use continuous random variables to
	simplify the exposition. The formal proof works directly with
	finite counts. To illustrate the difference, let us recover the
	inequality \(b_2\le b_1(1+1/\ell)\) of Section~\ref{gapstart}
	without differentiating a distribution function.
	
	Fix \(j\ge1\). Adjoin a chain of \(j+1\) elements above \(P\), and
	then a new element \(z\) with strict predecessor set
	\(D_y\cup\{y\}\) and no successors. In particular, \(z\) is
	incomparable with the new chain. Let \(V=f(y)-f(x)\) in a uniform
	linear extension of \(P\) and write \(G(k)=\PP(V\le k)\).
	For \(k=j,j+1,j+2\), the number of extensions of the enlarged
	poset in which \(z\) occurs \(k\) positions after \(x\) is
	\[
	e(P)G(k-1).
	\]
	Indeed, append the chain to an extension of \(P\). There is now
	room to insert \(z\) in position \(f(x)+k\), and this insertion
	is legal precisely when \(f(y)<f(x)+k\). Deleting \(z\) recovers
	the original listing with the chain appended.
	
	Applying the Kahn--Saks inequality to \(x,z\) gives
	\(G(j-1)G(j+1)\le G(j)^2\). Taking \(j=1\) yields
	\[
	p(p+b_1+b_2)\le(p+b_1)^2,\qquad\text{so that}\qquad
	p b_2\le(p+b_1)b_1 .
	\]
	This proves the desired inequality since \(\ell=p/b_1\).
	The corresponding argument is in \code{proof/formal/Cumulative.lean}.
	This example also explains why the log-concavity hypothesis in
	Lean is quantified over \emph{all} finite posets, including the
	auxiliary ones.
	
	\subsection{The role of the computation}
	There are two questions to be answered. Why does an accepted
	certificate rule out a case, and do the given certificates in fact
	pass the test and cover all the cases? The first is a mathematical
	implication proved in Lean. The second is a statement about a
	particular finite list, also proved in Lean.
	
	More precisely, the \(11,102\) records are embedded in the Lean
	sources in \(131\) batches. For each batch, \code{native\_decide}
	checks that decoding produces the specified number of records and
	that every record passes \code{Graph.single}. A lemma on
	concatenation combines the proofs for the individual batches.
	Another application of \code{native\_decide} checks the total count
	and compares the entire ordered list of case labels with the one
	generated by the formal stopping rule. Thus even one missing label
	cannot be compensated for by a second copy of another label.
	In \code{formal/Hybrid.lean}, \code{Graph.check} is the conjunction
	of equality of the keys with the target and acceptance of every
	record. The resulting theorem \code{checked} proves
	\begin{center}
		\code{Insertion.Rows.Graph.check assembled.items = true}.
	\end{center}
	Applying the soundness and coverage theorems removes the computational
	premise from both final statements.
	
	This use of \code{native\_decide} relies on Lean's compiler and
	runtime. The kernel does not recompute the finite calculations.
	In Lean~4.19.0 the reported axioms are \code{propext},
	\code{Classical.choice}, \code{Quot.sound} and
	\code{Lean.ofReduceBool}. The Kahn--Saks hypothesis is a separate
	argument of the theorems. Python was used to prepare the sources,
	and C++ to suggest branches and carry out additional checks.
	The correctness of these programs is not assumed in the formal proof.
	
	\subsection{Reproducing the verification}
	With 64-bit Lean~4.19.0 installed, the following command, run from
	the root of the verification package, rebuilds all \(638\) modules.
	\begin{center}
		\verb|lean --run Recheck.lean fresh-build 3|
	\end{center}
	The output directory \code{fresh-build} must be new. The last
	argument bounds the number of concurrent Lean processes.
	This build requires neither Mathlib nor Python nor a C++ compiler.
	The two logs to inspect in \code{fresh-build/logs} are
	\code{NativeCertificate.log} and \code{NativeTheorem.log}.
	
	\subsection{Independent verification in Python}
	The numerical data and a separate verifier are contained in the
	single file \code{proof/nott.py}. From the same directory, run
	\begin{center}
		\verb|python3 proof/nott.py --jobs 3|
	\end{center}
	with Python~3.10 or later and assertions enabled. The program uses
	only integers and exact fractions from the standard library.
	A successful run ends with a line beginning \code{PASS\ \ all}.
	The options \code{-{}-part prefix}, \code{-{}-part rank} and
	\code{-{}-part scalar} select individual checks. The option
	\code{-{}-tables} prints the input inequalities in JSON format,
	and \code{-{}-example} gives the multipliers and rounded coefficients
	for Section~\ref{worked}.
	
	For ease of reference, we give the names of the principal routines.
	The executable source precedes the two blocks of compressed data.
	\begin{center}\small\renewcommand{\arraystretch}{1.04}
		\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.41\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{}}\toprule
			Argument&Functions in \code{proof/nott.py}\\\midrule
			Tree and required children&
			\code{children}, \code{required}, \code{visit}\\
			Rows and exterior orders&
			\code{convert}, \code{check\_score}, \code{proves\_polynomial}\\
			One or two children&
			\code{check\_singleton}, \code{check\_parameters}, \code{check\_second}\\
			Delayed labels&
			\code{cap}, \code{child\_bounds}, \code{delayed\_bounds},
			\code{triple\_bounds}, \code{complete\_bounds}\\
			Gap and wait bounds&
			\code{check\_pairbounds}, \code{check\_waitbounds}, \code{spacing\_rows}\\
			Insertion tests&
			\code{insertion}, \code{check\_rectangle}\\
			Short spans&
			\code{span\_rows}, \code{local\_row}, \code{check\_strong}\\
			First successor and capped waits&
			\code{stop\_rows}\\
			Displacement passes&
			\code{rank\_setup}, \code{gap\_floor}, \code{check\_table}\\\bottomrule
			
		\end{tabular}
	\end{center}
	
	The program reconstructs the hypotheses and coefficients of all
	\(11,102\) scores and checks every allowed first requirement.
	It takes at most \(15\) full steps in the direct test before
	reverting to Lemma~\ref{poly}. An unresolved sign causes the test
	to fail. For the rank estimates it checks \(358\) one-element
	inequalities by~\eqref{smooth} and \(153\) two-element inequalities
	by Lemma~\ref{piece}. It verifies exact coefficient identities
	at each of the \(132\) leaves in Section~\ref{outs}. Finally,
	for the \(10\,653\) proposed rows of Appendix~\ref{rec}, it checks
	the score ceilings, initial coverage, skips and charges.
	None of these tests requires repeating the search for the certificates.

\end{document}